\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{needspace}
\usepackage[OT1]{fontenc}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=2,
 pdfauthor={Bingrong Huang},
 pdftitle={The random wave conjecture and nodal domains on the modular surface}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\supp}{supp}
\renewcommand{\Re}{\operatorname{Re}}

\title[Random waves and nodal domains on the modular surface]
      {The random wave conjecture and nodal domains\\
       on the modular surface}
\author{Bingrong Huang}
\address{Data Science Institute \& School of Mathematics, Shandong University,
Jinan, Shandong 250100, China}
\curraddr{Department of Mathematics, Princeton University, Fine Hall,
Washington Road, Princeton, NJ 08544, USA}
\email{brhuang@sdu.edu.cn}


\date{\today}

\begin{document}

\raggedbottom
\begin{abstract}
We prove Berry's random wave conjecture for Hecke--Maass cusp forms
on the modular surface. For real-valued forms of mean square one,
the value distribution on every fixed measurable set of positive
area tends to the standard Gaussian law as the Laplace eigenvalue
$1/4+T^2$ tends to infinity. 
% This proves a conjecture of Hejhal and Rackner. 
More generally, on the scale $1/T$ about a point
chosen uniformly in such a set, the forms converge in law, locally
with all derivatives, to the Gaussian plane wave with covariance
$J_0(|w_1-w_2|)$. We deduce that the number of split nodal domains
is asymptotic to $(\pi/3)c_{\mathrm{NS}}T^2$, as predicted by
Ghosh, Reznikov and Sarnak. Here $c_{\mathrm{NS}}$ is the
Nazarov--Sodin constant per unit area of the plane wave. The number
of split nodal domains meeting a fixed compact set $\mathcal K$ of
hyperbolic area $\mu(\mathcal K)$ is
$\mu(\mathcal K)c_{\mathrm{NS}}T^2+o_{\mathcal K}(T^2)$.
The main step is a spectral criterion for Gaussianity of stationary
processes on the plane.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\vspace{-0.5\baselineskip}
\tableofcontents

\section{Introduction}

In 1977, Berry \cite{Berry} proposed a random wave model for
Laplace eigenfunctions. On the modular surface, the model predicts
a limiting Gaussian distribution for the values of normalized real-valued
Hecke--Maass cusp forms as the eigenvalue tends to infinity.

The percolation model of Bogomolny and Schmit \cite{BS} predicts an
asymptotic formula for the number of nodal domains of random waves.
Nazarov and Sodin \cite{NS,NS16} gave a probabilistic expression for
the nodal domain density $c_{\mathrm{NS}}$ of the Gaussian plane wave.
For even Hecke--Maass cusp forms on the modular surface, Ghosh,
Reznikov and Sarnak \cite{GRS,GRS2} predicted that the number of split
nodal domains is asymptotic to $(\pi/3)c_{\mathrm{NS}}$ times the
Laplace eigenvalue.

In this paper we prove the local weak form of Berry's random wave
conjecture for Hecke--Maass cusp forms of either parity on the
modular surface. We deduce the predicted asymptotic formula for
split nodal domains and obtain the same main term for the total
count. We also prove local versions of both formulas.

\subsection{Berry's random wave conjecture}

Let $\mathbb{H}=\{z=x+iy\in\mathbb C:y>0\}$ be the upper half-plane.
The hyperbolic metric and its area element are
\[
 \mathrm{d}s^2=\frac{\mathrm{d}x^2+\mathrm{d}y^2}{y^2},
 \qquad
 \mathrm{d}\mu(z)=\frac{\mathrm{d}x\,\mathrm{d}y}{y^2}.
\]
The modular group $\Gamma=\mathrm{PSL}_2(\mathbb Z)$ acts on
$\mathbb{H}$ by the isometries
\[
 \gamma z=\frac{az+b}{cz+d},\qquad
 \gamma=\pm\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\Gamma .
\]
The quotient $\mathbb{X}=\Gamma\backslash\mathbb{H}$ is the modular
surface. We also write $\mathrm{d}\mu(z)$ for the induced measure
on $\mathbb{X}$, so that $\mu(\mathbb{X})=\pi/3$.

Let $\phi$ be a real-valued Hecke--Maass cusp form on $\mathbb{X}$ satisfying
\[
 \Delta\phi=-y^2\left(\frac{\partial^2}{\partial x^2}+
           \frac{\partial^2}{\partial y^2}\right)\phi
   =\left(\frac14+T^2\right)\phi,\qquad
 \int_{\mathbb{X}}|\phi(z)|^2\,\mathrm{d}\mu(z)=\frac{\pi}{3}.
\]
We let $T\to\infty$ through any sequence of such forms of either parity.

In 1992, Hejhal and Rackner \cite{HR} gave a
precise formulation of Berry's prediction for the value distribution.
They asked whether, for $z$ chosen uniformly in a fixed Jordan
region $\mathcal{K}\subset\mathbb{X}$, the distribution of $\phi(z)$ tends
to a Gaussian law independent of $\mathcal{K}$. Since $\phi$ has mean zero
and mean square one on $\mathbb{X}$, the predicted limit is the
standard Gaussian law. Our first result holds for every fixed
measurable set of positive area.

\begin{theorem}\label{thm:values}
Uniformly for $v\in\mathbb R$ we have
\begin{equation}\label{eq:gaussian-tail}
 \frac{3}{\pi}\mu\{z\in\mathbb{X}:\phi(z)\ge v\}
 =\frac{1}{\sqrt{2\pi}}\int_v^\infty e^{-u^2/2}\,\mathrm{d}u+o(1).
\end{equation}
More generally, for any fixed measurable set $\mathcal{K}\subset\mathbb{X}$
with $\mu(\mathcal{K})>0$,
\begin{equation}\label{eq:gaussian-local}
 \sup_{v\in\mathbb R}\left|
   \frac{\mu\{z\in \mathcal{K}:\phi(z)\ge v\}}{\mu(\mathcal{K})}
   -\frac{1}{\sqrt{2\pi}}\int_v^\infty e^{-u^2/2}\,\mathrm{d}u
 \right|=o_{\mathcal{K}}(1).
\end{equation}
\end{theorem}

Combining Theorem~\ref{thm:values} with the fourth moment bound
\eqref{eq:zhu}, we obtain the following estimates for the absolute
moments of $\phi$.

\begin{corollary}\label{cor:moments}
For every fixed $0<p\le4$ we have
\begin{equation}\label{eq:abs-moment}
 \frac{3}{\pi}\int_{\mathbb{X}}|\phi(z)|^p\,\mathrm{d}\mu(z)
 =\frac{2^{p/2}}{\sqrt\pi}\,
     \Gamma\left(\frac{p+1}{2}\right)+o_p(1).
\end{equation}
For every fixed real $p>4$ we have
\begin{equation}\label{eq:lower-moment}
 \frac{3}{\pi}\int_{\mathbb{X}}|\phi(z)|^p\,\mathrm{d}\mu(z)
 \ge \frac{2^{p/2}}{\sqrt\pi}\,
     \Gamma\left(\frac{p+1}{2}\right)-o_p(1).
\end{equation}
For any fixed measurable set $\mathcal K\subset\mathbb X$ of positive
area, both estimates hold with the left hand side replaced by
$\frac{1}{\mu(\mathcal K)}\int_{\mathcal K}|\phi(z)|^p\,\mathrm{d}\mu(z)$.
The error terms may then depend on $\mathcal K$.
\end{corollary}

In particular,
\[
 \frac3\pi\int_{\mathbb{X}}|\phi(z)|\,\mathrm{d}\mu(z)\sim\sqrt{\frac2\pi},
 \quad
 \frac3\pi\int_{\mathbb{X}}|\phi(z)|^3\,\mathrm{d}\mu(z)\sim\frac{2\sqrt2}{\sqrt\pi}.
% \quad
% \frac3\pi\int_{\mathbb{X}}|\phi(z)|^4\,\mathrm{d}\mu(z)\sim3 .
\]
For $p=2k$ the Gaussian moment is $(2k)!/(2^k k!)$. Thus
\[
 \frac3\pi\int_{\mathbb{X}}|\phi(z)|^6\,\mathrm{d}\mu(z)\ge15-o(1),
 \quad
 \frac3\pi\int_{\mathbb{X}}|\phi(z)|^8\,\mathrm{d}\mu(z)\ge105-o(1).
% \quad
% \frac3\pi\int_{\mathbb{X}}|\phi(z)|^{10}\,\mathrm{d}\mu(z)\ge945-o(1).
\]

Berry's model \cite{Berry} also predicts the joint distribution
of the values of $\phi$ at points within distance $O(1/T)$ of a
random point $z$. We follow the formulation of Ingremeau
\cite{Ingremeau} and its extension to manifolds of negative
curvature by Ingremeau and Rivera \cite{IR}.

Write $z=x+iy$ in the standard fundamental domain $|x|\le 1/2$,
$|z|\ge1$, and regard $\phi$ as a $\Gamma$-invariant function on
$\mathbb H$. We identify $\mathbb R^2$ with $\mathbb C$. For
$w=u+iv=re^{i\theta}$, let
\begin{equation}\label{eq:field}
 F_{T,z}(w)=x+y\,\frac{i+\cos\theta\sinh(r/T)}
                       {\cosh(r/T)-\sin\theta\sinh(r/T)},\qquad
 H_{T,z}(w)=\phi(F_{T,z}(w)).
\end{equation}
Thus $F_{T,z}(w)$ lies at hyperbolic distance $r/T$ from $z$ on
the geodesic issuing from $z$ at angle $\theta$ to the positive real
axis. For fixed $w$ we have
\[
 F_{T,z}(w)=z+\frac{y}{T}w+O_w\left(\frac{y}{T^2}\right).
\]

Let $H$ be the Gaussian plane wave, that is, the centered smooth
real Gaussian field on $\mathbb R^2$ with covariance
\begin{equation}\label{eq:covariance}
 \mathbb E[H(w_1)H(w_2)]=J_0(|w_1-w_2|),
\end{equation}
where $\mathbb E$ denotes expectation with respect to the law of $H$
and $J_0$ is the Bessel function of order zero.

We write $C^\infty_{\rm loc}(\mathbb R^2)$ for the space of smooth
real functions on $\mathbb R^2$ with the topology given by
\[
 h_n\xrightarrow{C^\infty_{\rm loc}} h
 \quad\Longleftrightarrow\quad
 \lim_{n\to\infty}\sup_{\substack{w\in\mathbb R^2\\ |w|\le R}}
    |\partial^\alpha h_n(w)-\partial^\alpha h(w)|=0
 \quad\text{for every } R>0,\ \alpha\in\mathbb Z_{\ge0}^2.
\]
Here $\partial^\alpha=\partial_u^{\alpha_1}\partial_v^{\alpha_2}$
and $\partial^{(0,0)}h=h$.

The local weak form of Berry's conjecture predicts that $H_{T,z}$
converges in distribution to $H$ in this space when $z$ is chosen
uniformly in a fixed region of $\mathbb X$. We prove the following
more general result.

% Let $\xi_1,\ldots,\xi_N$ be equally spaced on $S^1$ and let
% $a_1,b_1,\ldots,a_N,b_N$ be independent standard real Gaussian
% variables. The sums of plane waves
% \[
%  H_N(w)=\frac{1}{\sqrt N}\sum_{j=1}^N
%  \big(a_j\cos(w\cdot\xi_j)+b_j\sin(w\cdot\xi_j)\big)
% \]
% converge to $H$ in finite-dimensional distributions. Indeed, the
% fields $H_N$ are centered Gaussian and averaging over the coefficients gives
% \[
%  \mathbb E[H_N(w_1)H_N(w_2)]
%  =\frac1N\sum_{j=1}^N\cos\big((w_1-w_2)\cdot\xi_j\big)
%  \longrightarrow J_0(|w_1-w_2|).
% \]

\begin{theorem}\label{thm:berry}
Let $\mathcal{K}\subset\mathbb{X}$ be a fixed measurable set of positive area.
For any fixed $m\ge1$, $w_1,\ldots,w_m\in\mathbb C$ and
$t_1,\ldots,t_m\in\mathbb R$,
we have
\[
 \frac{1}{\mu(\mathcal{K})}\int_{\mathcal{K}}
 \exp\left(2\pi i\sum_{j=1}^m t_j\phi\left(z+\frac{y}{T}w_j\right)\right)
 \,\mathrm{d}\mu(z)
 =\exp\left(-2\pi^2\sum_{1\le j,k\le m} t_jt_kJ_0(|w_j-w_k|)\right)+o(1).
\]
More generally, for any fixed $\psi\in L^1(\mathbb{X},\mathrm{d}\mu(z))$
and any bounded continuous functional $\Phi$ on
$C^\infty_{\rm loc}(\mathbb R^2)$, we have
\begin{equation}\label{eq:berry-test}
 \int_{\mathbb{X}}\psi(z)\Phi(H_{T,z})\,\mathrm{d}\mu(z)
 =\left(\int_{\mathbb{X}}\psi(z)\,\mathrm{d}\mu(z)\right)
    \mathbb E[\Phi(H)]+o(1).
\end{equation}
Formula \eqref{eq:berry-test} also holds with $H_{T,z}(w)$ replaced by
$H_{T,z}(O(z)w)$ for any fixed measurable map
$O:\mathbb{X}\to\mathrm O(2)$, where $\mathrm O(2)$ is the group
of real orthogonal $2\times2$ matrices.
\end{theorem}

Thus the shifted values converge jointly to a centered Gaussian vector
with covariance matrix $\big(J_0(|w_j-w_k|)\big)_{1\le j,k\le m}$.
Taking $\psi=\mathbf1_{\mathcal K}/\mu(\mathcal K)$ in
\eqref{eq:berry-test}, we obtain convergence in law of $H_{T,z}$ to
$H$ for $z$ chosen uniformly in $\mathcal K$. Evaluation at the origin
gives the standard Gaussian limit for $\phi(z)$. 
% The convergence of the distribution functions is uniform since the limit is continuous.

\subsection{Nodal domains}

The nodal domains of $\phi$ are the connected components of
$\{z\in\mathbb X:\phi(z)\ne0\}$. The reflection $\iota(z)=-\bar z$
permutes them since $\phi\circ\iota=\pm\phi$. Following Ghosh,
Reznikov and Sarnak \cite[\S2.1]{GRS}, we call a nodal domain $D$
inert if $\iota(D)=D$ and split otherwise.

Let $N(\phi)$ be the number of nodal domains of $\phi$. For
$\mathcal K\subset\mathbb X$ let $N_{\mathcal K}(\phi)$ count
the domains meeting $\mathcal K$, and for open $U\subset\mathbb X$
let $N(\phi;U)$ count those whose closures in $\mathbb X$ lie in $U$.
We write $N_{\mathrm{split}}(\phi)$, $N_{\mathcal K,\mathrm{split}}(\phi)$
and $N_{\mathrm{split}}(\phi;U)$ for the corresponding counts of
split domains, counting the two members of each pair separately.

Let $c_{\mathrm{NS}}>0$ be the Nazarov--Sodin constant for the
Gaussian plane wave in \eqref{eq:covariance}. It is the limiting
mean number of nodal domains per unit area in disks of increasing
radius (see Section~\ref{sec:constant}). The simulations of
Beliaev and Kereta \cite{BelKer} give $4\pi c_{\mathrm{NS}}\approx0.0589$,
or $c_{\mathrm{NS}}\approx0.00469$.

\begin{theorem}\label{thm:nodal}
On the modular surface we have
\begin{equation}\label{eq:nodal-main}
 N_{\mathrm{split}}(\phi)\sim N(\phi)\sim
     \frac{\pi}{3}c_{\mathrm{NS}}T^2 .
\end{equation}
For every fixed nonempty open set $U\subset\mathbb{X}$ we have
\begin{equation}\label{eq:open-count}
 N_{\mathrm{split}}(\phi;U)\sim N(\phi;U)\sim
     \mu(U)c_{\mathrm{NS}}T^2 .
\end{equation}
For every fixed closed set $\mathcal{K}\subset\mathbb{X}$ of positive area we have
\[
 N_{\mathcal{K},\mathrm{split}}(\phi)\sim N_{\mathcal{K}}(\phi)\sim
     \mu(\mathcal{K})c_{\mathrm{NS}}T^2 .
\]
If $\mathcal{K}$ is closed and $\mu(\mathcal{K})=0$, then $N_{\mathcal{K}}(\phi)=o_{\mathcal{K}}(T^2)$.
\end{theorem}

For a compact set $\mathcal K$ with nonempty interior, the main
terms for $N_{\mathcal K,\mathrm{split}}(\phi)$ and
$N_{\mathrm{split}}(\phi;\mathcal K^\circ)$ differ by
$\mu(\partial\mathcal K)c_{\mathrm{NS}}T^2$. We also show that
$\gg_{\mathcal K}T^2$ split domains with closure in $\mathcal K^\circ$
have diameter at most $8/T$ and boundary consisting of a single
smooth simple closed curve.

For even forms on $\mathbb{X}$, the prediction of Ghosh, Reznikov
and Sarnak \cite{GRS2} reads
\[
 N_{\mathrm{split}}(\phi)\sim \mu(\mathbb{X})\frac{c}{4\pi}\,(1/4+T^2),
\]
where $c$ is the constant for random spherical harmonics on the unit
sphere. Since $c=4\pi c_{\mathrm{NS}}$ by \eqref{eq:spherical} and
$\mu(\mathbb{X})=\pi/3$, \eqref{eq:nodal-main} gives the predicted
asymptotic formula for $N_{\mathrm{split}}(\phi)$. If $\phi$ is the
$k$th even form in the ordering of \cite{GRS}, then
$1/4+T^2\sim24k$ and hence $N(\phi)\sim2ck$.

\subsection{A spectral criterion for Gaussianity}

To prove Theorem~\ref{thm:berry}, we first choose $z$ with a smooth
probability density supported in a coordinate disk. Every subsequential
limit of the laws of $H_{T,z}$ is stationary. We determine its covariance
on almost every ergodic component by averaging products of even angular
modes of $\phi$. For an average of $N$ terms the mean square error tends
to $1/N$ as $T\to\infty$ by Lemma~\ref{lem:angular}. Letting $N\to\infty$
then gives \eqref{eq:covariance} on almost every component. To deduce
Gaussianity we use the following criterion.

Let $\sigma$ be normalized arclength on $S^1$. By rotational
invariance and symmetry,
\begin{equation}\label{eq:bessel-circle}
 J_0(|w|)=\frac{1}{2\pi}\int_0^{2\pi}e^{i|w|\cos\theta}\,\mathrm{d}\theta
 =\int_{S^1}e^{i w\cdot\xi}\,\mathrm{d}\sigma(\xi)
 =\widehat\sigma\left(\frac{w}{2\pi}\right).
\end{equation}
All actions preserve probability and are jointly measurable, so the
associated unitary representations are strongly continuous. For an
action of $\mathbb R^2$ write $\pi(x)Y$ for the translate of
$Y\in L^2$ and define its spectral measure by
\[
 \langle\pi(x)Y,Y\rangle=\int_{\mathbb R^2}e^{2\pi i x\cdot\xi}\,\mathrm{d}\sigma_Y(\xi).
\]
In particular, \eqref{eq:covariance} and \eqref{eq:bessel-circle}
show that the spectral measure of $H$ is normalized arclength on the
circle of radius $1/(2\pi)$. The rescaled field $w\mapsto H(2\pi w)$
has spectral measure $\sigma$.

\begin{theorem}\label{thm:gaussian}
Let $\mathbb R^2$ act ergodically by measure preserving transformations on a standard
probability space. Suppose that $X_1,\ldots,X_m$ are real $L^2$ vectors and that their
spectral measures are bounded by constant multiples of $\sigma$. Then all their
translates are jointly centered Gaussian.
\end{theorem}

Here joint Gaussianity means that every finite real linear
combination has a Gaussian distribution, possibly of variance zero.
The ergodicity assumption is essential. For example, let $\xi$ and
$\theta$ be independent and uniformly distributed on $S^1$ and
$[0,2\pi]$, respectively. The stationary field
$\sqrt2\cos(2\pi x\cdot\xi+\theta)$ is bounded and has covariance
$J_0(2\pi|x-y|)$. The line spanned by $\xi$ is invariant under translations.

We prove Theorem~\ref{thm:gaussian} by contradiction. If it fails,
we can choose a non-Gaussian process maximizing the normalized
difference of characteristic functions in \eqref{eq:functional}.
We observe this process and finitely many other variables on a
cube of side $2R$. In the covering argument, $m$ denotes the
number of parameters in the choice of coordinates. We estimate
how many balls of fixed radius in normalized $L^2$ are needed
to cover a set of observations of probability at least $1/2$.
For any fixed $0<\epsilon<1$ we obtain, along a sequence of radii,
an upper bound $O_\epsilon(R^{m+1+\epsilon})$ and a lower bound
$\gg R^{m+2}$. In the upper bound, the linear part of the
displacement between nearby observations has at most $m+1$
parameters. In the lower bound, the choice of coordinates contributes
$R^m$ and the fourth moment identity in Lemma~\ref{lem:wick}
contributes $R^2$.

\Needspace{10\baselineskip}
\subsection{Previous work}

\subsubsection{Berry's random wave conjecture}

The local weak formulations of Berry's conjecture in
\cite{Ingremeau,IR} concern chaotic billiards in Euclidean domains
and compact manifolds of negative curvature, respectively.
On the modular surface, Hejhal and Rackner \cite{HR} found that
histograms of Maass cusp form values in several rectangles agreed
well with a Gaussian distribution.
Humphries \cite{Humphries} formulated the Gaussian moments conjecture
for fixed compact sets of positive area with boundary of measure zero.
Lewis \cite[Theorem~1]{Lewis} obtained a local Gaussian plane wave limit
for a density-one family of Hecke--Maass cusp forms when the center
is sampled in a band moving up the cusp.
On $\mathbb{X}$, Iwaniec and Sarnak \cite{IS,Sarnak04} proved
$T^{1/6-\epsilon}\ll_\epsilon\|\phi\|_\infty\ll_\epsilon T^{5/12+\epsilon}$,
with the lower bound coming from the cusp.

Rudnick and Sarnak \cite{RudnickSarnak} conjectured that the
$L^2$ mass of Laplace eigenfunctions on a compact negatively curved
manifold becomes equidistributed as the eigenvalue tends to infinity.
For earlier work on forms with complex multiplication, dihedral
Maass forms and their Rankin--Selberg $L$-functions, see
\cite{Sarnak01,LiuYe,Blomer,LauLiuYe,LauLiuYe2}.
On $\mathbb{X}$, the quantum unique ergodicity theorem of
Lindenstrauss \cite{Lindenstrauss} and Soundararajan \cite{Sound}
gives the predicted second moment of $\phi$ against any fixed
$\psi\in C_c^\infty(\mathbb{X})$. Huang \cite{HuangQUE}, Thorner
\cite{Thorner} and Zenz \cite{ZenzQUE} independently obtained a
logarithmic saving. Under the generalized Lindel\"of hypothesis
for the relevant $L$-functions, and hence also under the generalized
Riemann hypothesis, the error is $O_{\psi,\epsilon}(T^{-1/2+\epsilon})$
\cite{Watson,Sarnak03,BHMWW}. For a survey of arithmetic
quantum chaos, see Sarnak \cite{Sarnak95}.

Watson \cite{Watson} proved the cubic moment bound
$\int_{\mathbb{X}}\phi(z)^3\,\mathrm{d}\mu(z)\ll_\epsilon T^{-1/6+\epsilon}$.
For fixed $\psi\in C_c^\infty(\mathbb{X})$, Huang \cite{HuangCubic}
proved $\int_{\mathbb{X}}\psi(z)\phi(z)^3\,\mathrm{d}\mu(z)
\ll_{\psi,\epsilon}T^{-1/12+\epsilon}$.
Guo \cite{Guo} later obtained Watson's exponent in the weighted case.

Sarnak and Watson studied the fourth moment via the spectral expansion
of $\phi^2$ (see \cite{Sarnak03} and \cite[Remark~3.3]{Humphries}).
Buttcane and Khan \cite{BK} proved the predicted asymptotic with a
power saving under the generalized Lindel\"of hypothesis.
Humphries and Khan \cite{HKD} obtained an unconditional asymptotic
with a power saving for a family of dihedral Maass forms.
At level one, Ki \cite{Ki} improved the bound
$\|\phi\|_{L^4(\mathbb{X})}\ll_\epsilon T^{3/152+\epsilon}$
of Humphries and Khan \cite{HK} to
$\|\phi\|_{L^4(\mathbb{X})}\ll_\epsilon T^\epsilon$.
Zhu \cite{Zhu} established the fourth moment asymptotic for every
fixed bounded continuous weight.
%Using this result,
Gou and Wang \cite{GW} evaluated the joint moments of order at most four at the
scale $1/T$. For two orthogonal forms $\phi_1,\phi_2$, Hua, Huang
and Li \cite{HHL} obtained an asymptotic formula for
$\int_{\mathbb X}\phi_1(z)^2\phi_2(z)^2\,\mathrm{d}\mu(z)$ with a logarithmic
saving under the generalized Riemann hypothesis and the Ramanujan
conjecture.

For Eisenstein series, Luo and Sarnak \cite{LuoSarnak} proved
quantum unique ergodicity. Spinu \cite{Spinu} bounded the fourth
moment of $E(z,1/2+iT)$ on any fixed compact set $\mathcal{K}$ by
$O_{\mathcal{K},\epsilon}(T^\epsilon)$. Building on Spinu's work,
Humphries \cite{Humphries} obtained the sharp upper bound
$O((\log T)^2)$ for the fourth moment of a fixed truncation.
Djankovi\'c and Khan \cite{DK,DK2} proved asymptotic formulas for
the regularized and truncated fourth moments, respectively.

\subsubsection{Nodal domains}

For even forms on the modular surface, Ghosh, Reznikov and Sarnak
\cite{GRS} proved $T\ll N(\phi)-N_{\mathrm{split}}(\phi)\ll T\log T$
and asked how to produce split domains. For odd forms all domains
are split.

Let $\beta$ be a fixed compact segment of positive length on the
imaginary axis above $i$. For even forms on $\mathbb X$, the method
of Jang and Jung \cite{JJ} for compact arithmetic triangle surfaces
gives $N_\beta(\phi)\to\infty$ as $T\to\infty$.
Jung \cite{Jung} proved $N_\beta(\phi)\gg_{\beta,\epsilon}T^{1/8-\epsilon}$
for almost all even forms in short spectral intervals.
Huang \cite{HuangCMP} obtained an analogous bound for almost all
members of a dihedral family. Zenz \cite[Theorem~1.1]{Zenz} proved
$N_\beta(\phi)\gg_{\beta,\epsilon}T^{1/6-\epsilon}$ for every even
Hecke--Maass cusp form on $\mathbb X$.

For $E(z,1/2+iT)$, Jung and Young \cite[Corollary~1.2]{JY} proved
that $\gg_\epsilon T^{1/51-\epsilon}$ nodal domains meet $i[1,3]$.
For any $\beta$ as above, Zenz \cite[Corollary~3.3]{Zenz} obtained
the lower bound $\gg_{\beta,\epsilon}T^{1/3-\epsilon}$.

Ingremeau \cite{Ingremeau} counted small nodal domains by local
limits and bounded the number of large ones in dimension two by
the nodal length. We use the reciprocal area formula of Nazarov
and Sodin \cite{NS16} and an area bound valid throughout the cusp.

For finite sums of plane waves, Romaniega and Sartori \cite{RS}
obtained local Gaussian limits and nodal asymptotics in growing
Euclidean balls under assumptions on the directions and coefficients.
For eigenfunctions on the square torus, Gladden \cite{Gladden}
assumed two arithmetic estimates and deduced nodal asymptotics
from the vanishing of the largest Fourier coefficient. If the angular
measures also converge, he obtained local Gaussian limits.

\subsubsection{Spectral criteria for Gaussianity}

For an ergodic transformation or an ergodic real flow, Foia\c{s}
and Str\u{a}til\u{a} \cite{FS} proved Gaussianity for complex vectors
with atomless spectral measure supported on a Kronecker set.
In the terminology of Lema\'nczyk, Parreau and Thouvenot \cite{LPT}
for a single automorphism, Theorem~\ref{thm:gaussian} asserts the
Foia\c{s}--Str\u{a}til\u{a} property of arclength for actions of
the plane. For locally compact abelian groups, the criteria of
Parreau \cite[Theorems~1 and~2]{Parreau} require concentration on
an algebraically independent set. No set of positive arclength has
this property. Indeed, choose three disjoint subarcs of a short arc
on each of which the set has positive measure. On the product of
these subarcs the map $(\xi_1,\xi_2,\xi_3)\mapsto\xi_1+\xi_2+\xi_3$
has rank two. A local change of variables and Fubini's theorem give
two distinct triples in the same fiber. They cannot be permutations
of each other since the subarcs are disjoint.

\subsection{Further remarks}

\begin{remark}\label{rem:fourth}
Of Zhu's results \cite{Zhu} we need only the upper bound
\eqref{eq:zhu} for the global fourth moment. Under the generalized Lindel\"of hypothesis
for the relevant $L$-functions, this follows for either parity from
Buttcane and Khan \cite[Theorem~1.1]{BK}.
\end{remark}

\begin{remark}\label{rem:joint}
We can also prove the joint value distribution
predicted by the mixed moment conjecture of Hua, Huang and Li
\cite{HHL}. Let $\phi_1,\ldots,\phi_J$ be pairwise orthogonal real-valued
Hecke--Maass cusp forms of mean square one, with spectral parameters
$T_1,\ldots,T_J$. Choose $z$ uniformly in any fixed measurable
subset of $\mathbb X$ of positive area. For fixed $J$, as
$\min_{1\le j\le J}T_j\to\infty$, the values $\phi_1(z),\ldots,\phi_J(z)$
converge jointly to independent standard Gaussian variables.
% More generally, rescaling each $\phi_j$ about the same point $z$
% on the scale $1/T_j$ gives independent copies of $H$ in the limit.

Fix $a_1,\ldots,a_J\in\mathbb R$, not all zero, and let
$T=\max_{1\le j\le J,\,a_j\ne0}T_j$. For any fixed nonempty open set
$U\subset\mathbb X$, the function $\sum_{j=1}^J a_j\phi_j(z)$ has
$\gg T^2$ nodal domains whose closures lie in $U$. If the forms with
$a_j\ne0$ have the same parity, the same lower bound holds for split domains.
\end{remark}

\begin{remark}\label{rem:level}
For any fixed positive integer $q$, write
$\mathbb X_0(q)=\Gamma_0(q)\backslash\mathbb H$. Let $\phi$ be a
real-valued Maass cusp form of trivial character and mean square one
on $\mathbb X_0(q)$ which is an eigenfunction of all Hecke operators
away from $q$. For both newforms and oldforms we obtain
\[
 \frac{1}{\mu(\mathbb X_0(q))}\int_{\mathbb X_0(q)}
      |\phi(z)|^4\,\mathrm{d}\mu(z)=3+o_q(1).
\]
Hence Theorems~\ref{thm:values}, \ref{thm:berry} and \ref{thm:nodal}
extend to $\mathbb X_0(q)$ with $\mu(\mathbb X_0(q))$ in place of $\pi/3$.
\end{remark}

\begin{remark}\label{rem:compact}
Let $M$ be a fixed compact arithmetic surface associated with an
Eichler order in an indefinite quaternion division algebra over
$\mathbb Q$. For real-valued Hecke--Maass forms of mean square one
on $M$, we can prove the same fourth moment asymptotic as in
Remark~\ref{rem:level} and hence extend all three theorems to $M$.
%The involution defining split domains on $M$ comes from a unit of reduced norm~$-1$.
\end{remark}

\begin{remark}\label{rem:eisenstein}
Let $E(z,s)$ be the Eisenstein series on $\mathbb X$ with leading
term $y^s$. The function
\[
 f_T(z)=\left(\frac{\pi}{6\log T}\right)^{1/2}
        \frac{\xi(1+2iT)}{|\xi(1+2iT)|}\,E(z,\tfrac12+iT),
 \qquad \xi(s)=\pi^{-s/2}\Gamma(s/2)\zeta(s),
\]
is real-valued by the functional equation. Using the asymptotic
formula of Djankovi\'c and Khan \cite[Theorem~1.2]{DK2} for the
fourth moment of the truncated series, we can extend
Theorems~\ref{thm:values} and~\ref{thm:berry} to $f_T$.
For $0<p\le4$, the mean of $|f_T|^p$ over any fixed relatively
compact measurable set of positive area tends to the Gaussian
moment in \eqref{eq:abs-moment}. 
We can also obtain
$N_{\mathrm{split}}(f_T)\sim(\pi/3)c_{\mathrm{NS}}T^2$ and the local
formulas of Theorem~\ref{thm:nodal} for split nodal domains.
\end{remark}

% \begin{remark}\label{rem:phase}
% Let $\Phi_0$ be the lift of $\phi$ to the unit tangent bundle
% $\Gamma\backslash\mathrm{PSL}_2(\mathbb R)$ of $\mathbb X$.
% For $j\ge1$, let $\Phi_j$ be the form of weight $2j$ obtained by
% applying the Maass raising operator $j$ times to $\Phi_0$ and
% normalizing it to have mean square one. Choose a point $g$ uniformly
% from any fixed measurable subset of the unit tangent bundle with
% positive Haar measure. For each fixed $m\ge1$, Theorem~\ref{thm:berry}
% gives the joint convergence in distribution
% \[
%  \big(\Phi_0(g),\Phi_1(g),\ldots,\Phi_m(g)\big)
%  \xrightarrow{\mathrm{d}}
%  \left(Z_0,\frac{Z_1+iZ_2}{\sqrt2},\ldots,
%              \frac{Z_{2m-1}+iZ_{2m}}{\sqrt2}\right),
% \]
% where $Z_0,\ldots,Z_{2m}$ are independent standard real Gaussian
% variables.
% \end{remark}

\subsection*{Structure of the paper}

In Section~\ref{sec:application} we use the determinant identities
of Gou and Wang \cite[(2.6)--(2.7)]{GW} to prove \eqref{eq:angular-end}.
This estimate determines the spectral measure on almost every ergodic
component of a limiting field. We then apply Theorem~\ref{thm:gaussian}
to prove Theorem~\ref{thm:berry} and deduce Theorem~\ref{thm:values}
and Corollary~\ref{cor:moments}.

In Section~\ref{sec:nodal} we deduce Theorem~\ref{thm:nodal} from
Theorem~\ref{thm:berry} by integrating the reciprocal area of the
nodal domain containing $z$. The vanishing of the constant Fourier
coefficient of $\phi$ gives $\mu(D)\gg T^{-2}$ even in the cusp.

The proof of Theorem~\ref{thm:gaussian} begins in Section~\ref{sec:fourth}
with a fourth moment identity and the choice of an extremal process.
In Section~\ref{sec:group} we construct a Lie group of automorphisms
and use quadratic relations among the frequencies to choose commuting
directions in its Lie algebra. In Section~\ref{sec:compare} we use
these relations and Plancherel's formula to show that the limiting
displacement between nearby observations is affine. In
Section~\ref{sec:cover} we count the possible linear parts to obtain
the upper bound for the covering number. For the lower bound we
apply the fourth moment identity on a common translate of the plane.

\subsection*{Notation}

We write $|D|$ for the Lebesgue measure of a set $D$ in Euclidean
space. All probability spaces are standard. We denote expectation
on $(\Omega,\mathbb P)$ by
$\mathbb E Y=\int_\Omega Y(\omega)\,\mathrm{d}\mathbb P(\omega)$
and use $\mathbb E_P$ to specify the measure $P$ when necessary.
For a right action we write
$(\pi(g)Y)(\omega)=Y(\omega g)$. The inner product is linear in the
first argument. Write $e(t)=e^{2\pi i t}$. For $h\in L^1(\mathbb R^d)$
and a finite Borel measure $\alpha$ on $\mathbb R^d$ we use
\[
 \widehat h(\xi)=\int_{\mathbb R^d}h(x)e(-x\cdot\xi)\,\mathrm{d}x,
 \qquad
 \widehat\alpha(\xi)=\int_{\mathbb R^d}e(-x\cdot\xi)\,\mathrm{d}\alpha(x).
\]
The spectral measure $\sigma_Y$ includes the mass at zero from
the invariant projection of $Y$. A joining is a probability measure on a product
with the prescribed marginals, invariant under the diagonal action.

Implied constants may depend on fixed test functions and, in the proof
of Theorem~\ref{thm:gaussian}, on the maximizing law and the chosen
bases. The table lists the main notation for this proof.

\begin{center}
\begin{minipage}{\linewidth}
\centering
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llr@{}}
\hline
Symbol & Meaning & Subsection\\
\hline
$X$ & A variable with the maximizing law & \ref{sec:optimizer}\\
$M_X,\ V_X$ & A compressed multiplication operator and its spectral subspace & \ref{sec:projection}\\
$\mathbf X$ & The tuple consisting of $X$ and an orthonormal basis of $V_X$ & \ref{sec:finite}\\
$G,\ \mathfrak g$ & The group of automorphisms and its Lie algebra & \ref{sec:finite}\\
$\mathcal M,\ \mathcal H$ & The union of the $G$-orbits of the tuple entries and its closed span & \ref{sec:finite}\\
$Q$ & The quadratic form defined by the derivatives of $\mathbf X$ & \ref{sec:finite}\\
$P_B$ & The generator $(2\pi i)^{-1}\mathrm{d}\pi(B)$ on $\mathcal H$ & \ref{sec:quadratic}\\
$E\subseteq F$ & The spatial plane and the space of commuting directions & \ref{sec:directions}\\
$I_F$ & Polynomial relations of degree at most two on the spectrum & \ref{sec:quadratic}\\
$\mathcal D(F)$ & Linear maps tangent to the relations in $I_F$ & \ref{sec:quadratic}\\
$\mathcal D_0(F)$ & Maps in $\mathcal D(F)$ vanishing on $E$ & \ref{sec:directions}\\
$L$ & A change of coordinates on $F$ fixing $E$ pointwise & \ref{sec:directions}\\
$D_s$ & The cube $(-s,s)^d$ in $F$ & \ref{sec:normals}\\
$\rho$ & A measure dominating the spectral measures on $F^*$ & \ref{sec:normals}\\
$\zeta,\ \xi$ & A joint frequency and its restriction to $E$ & \ref{sec:normals}\\
$n_\ell$ & The normals to the relations defining $F$ & \ref{sec:normals}\\
$\nu_v$ & The limiting joining at $v\in F$ & \ref{sec:empirical}\\
$c_{\alpha\beta}$ & The mixed spectral density in $\nu_v$ & \ref{sec:constancy}\\
$d(v)$ & The distance between the tuples in $\nu_v$ & \ref{sec:alignment}\\
$m$ & The dimension of $\mathcal D_0(F)$ & \ref{sec:upper}\\
\hline
\end{tabular}
\end{minipage}
\end{center}

\Needspace{7\baselineskip}

\section{Berry's random wave conjecture}\label{sec:application}

The two-point function of a stationary limit of $H_{T,z}$ determines
only the average of the spectral measures of its ergodic components.
To apply Theorem~\ref{thm:gaussian}, we need to identify the
measure on almost every component. We average products of two
angular modes whose indices differ by $2k$. On almost every
component, each limiting product has the same expectation, a
Fourier coefficient of the spectral measure by \eqref{eq:conditional-mode}.
The mean square estimate \eqref{eq:angular-end} determines this coefficient.

\subsection{A finite average of angular modes}\label{sec:correlations}

Let $B$ be a relatively compact disk in the regular part of
$\mathbb X$ such that $\overline B$ lies in a coordinate patch
which lifts isometrically to $\mathbb H$. On this lift we write
$z=x+iy$ and define $F_{T,z}$ and $H_{T,z}$ by \eqref{eq:field}.
The isometry $\zeta\mapsto(\zeta-z)/(\zeta-\bar z)$ from $\mathbb H$
to the unit disk sends $z$ to the origin. For $w=re^{i\theta}$,
we get from \eqref{eq:field}
\[
 \frac{F_{T,z}(w)-z}{F_{T,z}(w)-\bar z}
      =-i e^{i\theta}\tanh\frac{r}{2T}.
\]
The derivative of the isometry at $z$ is $-i/(2y)$, and the
distance from the origin to a point of modulus $\rho$ in the disk
is $2\operatorname{arctanh}\rho$. Thus $F_{T,z}$ gives geodesic
polar coordinates of radius $r/T$ and initial angle $\theta$.
It maps $\mathbb R^2$ bijectively onto $\mathbb H$.
In particular, for $z$ in a compact subset of $B$ and each fixed
$R>0$, $F_{T,z}$ embeds $\overline{B(0,R)}$ into $B$ for all
sufficiently large $T$.

Fix a nonnegative $\psi\in C_c^\infty(B)$ with
$\int_B\psi(z)\,\mathrm{d}\mu(z)=1$.
Let
\[
 D=-\frac{iy}{T}(\partial_x,\partial_y),\qquad D_\pm=D_1\pm iD_2,\qquad
 U_0=\phi,\qquad U_{\pm j}=D_\pm^j\phi \quad (j\ge1).
\]
Since $\phi$ is real, we have $\overline{U_j}=(-1)^j U_{-j}$.
For integers $N\ge1$ and $k\ge0$ let
\begin{equation}\label{eq:angular-average}
 A_{N,k}(z)=\frac1N\sum_{j=1}^N U_{2(j+k)}(z)\overline{U_{2j}(z)}.
\end{equation}

\begin{lemma}\label{lem:angular}
For fixed $N\ge1$ and $k\ge0$ we have
\begin{equation}\label{eq:angular-end}
 \int_B\psi(z)|A_{N,k}(z)-\mathbf1_{k=0}|^2\,\mathrm{d}\mu(z)
 =\frac1N+o(1).
\end{equation}
\end{lemma}

One can deduce the lemma by differentiating the two-point and
four-point formulas of Gou and Wang \cite[Theorem~2.1]{GW} at the
origin. We give a direct proof following their argument for
\cite[(2.6)--(2.7)]{GW}. In the fourth moment we need only the
case of even indices with sum zero.

\begin{proof}
We use the microlocal quantum unique ergodicity theorem of
Lindenstrauss \cite[Theorem~1.4]{Lindenstrauss} and
Soundararajan \cite[Theorem~1]{Sound} together with the upper bound
\begin{equation}\label{eq:zhu}
 \limsup_{T\to\infty}\int_{\mathbb{X}}|\phi(z)|^4\,\mathrm{d}\mu(z)\le\pi
\end{equation}
from Zhu \cite[Theorem~1.1]{Zhu}. Both results apply to individual
forms of either parity. Zhu uses the probability measure
$(3/\pi)\,\mathrm{d}\mu(z)$, which accounts for the factor $\pi/3$
in passing to \eqref{eq:zhu}. We apply quantum unique ergodicity to
$(3/\pi)^{1/2}\phi$, which has norm one in $L^2(\mathbb X,\mathrm{d}\mu(z))$.
Thus for a classical pseudodifferential operator
$P$ of order zero with principal symbol $b$ and kernel compactly
supported in $B\times B$, we have
\begin{equation}\label{eq:microlocal}
 \int_{\mathbb{X}} (P\phi)(z)\phi(z)\,\mathrm{d}\mu(z)
   \longrightarrow\int_B\int_{S^1} b(z,\xi/y)\,\mathrm{d}\sigma(\xi)\,\mathrm{d}\mu(z).
\end{equation}
Indeed $y\partial_x,y\partial_y$ form an orthonormal basis at
$z=x+iy$ for the metric $(\mathrm{d}x^2+\mathrm{d}y^2)/y^2$.
The unit covector with components $\xi$ in the dual basis is
$(\xi_1\,\mathrm{d}x+\xi_2\,\mathrm{d}y)/y$.

We first bound the derivatives of $\phi$ on the scale $1/T$. For
$w=u+iv$ in a fixed disk and $T$ sufficiently large, let
$V_{T,z}(w)=\phi(z+yw/T)$. The eigenfunction equation gives
\[
 -(\partial_u^2+\partial_v^2)V_{T,z}(w)
  =\left(1+\frac1{4T^2}\right)\left(1+\frac vT\right)^{-2}V_{T,z}(w).
\]
For $R>0$ and any multi-index $\alpha$, interior elliptic estimates
give
\[
 \sup_{\substack{w\in\mathbb C\\ |w|\le R}}|\partial^\alpha V_{T,z}(w)|^4
 \ll_{\alpha,R}\int_{B(0,R+1)}|\phi(z+yq/T)|^4\,\mathrm{d}q ,
\]
where $\mathrm{d}q$ is Lebesgue measure on $\mathbb C$.
Let $B'$ be a disk with $\overline{B'}\subset B$. We integrate
against $\mathrm{d}\mu(z)$ on $B'$ and change variables from $z$ to
$z+yq/T$. For $|q|\le R+1$
and $T$ sufficiently large the image lies in $B$, and the hyperbolic
area element changes by a factor $1+O_R(T^{-1})$. Hence the integral is
bounded by \eqref{eq:zhu}. By Taylor's formula in \eqref{eq:field},
\[
 H_{T,z}(w)=V_{T,z}\left(\frac{T}{y}\big(F_{T,z}(w)-z\big)\right),\qquad
 \frac{T}{y}(F_{T,z}(w)-z)=w+O_R(T^{-1})
\]
on $|w|\le R$, also after any fixed number of differentiations
in $w$. Thus for $m\ge0$ we have
\begin{equation}\label{eq:field-bound}
 \int_{B'}\left(\|V_{T,z}\|_{C^m(\overline{B(0,R)})}^4+
       \|H_{T,z}\|_{C^m(\overline{B(0,R)})}^4\right)\,\mathrm{d}\mu(z)
 \ll_{m,R,B'}1 .
\end{equation}
Applying \eqref{eq:field-bound} with $m+1$ in place of $m$ on a
larger disk, we also obtain
\[
 \int_{B'}\|H_{T,z}-V_{T,z}\|_{C^m(\overline{B(0,R)})}^4\,\mathrm{d}\mu(z)
 \ll_{m,R,B'} T^{-4} .
\]

At $w=0$ we have $\partial^\alpha V_{T,z}(0)=(y/T)^{|\alpha|}
\partial^\alpha\phi(z)$.
Each derivative falling on a coefficient $y$ in a product of
$D_1,D_2$ contributes an extra factor $T^{-1}$. By \eqref{eq:field-bound}
and the eigenfunction equation, we have in local $L^4$ for fixed $j$
\begin{equation}\label{eq:modes}
 D_\pm U_j=U_{j\pm1}+O(T^{-1}),\qquad (T^{-2}\Delta-1)U_j=O(T^{-1}).
\end{equation}
Indeed $D_+D_-$ and $D_-D_+$ agree with $T^{-2}\Delta$ up to such
lower order terms, and we may commute $T^{-2}\Delta$ past any fixed
number of factors $D_\pm$ at a cost of $O(T^{-1})$.

For $\xi\in S^1$ write $\zeta=\xi_1+i\xi_2$. We claim that for fixed
integers $a,b$,
\begin{equation}\label{eq:mode-cov}
 U_a U_b\rightharpoonup
 \int_{S^1}\zeta^a(-\zeta)^b\,\mathrm{d}\sigma(\xi)
 =(-1)^b\mathbf1_{a+b=0}
 \qquad\text{in }L^2_{\rm loc}(B).
\end{equation}
For $\chi\in C_c^\infty(B)$ we integrate by parts in
$\int_B\chi(z)U_a(z)U_b(z)\,\mathrm{d}\mu(z)$ to move the derivatives
from $U_b$ to $U_a$. Let $n=|a|+|b|$, $a_\pm=\max(\pm a,0)$ and
$b_\pm=\max(\pm b,0)$. The leading term is
\[
 (-1)^b T^{-n}\int_B\chi(z)y^n\phi(z)\,
  (-i\partial_x+\partial_y)^{a_++b_+}
  (-i\partial_x-\partial_y)^{a_-+b_-}\phi(z)\,\mathrm{d}\mu(z).
\]
The remaining terms are $O(T^{-1})$
by \eqref{eq:field-bound}. For odd $n$ the leading term is also
$O(T^{-1})$, as we see by integrating all $n$ derivatives back. For
$n=2r$ take $P$ in \eqref{eq:microlocal} with principal symbol
\[
 b_P(z,\eta)=\chi(z)
   \left(\frac{\eta_1+i\eta_2}{|\eta|}\right)^{a+b}.
\]
Then $P\Delta^r$ has the same principal symbol as the differential
operator in the integral, including the factor $\chi y^n$.
For $r>0$, the difference has order at most $2r-1$ and contributes
$O(T^{-1})$ by the local derivative estimates and the $L^2$ bound for
operators of order zero. For $r=0$ take $P$ to be multiplication
by $\chi$. We now use $T^{-2r}\Delta^r\phi=(1+1/(4T^2))^r\phi$ and
\eqref{eq:microlocal}. Since the products $U_aU_b$ are locally
bounded in $L^2$, we obtain \eqref{eq:mode-cov}.

We now subtract the three pairings from the fourth moment. We
shall show that for even indices of sum zero the remainder is
independent of the indices up to $o(1)$. For each Laurent
monomial $M=\prod_{j=1}^4\zeta_j^{a_j}$ with
$a_1,\ldots,a_4\in\mathbb Z$, define
\[
 \mathcal R(M)
 =\int_B\psi(z)\prod_{i=1}^4 U_{a_i}(z)\,\mathrm{d}\mu(z)
 -\sum_{\substack{\mathcal P\ \text{pairing}\\\text{of }\{1,2,3,4\}}}
    \prod_{\substack{\{i,j\}\in\mathcal P\\i<j}}
             \big((-1)^{a_j}\mathbf1_{a_i+a_j=0}\big).
\]
We extend $\mathcal R$ by linearity to Laurent polynomials.
By \eqref{eq:mode-cov}, each pairing amounts to integration at
opposite unit vectors, independently for the two pairs.
Write $\xi_j=((\zeta_j+\zeta_j^{-1})/2,(\zeta_j-\zeta_j^{-1})/(2i))$.
For each fixed $M$ we have
\begin{equation}\label{eq:momentum}
 \mathcal R\left(M\sum_{j=1}^4\xi_j\right)=o(1),\qquad
 \mathcal R\big(M\det(\xi_1-\xi_2,\xi_3-\xi_4)\big)=o(1).
\end{equation}
By \eqref{eq:modes} and H\"older's inequality, multiplying $M$ by
$\xi_j$ amounts to replacing $U_{a_j}$ by $D U_{a_j}$ in the
integral with an error of $O(T^{-1})$. Summing over $1\le j\le4$
and integrating by parts, we obtain
\[
 \int_B\psi(z)D\left(\prod_{j=1}^4 U_{a_j}(z)\right)\,\mathrm{d}\mu(z)=O(T^{-1}).
\]
Since $\sum_{j=1}^4\xi_j=0$ in each pairing,
we obtain the first identity in \eqref{eq:momentum}.

For the second identity we use the argument of Gou and Wang
\cite[Section~2.2]{GW} for the div--curl lemma. Let
\[
 J_{ij}=y^{-1}\big(U_{a_j}D U_{a_i}-U_{a_i}D U_{a_j}\big),
 \qquad (i,j)=(1,2),(3,4).
\]
By \eqref{eq:modes} the two vector fields and their Euclidean
divergences are bounded in local $L^2$. Indeed,
\[
 \operatorname{div}J_{ij}
 =\frac{iT}{y^2}\big(U_{a_j}(T^{-2}\Delta-1)U_{a_i}
                   -U_{a_i}(T^{-2}\Delta-1)U_{a_j}\big).
\]
By \eqref{eq:modes} and \eqref{eq:mode-cov} the weak limit of
$J_{ij}$ is
\[
 \frac1y\int_{S^1} 2\xi\,\zeta^{a_i}(-\zeta)^{a_j}\,\mathrm{d}\sigma(\xi).
\]
In the integral $\int_B\psi(z)y^2\det(J_{12}(z),J_{34}(z))\,\mathrm{d}\mu(z)$,
we may replace both fields by their weak limits
at a cost of $o(1)$. Indeed, multiply $J_{12}$ by $\psi$ and
$J_{34}$ by a smooth cutoff supported in $B$ and equal to one on
$\supp\psi$. For each resulting field $J$, the component of
$\widehat J(\eta)$ parallel to $\eta$ satisfies
\[
 \int_{\{\eta\in\mathbb R^2:|\eta|>R\}}|\widehat J_\parallel(\eta)|^2\,\mathrm{d}\eta
 \le\frac{\|\operatorname{div}J\|_2^2}{4\pi^2R^2}\ll R^{-2}.
\]
The perpendicular components at $\eta$ and $-\eta$ are parallel.
Thus by Parseval's formula and Cauchy--Schwarz the part of the
determinant integral with $|\eta|>R$ is $O(R^{-1})$. On
$|\eta|\le R$ the Fourier transforms are uniformly bounded and
converge pointwise by weak convergence. We first let $T\to\infty$
and then let $R\to\infty$.

Multiplying the determinant of the weak limits by $y^2$ gives
the contribution of the pairing $\{\{1,2\},\{3,4\}\}$. In each
of the other two pairings the frequency differences are parallel. Expanding the
determinant before taking limits and using \eqref{eq:modes}, we
obtain the second identity in \eqref{eq:momentum}.

We use the identity
\[
 \begin{aligned}
 4\det(\xi_2,\xi_3)
 &=\det(\xi_1-\xi_3,\xi_2-\xi_4)-\det(\xi_1-\xi_2,\xi_3-\xi_4)\\
 &\quad+\det\Big(\xi_2-\xi_3,\sum_{j=1}^4\xi_j\Big).
 \end{aligned}
\]
By \eqref{eq:momentum} and symmetry in the four indices, we get
$\mathcal R(M\det(\xi_j,\xi_\ell))=o(1)$ for $1\le j,\ell\le4$.
Since $2i\det(\xi_j,\xi_\ell)=\zeta_\ell/\zeta_j-\zeta_j/\zeta_\ell$,
replacing $M$ by $M\zeta_\ell/\zeta_j$ gives
$\mathcal R(M\zeta_\ell^2/\zeta_j^2)=\mathcal R(M)+o(1)$.
If all $a_j$ are even and $\sum_{j=1}^4 a_j=0$, we can reduce them
to zero by transferring two units at a time from a positive
exponent to a negative one. Hence
\[
 \mathcal R(M)=\mathcal R(1)+o(1)
 =\int_B\psi(z)\phi(z)^4\,\mathrm{d}\mu(z)-3+o(1).
\]

In the expansion of $|A_{N,k}|^2$ by \eqref{eq:angular-average}
the four indices are $2(j+k),-2j,-2(\ell+k),2\ell$, with
$1\le j,\ell\le N$. All four indices are even and their sum is zero.
Pairing the first index with the second, third or fourth gives
$\mathbf1_{k=0}$, $\mathbf1_{j=\ell}$ or zero, respectively.
We sum over $1\le j,\ell\le N$, divide by $N^2$ and use \eqref{eq:mode-cov}
for the linear terms to obtain
\begin{equation}\label{eq:angular-error}
 \int_B\psi(z)|A_{N,k}(z)-\mathbf1_{k=0}|^2\,\mathrm{d}\mu(z)
 =\frac1N+\int_B\psi(z)\phi(z)^4\,\mathrm{d}\mu(z)-3+o(1).
\end{equation}

Taking $k=0$ in \eqref{eq:angular-error} and using the nonnegativity
of the left hand side, we obtain for every fixed $N\ge1$
\[
 \liminf_{T\to\infty}\int_B\psi(z)\phi(z)^4\,\mathrm{d}\mu(z)\ge3-\frac1N .
\]
Letting $N\to\infty$ and using a partition of unity, we obtain
\[
 \liminf_{T\to\infty}\int_{\mathbb X}f(z)|\phi(z)|^4\,\mathrm{d}\mu(z)
 \ge 3\int_{\mathbb X}f(z)\,\mathrm{d}\mu(z)
\]
for every nonnegative smooth $f$ compactly supported in the regular
part of $\mathbb X$. Choose $c>0$ so that $1-c\psi\ge0$. We apply this
bound to $f=\eta(1-c\psi)$ for smooth cutoffs $0\le\eta\le1$ with
compact support in the regular part. Letting $\eta$ increase to one
there, we get
\[
 \liminf_{T\to\infty}\int_{\mathbb X}(1-c\psi(z))|\phi(z)|^4\,\mathrm{d}\mu(z)
 \ge 3\int_{\mathbb X}(1-c\psi(z))\,\mathrm{d}\mu(z)=\pi-3c ,
\]
since the elliptic points have area zero. Subtracting this lower
bound from \eqref{eq:zhu} and dividing by $c$ gives the matching
upper bound $3$ for the local fourth moment with weight $\psi$.
Now \eqref{eq:angular-end} follows from \eqref{eq:angular-error}.
\end{proof}

\subsection{The covariance of the ergodic components}\label{sec:decomposition}

Let $z$ have law $\psi(z)\,\mathrm{d}\mu(z)$ on $B$. To prove tightness
in $C^\infty_{\rm loc}$, fix a sequence $T\to\infty$ and
$\epsilon>0$. For integers $m\ge0$
and $R\ge1$ choose $C_{m,R}$ so that
\[
 \mathbb P\big(\|H_{T,z}\|_{C^{m+1}(\overline{B(0,R)})}>C_{m,R}\big)
 \le \epsilon\,2^{-m-R-1}
\]
for all $T$ in the sequence. This is possible by \eqref{eq:field-bound}
and Chebyshev's inequality. The exceptional probabilities sum to at most
$\sum_{m=0}^\infty\sum_{R=1}^\infty\epsilon\,2^{-m-R-1}=\epsilon$. By the Arzel\`a--Ascoli theorem and a diagonal
argument, the set of functions satisfying all these bounds has
compact closure in $C^\infty_{\rm loc}$.

Pass to a subsequence along which $H_{T,z}$ converges in law.
To prove stationarity of the limit, it suffices to check
translation invariance of the joint distributions at
finitely many points. Indeed, the evaluations at rational points
generate the Borel sets of $C^\infty_{\rm loc}$. The derivatives
at these points are limits of finite differences, and a countable
dense set determines the uniform norms on compact disks.

For fixed $a\in\mathbb R^2$ let $z'=F_{T,z}(a)$. By \eqref{eq:field},
$z\mapsto z'$ is an affine change of coordinates differing from the
identity by $O_a(T^{-1})$ in $C^1$ on $B$. Thus the change of
variables in $\psi(z)\,\mathrm{d}\mu(z)$ costs $O_{a,\psi}(T^{-1})$
in total variation. For $|w|\le R$ we have
\[
 F_{T,z'}(w)=z+\frac{y}{T}(a+w)+O_{a,R}(yT^{-2})
            =F_{T,z}\big(a+w+O_{a,R}(T^{-1})\big).
\]
Indeed $q\mapsto T(F_{T,z}(q)-z)/y$ is independent of $z$ and equals
$q+O(T^{-1})$ in $C^1$ on compact sets. Its inverse has the same
estimate there by the inverse function theorem applied with parameter
$1/T$ near zero. On any compact subset of $C^\infty_{\rm loc}$ the
first derivatives are uniformly bounded on $B(a,R+1)$. By tightness,
for each $\delta>0$ we have
\[
 \mathbb P\left(\sup_{\substack{w\in\mathbb C\\ |w|\le R}}
     |H_{T,z'}(w)-H_{T,z}(a+w)|>\delta\right)=o(1).
\]
Along the chosen subsequence, $H_{T,z}(a+\cdot)$ and $H_{T,z'}$
therefore have the same limiting finite-dimensional distributions.
By the change of variables $z\mapsto z'$, these agree with those
of $H_{T,z}$. Hence the limiting law is stationary.

Let $V$ be the limit in law of $w\mapsto H_{T,z}(2\pi w)$ along
this subsequence. By the equation for $V_{T,z}$ and
\eqref{eq:field-bound}, $(\partial_u^2+\partial_v^2+1)V_{T,z}$
tends to zero in probability, uniformly on compact sets. The
estimate for $H_{T,z}-V_{T,z}$ following \eqref{eq:field-bound}
gives the same conclusion for $H_{T,z}$. Rescaling, we obtain
almost surely
\begin{equation}\label{eq:limit-wave}
 -(\partial_u^2+\partial_v^2)V=4\pi^2V.
\end{equation}
By lower semicontinuity and the local fourth moment at the end of
the proof of Lemma~\ref{lem:angular}, we have
$\mathbb E|V(0)|^4\le3$.

For a field $f$ let $(\tau_xf)(w)=f(w+x)$ and
$\pi(x)Z(f)=Z(\tau_xf)$. We use the ergodic decomposition theorem
of Farrell and Varadarajan (see Kechris \cite[Chapter~4]{Kechris}).
Let $\mathbb R^k$ act continuously on a Polish space $\Omega$,
preserving a probability measure $P$. Let $\mathcal I$ denote the
invariant $\sigma$-field. The conditional measures $P_\omega$ given
$\mathcal I$ are invariant and ergodic for almost every $\omega$, and
\[
 P=\int_\Omega P_\omega\,\mathrm{d}P(\omega),\qquad
 \int_\Omega f(\omega')\,\mathrm{d}P_\omega(\omega')
     =\mathbb E_P[f\mid\mathcal I](\omega)\qquad(f\in L^1(P)).
\]
The distribution of $P_\omega$ is unique among decompositions of
$P$ into ergodic measures. Recall also that the ergodic measures
are the extreme points of the convex set of invariant probability
measures.

We apply this decomposition to the law $P$ of $V$ on
$\Omega=C^\infty_{\rm loc}(\mathbb R^2)$. On almost every
ergodic component, $V(0)$ is square integrable and \eqref{eq:limit-wave}
holds almost surely. Let $\rho$ be the spectral measure of $V(0)$
on such a component. For any
$f\in C_c^\infty(\mathbb R^2)$ we test \eqref{eq:limit-wave}
against $f$, integrate by parts and take the mean square on the
component. By the spectral theorem we obtain
\[
  (2\pi)^4\int_{\mathbb R^2}(|\xi|^2-1)^2
             |\widehat f(-\xi)|^2\,\mathrm{d}\rho(\xi)=0.
\]
Since we may choose $\widehat f(-\xi)$ nonzero near any given
frequency, $\rho$ is supported on $S^1$.

For $j\ge0$ let
\[
 Z_j=\left.\left(\frac{\partial_u+i\partial_v}{2\pi i}\right)^j
                          V(w)\right|_{w=0}.
\]
On each such component $Z_j$ is obtained from $V(0)$ by the spectral
multiplier $\zeta^j$, where $\zeta=\xi_1+i\xi_2$ for $\xi\in S^1$. Indeed, the difference quotients converge in
mean square by compactness of the spectral support, and converge
pointwise to the same derivatives by smoothness of the field.
Writing $\mathcal I$ for the invariant $\sigma$-field, we obtain for $j,k\ge0$
\begin{equation}\label{eq:conditional-mode}
 \mathbb E[Z_{2(j+k)}\overline{Z_{2j}}\mid\mathcal I]
 =\int_{S^1}\zeta^{2(j+k)}\overline{\zeta^{2j}}\,\mathrm{d}\rho(\xi)
 =\int_{S^1}\zeta^{2k}\,\mathrm{d}\rho(\xi).
\end{equation}
The last integral is independent of $j$.

For the rescaled field $H_{T,z}(2\pi w)$ the corresponding derivative
is
\[
 \left.(-i\partial_u+\partial_v)^j H_{T,z}(w)\right|_{w=0}
 =U_j(z)+O_{L^4(B,\psi(z)\,\mathrm{d}\mu(z))}(T^{-1}).
\]
Indeed, the estimate following \eqref{eq:field-bound} allows us to
replace $H_{T,z}$ by $V_{T,z}$, and the terms in $D_+^j\phi$ in
which a derivative falls on $y$ are $O(T^{-1})$ in local $L^4$.
Thus along the chosen subsequence
$(U_0,\ldots,U_m)$ converges in law to $(Z_0,\ldots,Z_m)$ for each
fixed $m$. Taking $m=2(N+k)$, we average \eqref{eq:conditional-mode}
over $1\le j\le N$ and apply conditional Jensen's inequality to get
\[
 \mathbb E\left|\int_{S^1}\zeta^{2k}\,\mathrm{d}\rho(\xi)-\mathbf1_{k=0}\right|^2
 \le\mathbb E\left|\frac1N\sum_{j=1}^N Z_{2(j+k)}\overline{Z_{2j}}
                     -\mathbf1_{k=0}\right|^2
 \le\frac1N .
\]
For the second inequality we use \eqref{eq:angular-end} with $N,k$
fixed. The squared modulus is a nonnegative continuous function of
the modes, so lower semicontinuity suffices even without uniform
integrability of the fourth powers. We now let $N\to\infty$ for each
$k\ge0$. Almost surely $\rho$ has mass one and all its nonconstant
even Fourier coefficients vanish, by conjugation for negative indices.
Since $V$ is real, $\rho$ is symmetric and its odd coefficients
vanish as well. By uniqueness of Fourier coefficients,
$\rho=\sigma$ on almost every ergodic component.

\subsection{Proof of Theorem~\ref{thm:berry}}\label{sec:identification}

By Section~\ref{sec:decomposition} and Theorem~\ref{thm:gaussian},
on almost every ergodic component the translates of $V(0)$ are
jointly centered Gaussian with covariance
\[
 \int_{S^1}e^{2\pi i(w_1-w_2)\cdot\xi}\,\mathrm{d}\sigma(\xi)
 =J_0(2\pi|w_1-w_2|).
\]
By \eqref{eq:bessel-circle} and \eqref{eq:covariance} this is the
covariance of $w\mapsto H(2\pi w)$. Since the Gaussian law is the
same on almost every component, it is also the law of $V$ under
$P=\int_\Omega P_\omega\,\mathrm{d}P(\omega)$. Replacing $w$ by $w/(2\pi)$,
we see that every subsequential limit of the laws of $H_{T,z}$ is
the law of $H$. By tightness,
\eqref{eq:berry-test} holds for the smooth weights of
Section~\ref{sec:correlations}.

To remove the smoothness assumption on $\psi$, note that
\[
 \left|\int_B(\psi_1-\psi_2)(z)\Phi(H_{T,z})\,\mathrm{d}\mu(z)\right|
 \le\|\psi_1-\psi_2\|_1\|\Phi\|_\infty .
\]
By approximation and linearity, \eqref{eq:berry-test} holds for
every $\psi\in L^1(B,\mathrm{d}\mu(z))$.

Now let $O:B\to\mathrm O(2)$ be measurable and take $\psi\ge0$
with $\int_B\psi(z)\,\mathrm{d}\mu(z)=1$. Applying \eqref{eq:berry-test} with weight
$\psi(z)b(O(z))$, we obtain
\[
 \int_B\psi(z)b(O(z))\Phi(H_{T,z})\,\mathrm{d}\mu(z)
 \longrightarrow
 \left(\int_B\psi(z)b(O(z))\,\mathrm{d}\mu(z)\right)\mathbb E[\Phi(H)]
\]
for every continuous $b$ on $\mathrm O(2)$ and bounded continuous $\Phi$.
The marginals are tight and these products determine the joint law.
Thus $(O(z),H_{T,z})$ converges in law to $(O(z),H)$ with $H$
independent of $z$. The map
$(A,h)\mapsto h\circ A$ is continuous, and \eqref{eq:covariance}
shows that $H\circ A$ has the same law as $H$ for every $A\in\mathrm O(2)$.
Thus \eqref{eq:berry-test} holds for $H_{T,z}\circ O(z)$, first
for probability densities and then by linearity for all
$\psi\in L^1(B,\mathrm{d}\mu(z))$.

For a change of lift by $\gamma\in\Gamma$, let
$\omega_z=\gamma'(z)/|\gamma'(z)|$. Since $\gamma$ preserves
hyperbolic distances and rotates the initial direction by
$\arg\omega_z$, the description in Section~\ref{sec:correlations} gives
\[
 F_{T,\gamma z}(\omega_z w)=\gamma F_{T,z}(w),\qquad
 H_{T,\gamma z}(w)=H_{T,z}(\overline{\omega_z}w).
\]
The second identity follows from the $\Gamma$-invariance of $\phi$.
By the result for measurable rotations, we may use the standard
fundamental domain throughout. We partition the regular part of
$\mathbb X$ into measurable sets $A_n$ $(n\ge1)$, each contained
in a disk as in Section~\ref{sec:correlations}. We apply the local
formula with weight $\psi\mathbf1_{A_n}$ and sum over $n\ge1$.
The elliptic points have area zero, and the terms with $n>N$
contribute at most
$\|\Phi\|_\infty\sum_{n=N+1}^\infty\int_{A_n}|\psi(z)|\,\mathrm{d}\mu(z)$,
which tends to zero as $N\to\infty$.
This proves \eqref{eq:berry-test} on $\mathbb X$.

Finally, take $\psi=\mathbf1_{\mathcal{K}}/\mu(\mathcal{K})$. By the
inverse estimate used to prove stationarity, for each fixed $w_j$ we have
\[
 z+\frac yT w_j=F_{T,z}(\widetilde w_j),\qquad
 \widetilde w_j=w_j+O_{w_j}(T^{-1}),
\]
where $\widetilde w_j$ is independent of $z$. Apply \eqref{eq:berry-test} with
\[
 \Phi(h)=\exp\left(2\pi i\sum_{j=1}^m t_jh(w_j)\right).
\]
On a compact subset of $C^\infty_{\rm loc}$ the functions $h$ are
equicontinuous near each $w_j$. By tightness, we may therefore
replace $w_j$ by $\widetilde w_j$ on the left with an error of
$o(1)$. By \eqref{eq:covariance}, the Gaussian variable
$\sum_{j=1}^m t_j H(w_j)$ has mean zero and variance
$\sum_{1\le j,k\le m}t_jt_kJ_0(|w_j-w_k|)$. Its characteristic function
gives the first assertion.

Since $T/\sqrt{1/4+T^2}\to1$, the same proof applies with the
scale $(1/4+T^2)^{-1/2}$ in \eqref{eq:field}.\qed

\subsection{Proofs of Theorem~\ref{thm:values} and Corollary~\ref{cor:moments}}

Since $F_{T,z}(0)=z$, we have $H_{T,z}(0)=\phi(z)$. By
\eqref{eq:covariance}, $H(0)$ is a standard Gaussian variable.
Taking $\psi=\mathbf1_{\mathcal{K}}/\mu(\mathcal{K})$ and
$\Phi(h)=g(h(0))$ in \eqref{eq:berry-test}, we obtain for every
bounded continuous $g$ on $\mathbb R$
\[
 \frac1{\mu(\mathcal{K})}\int_{\mathcal{K}} g(\phi(z))\,\mathrm{d}\mu(z)
 \longrightarrow \mathbb E[g(H(0))]
 =\frac1{\sqrt{2\pi}}\int_{\mathbb R}g(u)e^{-u^2/2}\,\mathrm{d}u.
\]
Since the Gaussian distribution has no atoms, approximation from
above and below gives the same limit for $g=\mathbf1_{[v,\infty)}$
with $v$ fixed. Write
\[
 G_T(v)=\frac{\mu\{z\in \mathcal{K}:\phi(z)\ge v\}}{\mu(\mathcal{K})},\qquad
 G(v)=\frac1{\sqrt{2\pi}}\int_v^\infty e^{-u^2/2}\,\mathrm{d}u.
\]
For $m\ge2$ choose $v_j$ with $G(v_j)=j/m$, $1\le j<m$.
By monotonicity,
\[
 \sup_{v\in\mathbb R}|G_T(v)-G(v)|
 \le \frac1m+\max_{1\le j<m}\left|G_T(v_j)-\frac jm\right|.
\]
We first let $T\to\infty$ and then $m\to\infty$ to obtain
\eqref{eq:gaussian-local}. The case $\mathcal K=\mathbb X$ gives
\eqref{eq:gaussian-tail}.

To deduce Corollary~\ref{cor:moments}, we first truncate the integral
at $|\phi|=V$. For fixed $p>0$ and $V>0$, Theorem~\ref{thm:values} gives
\begin{equation}\label{eq:bounded-moment}
 \lim_{T\to\infty}\frac1{\mu(\mathcal{K})}
   \int_{\{z\in\mathcal K:|\phi(z)|\le V\}} |\phi(z)|^p\,\mathrm{d}\mu(z)
 =\frac1{\sqrt{2\pi}}\int_{-V}^{V}|x|^p e^{-x^2/2}\,\mathrm{d}x .
\end{equation}
Indeed, the truncated function is bounded and its only discontinuities
are at $\pm V$, a set of Gaussian measure zero. By the change of
variables $u=x^2/2$, the right hand side tends to
$2^{p/2}\Gamma((p+1)/2)/\sqrt\pi$ as $V\to\infty$. Since the
integrand on the left is nonnegative, we get the lower bound
\eqref{eq:lower-moment} for every fixed $p>0$.

For $0<p\le4$ and $V\ge1$ we have
\[
 \int_{\{z\in\mathcal K:|\phi(z)|>V\}}|\phi(z)|^p\,\mathrm{d}\mu(z)
 \le\int_{\mathbb{X}}|\phi(z)|^4\,\mathrm{d}\mu(z)
       -\int_{\{z\in\mathbb X:|\phi(z)|\le V\}}|\phi(z)|^4\,\mathrm{d}\mu(z).
\]
We apply \eqref{eq:zhu} to the first term on the right and
\eqref{eq:bounded-moment} with $\mathcal K=\mathbb X$ and $p=4$
to the second. We obtain
\[
 \limsup_{T\to\infty}
 \int_{\{z\in\mathcal K:|\phi(z)|>V\}}|\phi(z)|^p\,\mathrm{d}\mu(z)
 \le \frac{\pi}{3\sqrt{2\pi}}\int_{\{x\in\mathbb R:|x|>V\}}x^4e^{-x^2/2}\,\mathrm{d}x.
\]
The right hand side tends to zero as $V\to\infty$. Combining
this estimate with \eqref{eq:bounded-moment}, we obtain
\eqref{eq:abs-moment}.

For $p=3$ the same tail estimate gives
\[
 \frac{1}{\mu(\mathcal{K})}\int_{\mathcal{K}}\phi(z)^3\,\mathrm{d}\mu(z)=o_{\mathcal{K}}(1),
\]
since $\int_{-V}^V x^3 e^{-x^2/2}\,\mathrm{d}x=0$ for every $V>0$.\qed

\section{Nodal domains on the modular surface}\label{sec:nodal}

We first use the $C^1$ convergence in law on fixed disks from
Theorem~\ref{thm:berry} to find $\gg_{\mathcal K}T^2$ small split
domains with smooth boundary inside any fixed compact set $\mathcal K$
with nonempty interior. To prove the asymptotic formulas in
Theorem~\ref{thm:nodal}, we count each domain $D$ by writing
$1=\int_D\mu(D)^{-1}\,\mathrm{d}\mu(z)$. After rescaling, the limiting density is
the expected reciprocal area of the domain of $H$ containing
the origin.

Let $\operatorname{Fix}(\iota)=\{z\in\mathbb{X}:\iota(z)=z\}$.
In the standard fundamental domain $|x|\le1/2$, $|z|\ge1$, this
set consists of the images of the imaginary axis, the vertical
sides and the circular edge \cite{GRS}. A nodal domain is split
if and only if it is disjoint from $\operatorname{Fix}(\iota)$.
Indeed, if $D$ contains a fixed point, then $D$ and $\iota(D)$
intersect and hence coincide. Conversely, $\iota$ interchanges the
two components of $\mathbb X\setminus\operatorname{Fix}(\iota)$.
A domain disjoint from $\operatorname{Fix}(\iota)$ lies in one of
these components and is therefore split. For odd $\phi$ we have
$\phi=0$ on $\operatorname{Fix}(\iota)$, so every domain is split.

\subsection{Small split domains with smooth boundary}

Let $\mathcal K$ be a fixed compact set with nonempty interior.
Choose an embedded disk $B$ as in Section~\ref{sec:correlations}
with $\overline B\subset\mathcal K^\circ$ and
\begin{equation}\label{eq:reflection}
 \overline B\cap\iota(\overline B)=\varnothing .
\end{equation}
Such a disk exists since the fixed set has area zero. Fix a
nonnegative $\psi\in C_c^\infty(B)$ with
$\int_B\psi(z)\,\mathrm{d}\mu(z)=1$. As in
Section~\ref{sec:correlations}, we define $F_{T,z}$ and
$H_{T,z}$ on a lift of $B$. In this section $\mathbb P$ and
$\mathbb E$ refer to the law of the Gaussian plane wave $H$.

We follow the barrier argument of Nazarov and Sodin \cite{NS}.
For the use of local limits to count small domains, see Ingremeau
\cite{Ingremeau}. Let $j$ be the first positive zero of $J_0$.
We have $j<4$ since $J_0(0)=1$ and
\[
 J_0(4)=\sum_{n=0}^\infty\frac{(-4)^n}{(n!)^2}
 <\sum_{n=0}^4\frac{(-4)^n}{(n!)^2}=-\frac13 .
\]
Indeed, the alternating tail starting at $n=5$ is negative.
The zero $j$ is simple by uniqueness for the
differential equation
\[
 J_0''(r)+r^{-1}J_0'(r)+J_0(r)=0,\qquad r>0.
\]
Thus $J_0'(j)<0$. Choose $0<r_-<j<r_+<4$ so that $J_0'<0$ on $[r_-,r_+]$.

For $\epsilon>0$ define the open set
\begin{equation}\label{eq:barrier}
 \mathcal B_\epsilon=\left\{h\in C^1(\overline{B(0,4)}): h(0)>0,\
 \left\|\frac{h}{h(0)}-J_0(|\cdot|)\right\|_{C^1}<\epsilon\right\}.
\end{equation}
The Gaussian field $W(w)=H(w)-J_0(|w|)H(0)$ is independent of
$H(0)$ since $\mathbb E[W(w)H(0)]=0$ for every $w$. For $C$
sufficiently large we have
\[
 \mathbb P(H\in\mathcal B_\epsilon)
 \ge\mathbb P(\|W\|_{C^1}<C)\,\mathbb P(H(0)>C/\epsilon)>0 .
\]
Choose $\epsilon$ so small that each $h\in\mathcal B_\epsilon$ satisfies
\[
 \min_{\substack{w\in\mathbb C\\|w|\le r_-}}h(w)>0,\qquad
 \max_{\substack{w\in\mathbb C\\|w|=r_+}}h(w)<0,\qquad
 \max_{\substack{\theta\in S^1\\r_-\le r\le r_+}}\partial_r h(r\theta)<0.
\]
Let $E_T=\{z\in\supp\psi:H_{T,z}\in\mathcal B_\epsilon\}$.
By Theorem~\ref{thm:berry} and the open set inequality,
\[
 \liminf_{T\to\infty}\int_{E_T}\psi(z)\,\mathrm{d}\mu(z)
 \ge\mathbb P(H\in\mathcal B_\epsilon)>0 .
\]

Since $\supp\psi$ is compact in $B$, for all sufficiently large
$T$ and all $z\in E_T$ the map $F_{T,z}$ embeds
$\overline{B(0,4)}$ into $B$. For each $\theta\in S^1$,
$r\mapsto H_{T,z}(r\theta)$ has exactly one zero in $[0,r_+]$.
This zero $r_z(\theta)$ lies in $(r_-,r_+)$, where the radial
derivative is negative. By the implicit function theorem,
$r_z\in C^\infty(S^1)$. The field is negative on $|w|=r_+$,
so the whole nodal domain $D$ containing $z$ satisfies
\[
 \begin{aligned}
 D&=\{F_{T,z}(r\theta):\theta\in S^1,\ 0\le r<r_z(\theta)\},\\
 \partial D&=\{F_{T,z}(r_z(\theta)\theta):\theta\in S^1\}.
 \end{aligned}
\]
Thus $\partial D$ is a single smooth simple closed curve and
$\overline D\subset B\subset\mathcal K^\circ$. By \eqref{eq:reflection}
the domain is split. Since $D\subset B(z,4/T)$, we have
$\operatorname{diam}D\le8/T$.

Each domain meeting $E_T$ has area at most $2\pi(\cosh(4/T)-1)$,
the area of a disk of radius $4/T$. Hence
\[
 1\ll_\psi\int_{E_T}\psi(z)\,\mathrm{d}\mu(z)
 \le \|\psi\|_\infty
 \sum_{\substack{D\ \text{nodal domain of }\phi\\D\cap E_T\ne\varnothing}}\mu(D)
 \ll_\psi T^{-2}N_{E_T}(\phi).
\]
Thus there are $\gg_{\mathcal{K}}T^2$ such domains, as asserted after
Theorem~\ref{thm:nodal}.

\subsection{The Nazarov--Sodin constant}\label{sec:constant}

For $w=u+iv$ with $H(w)\ne0$, let $D_H(w)$ be the nodal domain of
$H$ containing $w$ and $|D_H(w)|$ its Euclidean area. We use the
convention $1/\infty=0$ and define the reciprocal to be zero on
the nodal set. The constant in Theorem~\ref{thm:nodal} is
\begin{equation}\label{eq:reciprocal}
 c_{\mathrm{NS}}=\mathbb E\,\frac{1}{|D_H(0)|}
\end{equation}
as observed by Nazarov and Sodin \cite[Section~1.1.3]{NS16}. By
\eqref{eq:covariance} and \eqref{eq:bessel-circle}, the spectral
measure of $H$ is normalized arclength on the circle of radius
$1/(2\pi)$. It has no atoms, and its compact support spans the
plane. The event in \eqref{eq:barrier} has positive probability
and on this event $D_H(0)\subset B(0,4)$ for small $\epsilon$.
In particular the expectation in \eqref{eq:reciprocal} is positive.

We recall the proof of \eqref{eq:reciprocal}. Two points lie in
the same nodal domain if and only if a polygonal path joining
them avoids the zero set. Since the complement of the zero set
is open, we may take the intermediate vertices to be rational.
There are only countably many choices of the
intermediate vertices. Hence the indicator of this event is
measurable. For $H(w)\ne0$ the area is
\[
 |D_H(w)|=\int_{\mathbb R^2}
  \mathbf1_{\{w,w'\ \text{lie in the same nodal domain of }H\}}\,\mathrm{d}w'.
\]
We write $\mathrm{d}w=\mathrm{d}u\,\mathrm{d}v$ for planar Lebesgue measure.
The domain is unbounded if and only if it contains rational points
arbitrarily far from $w$.

Fix $R>1$. By \cite[Lemma~6]{NS16}, almost surely zero is a regular
value of $H$ and the nodal lines meet $\partial B(0,R)$ transversely.
Indeed, the covariance is smooth with bounded derivatives of all
orders, $\mathbb E H(w)^2=1$ and the gradient has covariance
$\tfrac12 I$. Let $Z_R$ count the zeros on $\partial B(0,R)$.
For $n=2^k$, let $S_n$ count the sign changes along the vertices of
a regular $n$-gon inscribed in the circle, with first vertex $(R,0)$
for every $k$. Almost surely $H$ does not vanish at any of these
vertices. Since the zeros on the circle are simple and the successive
partitions are nested, $S_{2^k}\uparrow Z_R$ almost surely.

At two adjacent vertices the values of $H$ are standard Gaussian
variables of correlation $J_0(2R\sin(\pi/n))$. We can realize
them as the projections of a standard planar Gaussian onto two
unit vectors with this inner product. The probability of opposite
signs is the angle between the vectors divided by $\pi$. Hence
\[
 \mathbb E S_n=\frac n\pi\arccos J_0(2R\sin(\pi/n))\ll R,
\]
since $\arccos J_0(s)\ll s$ for $s>0$ by the expansion
$J_0(s)=1-s^2/4+O(s^4)$ at zero. By monotone convergence,
$\mathbb E Z_R\ll R$.

Let $L_R$ count the simple closed components of $\{H=0\}$ inside
$B(0,R)$. By regularity and the Jordan curve theorem, these curves
are precisely the outer boundaries of the nodal domains with
closure in the disk. Each such domain contributes one to the
integral of $1/|D_H(w)|$ over the disk. By transversality, every
other domain meeting the disk contains an open arc of
$\partial B(0,R)$. There are at most $Z_R+1$ of these domains,
each contributing at most one. Hence
\[
 0\le\int_{B(0,R)}
       \frac{\mathbf1_{\{D_H(w)\ {\rm unbounded}\}}}{|D_H(w)|}\,
          \mathrm{d}w
 \le\int_{B(0,R)}\frac{\mathrm{d}w}{|D_H(w)|}-L_R
 \le Z_R+1 .
\]
By \cite[Theorem~1]{NS16}, $L_R/(\pi R^2)\to c_{\mathrm{NS}}$ in
$L^1$. Taking expectations in the preceding inequalities and
dividing by $\pi R^2$, we obtain by stationarity and Tonelli's theorem
\[
 0\le\mathbb E\frac{\mathbf1_{\{D_H(0)\ {\rm unbounded}\}}}{|D_H(0)|}
 \le\mathbb E\frac{1}{|D_H(0)|}-\frac{\mathbb E L_R}{\pi R^2}
 \ll R^{-1}.
\]
Letting $R\to\infty$, we obtain \eqref{eq:reciprocal}. The first
expectation also vanishes, so almost surely $D_H(0)$ is either
bounded or of infinite area.

We next compare $c_{\mathrm{NS}}$ with the constant $c$ of Nazarov
and Sodin \cite{NS} for random spherical harmonics. On the unit
sphere the covariance of a random spherical harmonic of degree $n$
and pointwise variance one is $P_n(\cos d(p,q))$, where $P_n$ is
the Legendre polynomial and $d$ is spherical distance. In normal
coordinates at $p$, for $w_1,w_2\in T_p S^2$,
\[
 P_n\big(\cos d(\exp_p(w_1/n),\exp_p(w_2/n))\big)
       \longrightarrow J_0(|w_1-w_2|)
\]
locally uniformly by Hilb's formula \cite{NS}. The convergence
holds with all derivatives. Indeed, the kernels are bounded by one
and are eigenfunctions of the sum of the two Laplacians for the
rescaled metric $n^2g_{S^2}$ with eigenvalue $2(1+1/n)$. In these
coordinates the metrics converge smoothly to the Euclidean metric
on compact sets. By interior elliptic estimates the kernels are
therefore precompact in $C^\infty_{\rm loc}$.

The bounds are uniform in $p$ by rotation invariance. We rotate a
fixed normal chart and restrict the charts to smaller concentric
disks. By compactness the transition maps have uniformly bounded
first and second derivatives. The gradient covariance in the
rescaled coordinates tends to $\tfrac12 I$, and the limiting
spectral measure has no atoms. Thus the ensemble is tame in the
sense of Nazarov and Sodin \cite[Section~1.4.1]{NS16}. For a random spherical
harmonic $Y_n$ of degree $n$, let $L(Y_n)$ count the components
of its zero set. By \cite[Theorem~3]{NS16} with the constant
test function one, we have
\[
 \frac{L(Y_n)}{n^2}\longrightarrow\int_{S^2}c_{\mathrm{NS}}\,\mathrm{d}A(p)
   =4\pi c_{\mathrm{NS}}\qquad\text{in }L^1 ,
\]
where $\mathrm{d}A(p)$ is the area element on the unit sphere. Here we used that the area
density at the center of each normal chart is one.
Almost surely the nodal set consists of disjoint simple closed
curves. Hence $Y_n$ has $L(Y_n)+1$ nodal domains. By uniqueness
of the limit in probability,
\begin{equation}\label{eq:spherical}
 c=4\pi c_{\mathrm{NS}}.
\end{equation}

\subsection{A lower bound for the area of a nodal domain}

On the modular surface we need a uniform bound for $1/(T^2\mu(D))$,
even when $D$ extends into the cusp. Ghosh, Reznikov and Sarnak
\cite{GRS} use the Faber--Krahn inequality for domains in the cusp
under a smoothness assumption on the nodal set. The following
argument applies to every domain and allows singular nodal sets.

\begin{lemma}\label{lem:uniform-area}
For $T\ge1$ every nodal domain $D$ of $\phi$ satisfies
\begin{equation}\label{eq:area-bound}
 \mu(D)\gg T^{-2}
\end{equation}
with an absolute implied constant.
\end{lemma}

\begin{proof}
All norms in this proof are with respect to $\mathrm{d}\mu(z)$ unless
otherwise stated. For $\epsilon>0$ let $u=(|\phi|-\epsilon)_+\mathbf 1_D$.
Since $\phi$ vanishes on $\partial D$ and decays exponentially in
the cusp, uniformly in $x$ for each fixed form, $u$ has compact
support in $D$. Its extension by zero is locally Lipschitz.
On $D$ the function $|\phi|$ satisfies the same eigenvalue equation
as $\phi$. By approximation we may test this equation against $u$.
Since $\nabla_g u=\mathbf1_{\{u>0\}}\nabla_g|\phi|$ almost everywhere,
we obtain
\begin{equation}\label{eq:domain-energy}
 \|\nabla_g u\|_2^2=(1/4+T^2)\int_D |\phi(z)|u(z)\,\mathrm{d}\mu(z)
 \le (1/4+T^2)\|\phi\|_{L^2(D)}^2 .
\end{equation}
Here $\nabla_g$ is the hyperbolic gradient.

We claim that these truncations satisfy
\begin{equation}\label{eq:domain-sobolev}
 \|u\|_2\ll\|\nabla_g u\|_1+\|u\|_1
\end{equation}
with a constant independent of the support of $u$. Choose a smooth
cutoff $\chi$ which vanishes near and below $y=1$ and equals one for
$y\ge2$. On the compact part we use the Euclidean inequality
$\|v\|_2^2\le\|\partial_1v\|_1\|\partial_2v\|_1$ for compactly
supported Lipschitz functions. It follows by integration along the
two coordinate lines. We apply this inequality to $(1-\chi)u$
with a partition of unity on a fixed finite cover. At the elliptic
points we lift to disks with finite rotation groups.

On the cylinder $(\mathbb R/\mathbb Z)\times(1,\infty)$ let
$w(x,y)=\chi(y)u(x,y)/y$. Every horizontal circle contains a zero
of $\phi$, since $\phi$ is real and $\int_0^1 \phi(x+iy)\,\mathrm{d}x=0$.
Thus $w$ has a zero on each horizontal circle. Since $w$ also
vanishes near $y=1$, we have
\[
 |w(x,y)|\le\int_0^1|(\partial_x w)(s,y)|\,\mathrm{d}s,\qquad
 |w(x,y)|\le\int_1^\infty|(\partial_y w)(x,t)|\,\mathrm{d}t .
\]
Multiplying these inequalities and integrating over
$0\le x\le1$, $1<y<\infty$, we obtain
\[
 \|\chi u\|_2^2
 \le \left(\int_1^\infty\int_0^1|\partial_x w(x,y)|\,\mathrm{d}x\,\mathrm{d}y\right)
     \left(\int_0^1\int_1^\infty|\partial_y w(x,y)|\,\mathrm{d}y\,\mathrm{d}x\right).
\]
Both integrals on the right are
$\ll\|\nabla_g u\|_1+\|u\|_1$, since
$|\nabla_g u|=y|\nabla_{\rm Eucl}u|$ and $\chi'$ is supported in
$1\le y\le2$. This proves \eqref{eq:domain-sobolev}.

By Cauchy--Schwarz, \eqref{eq:domain-sobolev} and \eqref{eq:domain-energy},
\[
 \|u\|_2\ll \mu(D)^{1/2}(\|\nabla_g u\|_2+\|u\|_2)
       \ll \mu(D)^{1/2}T\|\phi\|_{L^2(D)} .
\]
As $\epsilon\downarrow0$, $\|u\|_2\to\|\phi\|_{L^2(D)}$.
We divide by $\|\phi\|_{L^2(D)}>0$ to obtain \eqref{eq:area-bound}.
\end{proof}

In particular, there are only finitely many nodal domains, of which
$O(T^2/Y)$ lie entirely in the cusp $y>Y$ for $Y\ge1$.

\subsection{Proof of Theorem~\ref{thm:nodal}}

Fix an open set $U\subset\mathbb{X}$, possibly $\mathbb{X}$ itself.
For $z$ in a nodal domain $D$ define
\[
 a_{T,U}(z)=\frac{\mathbf 1_{\{\overline D\subset U\}}}{T^2\mu(D)},
 \qquad
 a^{\rm split}_{T,U}(z)=a_{T,U}(z)\mathbf 1_{\{\iota(D)\ne D\}} .
\]
Set both weights equal to zero on the nodal set of $\phi$. By
Lemma~\ref{lem:uniform-area}, $0\le a^{\rm split}_{T,U}\le a_{T,U}\ll1$.
Each domain with $\overline D\subset U$ contributes $T^{-2}$
to the first integral below. Hence
\begin{equation}\label{eq:reciprocal-count}
 \int_U a_{T,U}(z)\,\mathrm{d}\mu(z)=\frac{N(\phi;U)}{T^2},\qquad
 \int_U a^{\rm split}_{T,U}(z)\,\mathrm{d}\mu(z)
 =\frac{N_{\mathrm{split}}(\phi;U)}{T^2}.
\end{equation}
In particular, for $Y\ge1$,
\[
 \int_{\{z=x+iy\in U:y>Y\}} a_{T,U}(z)\,\mathrm{d}\mu(z)
 \ll \int_Y^\infty\int_{-1/2}^{1/2}\frac{\mathrm{d}x\,\mathrm{d}y}{y^2}=\frac1Y .
\]
This estimate also accounts for the portions of domains crossing $y=Y$.

We next determine the local limit of each weight. Take a disk $B$ as
in \eqref{eq:reflection} with $\overline B\subset U$ and fix a
nonnegative $\psi\in C_c^\infty(B)$ with $\int_B\psi(z)\,\mathrm{d}\mu(z)=1$.
By Theorem~\ref{thm:berry} and the uniform bound for the two weights,
the joint distributions, with respect to $\psi(z)\,\mathrm{d}\mu(z)$, of
\[
 (H_{T,z},a_{T,U}(z),a^{\rm split}_{T,U}(z))
\]
are tight. We claim that in every subsequential limit both real
coordinates equal $1/|D_H(0)|$ almost surely.

By Theorem~\ref{thm:berry}, the first marginal of every such limit
is the law of $H$. Almost surely $H(0)\ne0$, zero is a regular value
of $H$, and $D_H(0)$ is either bounded or of infinite area by
Section~\ref{sec:constant}. We first prove a deterministic assertion.
Consider any sequence of centers $z_T\in\supp\psi$ for which
$H_{T,z_T}$ converges locally in $C^1$ to a field $h$ with these
properties. For all large $T$ we have $\phi(z_T)\ne0$. Let $D_T$
be the nodal domain containing $z_T$. We claim that
\begin{equation}\label{eq:area-liminf}
 \liminf_{T\to\infty}T^2\mu(D_T)\ge |D_h(0)|.
\end{equation}
Indeed, for $w=u+iv\in D_h(0)$ choose a path $\gamma$ in $D_h(0)$
from $0$ to $w$. Since $\min_{q\in\gamma}|h(q)|>0$, local uniform convergence
gives $F_{T,z_T}(\gamma)\subset D_T$ for all sufficiently large $T$.
Since the points $z_T$ lie in the fixed compact set $\supp\psi\subset B$,
the map $F_{T,z_T}$ embeds each fixed disk $B(0,R)$ into $B$ for all
large $T$. In the geodesic polar
coordinates of Section~\ref{sec:correlations} the hyperbolic area
element is $\sinh(r/T)\,\mathrm{d}r\,\mathrm{d}\theta/T$. Since
$\mathrm{d}w=r\,\mathrm{d}r\,\mathrm{d}\theta$, the change
of variables $z=F_{T,z_T}(w)$ with $w=u+iv\in B(0,R)$ gives
\[
 T^2\,\mathrm{d}\mu(z)
   =\frac{\sinh(|w|/T)}{|w|/T}\,\mathrm{d}w
   =(1+O_R(T^{-2}))\,\mathrm{d}w .
\]
By Fatou's lemma we get
\[
 \liminf_{T\to\infty}T^2\mu(D_T)
 \ge\int_{B(0,R)}\liminf_{T\to\infty}
       \mathbf1_{D_T}(F_{T,z_T}(w))\,\mathrm{d}w
 \ge |D_h(0)\cap B(0,R)|.
\]
We let $R\to\infty$ to obtain \eqref{eq:area-liminf}. In particular,
if $|D_h(0)|=\infty$, both weights tend to zero.

Suppose $D_h(0)$ is bounded and write
$V_\epsilon=\{w:\operatorname{dist}(w,\overline{D_h(0)})<\epsilon\}$.
Near each boundary point the zero set is a regular curve. One side
of the curve belongs to $D_h(0)$ and on the other side $h$ has the
opposite sign. A finite cover of the boundary by such neighborhoods
therefore gives, for all sufficiently small $\epsilon>0$,
\[
 \max_{w\in\partial V_\epsilon} h(0)h(w)<0 .
\]
Fix such an $\epsilon$. By uniform convergence on $\overline V_\epsilon$,
the same inequality holds with $H_{T,z_T}$ in place of $h$ for all
large $T$. Also $F_{T,z_T}$ embeds $\overline V_\epsilon$ into $B$.
No path in $D_T$ can cross the image of $\partial V_\epsilon$.
Thus $D_T\subset F_{T,z_T}(V_\epsilon)$, and by the area formula above,
\[
 \overline D_T\subset F_{T,z_T}(\overline V_\epsilon)\subset B,
 \qquad \limsup_{T\to\infty}T^2\mu(D_T)\le |V_\epsilon|.
\]
By \eqref{eq:reflection}, $D_T$ is split. Since the boundary of
$D_h(0)$ consists of regular zero curves, it has area zero.
Hence $|V_\epsilon|\to|D_h(0)|$ as $\epsilon\downarrow0$.
Combining this with \eqref{eq:area-liminf}, we obtain
\[
 (a_{T,U}(z_T),a^{\rm split}_{T,U}(z_T))
 \longrightarrow \left(\frac{1}{|D_h(0)|},\frac{1}{|D_h(0)|}\right).
\]

Let $P_T$ be the joint law of the triple and suppose that $P_T$
converges weakly to $P$ along a subsequence. Fix a point of $\supp P$.
For each open ball $G$ centered at this point we have
$\liminf_{T\to\infty}P_T(G)\ge P(G)>0$ along the subsequence.
Taking balls of radii $1/n$ for $n\ge1$, we can choose a further
subsequence and centers $z_T\in\supp\psi$ for which the triples
converge to the given point. Since the first marginal of $P$ is the law of $H$,
the two cases above determine both weights $P$-almost surely.
By the uniform bound for the weights and \eqref{eq:reciprocal}, we obtain
\[
 \lim_{T\to\infty}\int_B\psi(z)a_{T,U}(z)\,\mathrm{d}\mu(z)
 =\lim_{T\to\infty}\int_B\psi(z)a^{\rm split}_{T,U}(z)\,\mathrm{d}\mu(z)
 =\mathbb E\,\frac{1}{|D_H(0)|}=c_{\mathrm{NS}} .
\]

As $B$ varies over disks with $\overline B\subset U$ satisfying
\eqref{eq:reflection}, the linear span of the corresponding
densities is dense in $L^1(U,\mathrm{d}\mu(z))$.
Indeed, the elliptic points and the fixed set of $\iota$ form a closed
set of area zero. On its complement in $U$ we use smooth approximation
and a partition of unity subordinate to disks as in \eqref{eq:reflection}.
By the uniform bound on both weights, we obtain for every
$b\in L^1(U,\mathrm{d}\mu(z))$
\begin{equation}\label{eq:weighted}
 \lim_{T\to\infty}\int_U b(z)a_{T,U}(z)\,\mathrm{d}\mu(z)
 =\lim_{T\to\infty}\int_U b(z)a^{\rm split}_{T,U}(z)\,\mathrm{d}\mu(z)
 =c_{\mathrm{NS}}\int_U b(z)\,\mathrm{d}\mu(z).
\end{equation}
By \eqref{eq:weighted} with $b=1$ and \eqref{eq:reciprocal-count},
we obtain \eqref{eq:open-count} for nonempty $U$. For $U=\mathbb X$
we recover \eqref{eq:nodal-main} since $\mu(\mathbb X)=\pi/3$.

For a closed set $\mathcal K$, a domain misses $\mathcal K$ precisely
when it lies in $U=\mathbb X\setminus\mathcal K$. Its closure may
still meet $\mathcal K$. To count such domains we use
\[
 \int_U a_{T,U}(z)\,\mathrm{d}\mu(z)
 \le \frac{\#\{D\text{ a nodal domain of }\phi:D\subset U\}}{T^2}
 \le \int_U a_{T,\mathbb{X}}(z)\,\mathrm{d}\mu(z).
\]
We apply \eqref{eq:weighted} on $U$ with $b=1$ and on $\mathbb X$
with $b=\mathbf 1_U$. The two outer terms tend to the same limit
$\mu(U)c_{\mathrm{NS}}$. The same inequalities hold for the split
weights and counts. Since
\[
 N_{\mathcal{K}}(\phi)=N(\phi)-\#\{D\text{ a nodal domain of }\phi:D\subset U\},
\]
we obtain $N_{\mathcal{K}}(\phi)=\mu(\mathcal{K})c_{\mathrm{NS}}T^2+o_{\mathcal{K}}(T^2)$.
The same identity for split domains gives the formula for
$N_{\mathcal{K},\mathrm{split}}(\phi)$.\qed

\section{Fourth moments and an extremal process}\label{sec:fourth}

We prove Theorem~\ref{thm:gaussian} by contradiction. Suppose that
some real linear combination of the translates is not Gaussian.
We first compute the fourth moment of a real variable with atomless
spectral measure on the circle. We use this formula to choose an
extremal process in Section~\ref{sec:optimizer} and to estimate the
probability of a ball in Section~\ref{sec:cover}.

\subsection{The fourth moment identity}

\begin{lemma}\label{lem:wick}
Let the plane act ergodically on a probability space. If $X$ is real and square
integrable with atomless spectral measure on $S^1$, then
\begin{equation}\label{eq:fourth}
 \mathbb E X^4=3(\mathbb E X^2)^2.
\end{equation}
For any four such variables $X_1,X_2,X_3,X_4$ we have
\[
 \mathbb E[X_1X_2X_3X_4]
 =\mathbb E[X_1X_2]\mathbb E[X_3X_4]
 +\mathbb E[X_1X_3]\mathbb E[X_2X_4]
 +\mathbb E[X_1X_4]\mathbb E[X_2X_3].
\]
By multilinearity the same formula holds on the complexification
of this real subspace.
\end{lemma}

\begin{proof}
Gou and Wang \cite[Section~3.1]{GW} divide the circle into pairs
of opposite arcs to study the fourth moment of a limiting field.
Here we must also prove that $X\in L^4$. We first use the
directions of chords in disjoint arcs to prove \eqref{eq:separate}.

First let $Y\in L^2$ have compact spectral support $K$ for an
action of $\mathbb R^d$. Almost every path $x\mapsto(\pi(x)Y)(\omega)$ is tempered
and has Fourier support in $K$. Indeed, by invariance,
\[
 \mathbb E\int_{\mathbb R^d}\frac{|\pi(x)Y|}{(1+|x|)^{d+1}}\,\mathrm{d}x
 =\mathbb E|Y|\int_{\mathbb R^d}\frac{\mathrm{d}x}{(1+|x|)^{d+1}}<\infty.
\]
For a test function $a$ compactly supported off $K$,
\[
 \mathbb E\left|\int_{\mathbb R^d}\widehat a(x)\pi(x)Y\,\mathrm{d}x\right|^2
       =\int_{\mathbb R^d}|a(\xi)|^2\,\mathrm{d}\sigma_Y(\xi)=0.
\]
A countable dense family of such tests suffices. Convolution with
a Schwartz function whose Fourier transform equals one near $K$
gives a smooth path of polynomial growth and recovers $\pi(x)Y$
in mean square at each fixed $x$. The Fourier transform of a
product of such paths is the convolution of their Fourier transforms.
Thus its support lies in the sum of the supports. If the product
belongs to $L^2$, testing as above gives the same inclusion for its
spectral measure.

Let $Y$ be the spectral projection of $X$ onto an open semicircle.
By symmetry and the absence of atoms, $X=Y+\overline Y$. Write $Y_I$ for the
projection onto a subarc $I$ and $m_I=\|Y_I\|_2^2$. We first show
that for disjoint subarcs $I,J$,
\begin{equation}\label{eq:separate}
 \mathbb E|Y_I|^2|Y_J|^2=m_I m_J.
\end{equation}

Assume first that $I,J$ are compact. The direction of a nonzero
chord modulo $\pi$ is the tangent direction at its angular midpoint.
Since $I,J$ lie in the same open semicircle, the two sets of chord
directions are separated modulo $\pi$. Hence
\[
 |u+v|\gg_{I,J}|u|+|v|
 \qquad (u\in R(I-I),\ v\in R(J-J),\ R>0).
\]

Choose a nonnegative Schwartz function $h$ on $\mathbb R^2$ with
$\int_{\mathbb R^2}h(x)\,\mathrm{d}x=1$ and
$\supp\widehat h$ in the unit disk. We may take the normalized
squared modulus of a Schwartz function whose Fourier transform
is supported in the disk of radius $1/2$. By the preceding inequality
there is an even $\chi\in C_c^\infty(\mathbb R^4)$ equal to one on
a neighborhood of all the pairs $(u,v)$ above with $|u+v|\le1$.
Define $\widehat\Psi(u,v)=\chi(u,v)\widehat h(u+v)$. For
$U_R(x)=|\pi(Rx)Y_I|^2$ and $V_R(x)=|\pi(Rx)Y_J|^2$ we have
\begin{equation}\label{eq:filter}
 \int_{\mathbb R^2}h(x)U_R(x)V_R(x)\,\mathrm{d}x
  =\iint_{\mathbb R^2\times\mathbb R^2}
      \Psi(y,z)U_R(y)V_R(z)\,\mathrm{d}y\,\mathrm{d}z .
\end{equation}
Indeed, by Fourier inversion the two sides are the pairings of
$\widehat{U_R\otimes V_R}$ with $\widehat h(-u-v)$ and
$\widehat\Psi(-u,-v)$, respectively. These functions agree on a
neighborhood of $R(I-I)\times R(J-J)$, which contains the support
of $\widehat{U_R\otimes V_R}$.

For $a\in L^1(\mathbb R^2)$ and $U\in L^1$ we have
\begin{equation}\label{eq:L1-average}
 \int_{\mathbb R^2}a(x)\pi(Rx)U\,\mathrm{d}x\longrightarrow
       \mathbb E U\int_{\mathbb R^2}a(x)\,\mathrm{d}x
       \qquad\text{in }L^1\quad(R\to\infty).
\end{equation}
For bounded $U$ this follows in $L^2$ from ergodicity and the
spectral theorem, since $\widehat a(-R\xi)\to0$ for $\xi\ne0$.
For general $U$ we approximate it in $L^1$ by bounded functions.

We claim that the right hand side of \eqref{eq:filter} tends in
probability to
\[
 m_I m_J\iint_{\mathbb R^2\times\mathbb R^2}\Psi(y,z)\,
       \mathrm{d}y\,\mathrm{d}z
 =m_I m_J\widehat\Psi(0,0)=m_I m_J.
\]
For kernels $\sum_{j=1}^N a_j(y)b_j(z)$ with
$a_j,b_j\in L^1(\mathbb R^2)$, the convergence follows
from \eqref{eq:L1-average}. Since
$(1+|y|)^4(1+|z|)^4\Psi(y,z)$ is continuous and vanishes at infinity,
we can approximate it uniformly within $\epsilon$ by finite sums
of products of continuous functions of compact support. Dividing
by the weights, we obtain an approximation to $\Psi$ for which
the error in the integral is at most
\[
 \epsilon\int_{\mathbb R^2}\frac{U_R(y)}{(1+|y|)^4}\,\mathrm{d}y
         \int_{\mathbb R^2}\frac{V_R(z)}{(1+|z|)^4}\,\mathrm{d}z .
\]
Both integrals converge in $L^1$ by \eqref{eq:L1-average}. Letting
$\epsilon\to0$ proves the claim.

On the left hand side of \eqref{eq:filter} we replace $U_RV_R$ by
$\min(U_RV_R,M)$. This decreases the integral since $h\ge0$.
By \eqref{eq:L1-average} and the convergence in probability just proved,
$\mathbb E\min(|Y_I|^2|Y_J|^2,M)\le m_I m_J$. Letting $M\to\infty$,
we see that $|Y_I|^2|Y_J|^2$ is integrable. We can now apply
\eqref{eq:L1-average} to the product itself to obtain \eqref{eq:separate}.

For arbitrary disjoint subarcs $I,J$, take compact subarcs
$I_n,J_n$ increasing to their interiors. The compact case applies
to any two vectors with spectra in disjoint compact subarcs of the
semicircle. In particular, for $n\ge\ell$ we have
\[
 \|Y_{I_n}\overline{Y_{J_n}}-Y_{I_\ell}\overline{Y_{J_\ell}}\|_2
 \le \|Y_{I_n}-Y_{I_\ell}\|_2\|Y_{J_n}\|_2+
          \|Y_{I_\ell}\|_2\|Y_{J_n}-Y_{J_\ell}\|_2.
\]
The right hand side tends to zero by atomlessness. Thus the products
converge in $L^2$ to $Y_I\overline{Y_J}$, proving \eqref{eq:separate}.

Let $\mathcal P_n$ be the partition of the semicircle into $2^n$
equal arcs, ignoring endpoints. For distinct $I,J\in\mathcal P_n$ the products
$Y_I\overline{Y_J}$ are mutually orthogonal as the ordered pair varies.
In fact a nonzero difference of unit vectors has at most one
representation in an open semicircle, since the other possible pair
is obtained by reversing the order and negating both vectors.
For compact subarcs the products therefore have disjoint spectral
supports. The general case follows by the $L^2$ approximation above.
Let
\[
 C_n=\sum_{\substack{I,J\in\mathcal P_n\\ I\ne J}}Y_I\overline{Y_J},\qquad
 D_n=\sum_{I\in\mathcal P_n}|Y_I|^2,\qquad m=\|Y\|_2^2.
\]
On refining the partition, the new terms from pairs within each
old interval are orthogonal to all terms of $C_n$. Thus for $k>n$,
by \eqref{eq:separate} we have
\[
 \|C_k-C_n\|_2^2=\|C_k\|_2^2-\|C_n\|_2^2,\qquad
 \|C_n\|_2^2=\sum_{\substack{I,J\in\mathcal P_n\\ I\ne J}}m_I m_J
             =m^2-\sum_{I\in\mathcal P_n}m_I^2 .
\]
Since $\max_{I\in\mathcal P_n}m_I\to0$ by atomlessness, $C_n$ converges in $L^2$
to a centered variable $C$ of norm $m$. Thus $D_n=|Y|^2-C_n$
converges in $L^1$. For any choice of $\xi_I\in I$ we have
\[
 \|\pi(x)D_n-D_n\|_1
 \le 2\sum_{I\in\mathcal P_n}\|Y_I\|_2
      \|\pi(x)Y_I-e^{2\pi i x\cdot\xi_I}Y_I\|_2
 \ll 2^{-n}|x|m .
\]
Thus the limit of $D_n$ is invariant. By ergodicity and
$\mathbb E D_n=m$, we obtain $|Y|^2=m+C$. Hence
$\mathbb E|Y|^4=m^2+\|C\|_2^2=2m^2$.

The same calculation applies to the projection of $Y$ onto any
subarc. As compact subarcs increase to the open semicircle, the
projections onto the two omitted arcs tend to zero in $L^2$ and
hence in $L^4$. For a projection $Z$ onto a compact subarc,
neither $Z^4$ nor $Z^3\overline Z$ has zero in its Fourier support.
Indeed, a sum of four vectors in the semicircle cannot vanish,
and a relation $\xi_1+\xi_2=\xi_4-\xi_3$ would force an antipodal
pair there, since a nonzero sum of two unit vectors determines the
unordered pair. For either product $W$, choose a Schwartz function
$a$ on $\mathbb R^2$ with $\widehat a(0)=1$ and Fourier support
sufficiently close to zero. By invariance and the support of $W$,
\[
 \mathbb E W
  =\mathbb E\int_{\mathbb R^2}a(x)\pi(x)W\,\mathrm{d}x=0.
\]
Passing to the limit, we get
$\mathbb E Y^4=\mathbb E Y^3\overline Y=0$. Hence
\[
 \mathbb E X^4=6\mathbb E|Y|^4=12m^2=3(\mathbb E X^2)^2.
\]
We apply \eqref{eq:fourth} to $\sum_{j=1}^4 t_j X_j$ for real $t_j$
and compare the coefficients of $t_1t_2t_3t_4$ to obtain the joint formula.
In particular, for any complex $Y$ with atomless spectral measure
on the circle we have
\begin{equation}\label{eq:wick-complex}
 \mathbb E|Y|^4=2\|Y\|_2^4+|\mathbb E Y^2|^2\le3\|Y\|_2^4.
\end{equation}
\end{proof}

\subsection{Ergodic components of a limiting process}\label{sec:components}

We shall take a weak limit of ergodic laws in Section~\ref{sec:optimizer}.
The following lemma determines the covariance on almost every
ergodic component of the limit.

\begin{lemma}\label{lem:component}
Suppose real continuous random fields on $\mathbb R^2$ converge in law
to a stationary field in the topology of local uniform convergence.
Assume that their joint second and fourth moments at every fixed
list of points converge to those of a centered stationary Gaussian field with atomless
finite spectral measure $\rho$ on $S^1$. Then almost every ergodic component of the
limit has mean zero and spectral measure $\rho$ at the origin.
\end{lemma}

\begin{proof}
The fourth moment bound gives uniform integrability of products of
two evaluations, so the second moments pass to the limit. Write $h$
for the limiting field and $\mathbb E$ for expectation under its law.
For $m\ge1$, $b_j\in\mathbb R$ and $w_j\in\mathbb R^2$ $(1\le j\le m)$,
let $Z=\sum_{j=1}^m b_jh(w_j)$. Its spectral measure is
\[
 \mathrm{d}\rho_Z(\xi)
  =\left|\sum_{j=1}^m b_j e^{2\pi i w_j\cdot\xi}\right|^2\,\mathrm{d}\rho(\xi).
\]
In particular $\rho_Z(\{0\})=0$, so the invariant projection of $Z$
vanishes. Also $Z\in L^4$ by lower semicontinuity of the fourth moment.

Let $\mathcal I$ denote the invariant $\sigma$-field and let
$\alpha$ be a finitely supported probability measure on the plane.
Since $\mathbb E[\pi(x)Z^2\mid\mathcal I]=\mathbb E[Z^2\mid\mathcal I]$,
we get by $L^2$ contraction and lower semicontinuity
\begin{align*}
 \|\mathbb E[Z^2\mid\mathcal I]-\mathbb E Z^2\|_2^2
 &\le \mathbb E\left|\int_{\mathbb R^2}
      \big(\pi(x)Z^2-\mathbb E Z^2\big)\,\mathrm{d}\alpha(x)\right|^2\\
 &\le 2\int_{\mathbb R^2}|\widehat\alpha(\xi)|^2\,\mathrm{d}(\rho_Z*\rho_Z)(\xi).
\end{align*}
Indeed, the square in the expectation is a nonnegative continuous
function of finitely many evaluations. Its expectation is bounded
by the limit of the corresponding expectations for the original
fields. By the moment hypotheses we can compute this limit using
the same linear combination $Z_G$ of the Gaussian field values. We have
\[
 \operatorname{Cov}\big(\pi(x)Z_G^2,\pi(y)Z_G^2\big)
   =2\left(\int_{S^1}e^{2\pi i(x-y)\cdot\xi}\,\mathrm{d}\rho_Z(\xi)\right)^2.
\]
We integrate this identity over $\mathbb R^2\times\mathbb R^2$ against
$\mathrm{d}\alpha(x)\,\mathrm{d}\alpha(y)$ to obtain the second
inequality. Let $\alpha_N$ be the uniform probability measure on
$\{0,\ldots,N-1\}^2$. Then
\[
 \widehat\alpha_N(\xi)=\prod_{\ell=1}^2
    \left(\frac1N\sum_{j=0}^{N-1}e^{-2\pi i j\xi_\ell}\right)
 \longrightarrow\mathbf1_{\mathbb Z^2}(\xi).
\]
Since $\rho_Z*\rho_Z$ is atomless, it assigns measure zero to
$\mathbb Z^2$. By dominated convergence we obtain
$\mathbb E[Z^2\mid\mathcal I]=\mathbb E Z^2$ almost surely.
For rational $b_j,w_j$ we may polarize on a common set of components
of full measure. Thus
\[
 \mathbb E[h(w_1)h(w_2)\mid\mathcal I]
    =\int_{S^1}e^{2\pi i(w_1-w_2)\cdot\xi}\,\mathrm{d}\rho(\xi)
    \qquad(w_1,w_2\in\mathbb Q^2).
\]
Strong continuity on each component extends the identity to all
$w_1,w_2\in\mathbb R^2$.
\end{proof}

\subsection{Selection of an extremal law}\label{sec:optimizer}

We call a real vector $X$ admissible if $\sigma_X\le\sigma$.
In particular, $\mathbb E X=0$. Consider the non-Gaussian linear
combination of translates at the beginning of this section.
By the triangle inequality and the spectral bounds in
Theorem~\ref{thm:gaussian}, the $L^2$ norm of its spectral projection
onto any Borel set $B$ is $O(\sigma(B)^{1/2})$. Multiplying by a
suitable nonzero constant, we obtain an admissible non-Gaussian
variable $X_0$.

Fix $t\ne0$ at which the characteristic function of $X_0$ differs
from that of a centered Gaussian of the same variance.
For $v=\mathbb E X^2>0$ let
\begin{equation}\label{eq:functional}
 \Phi(X)=\frac{|\mathbb E e^{2\pi i tX}-e^{-2\pi^2t^2v}|}{v}.
\end{equation}
Set $\Phi(0)=0$ and let $s$ be the supremum of $\Phi$ over all
admissible vectors on all ergodic systems.

\begin{lemma}\label{lem:optimizer}
The supremum $s$ is attained. No maximizer is the sum of two
independent admissible vectors of positive variance on its system.
\end{lemma}

\begin{proof}
By Cauchy--Schwarz and Lemma~\ref{lem:wick} we have
$\mathbb E|X|^3\le\sqrt3\,v^{3/2}$. By Taylor's formula,
$\mathbb E e^{2\pi i tX}=e^{-2\pi^2t^2v}+O_t(v^{3/2})$
uniformly for $v\le1$. Hence $\Phi(X)\ll_t v^{1/2}$ and the
supremum $s$ is finite. Since $\Phi(X_0)>0$, the variances along
any maximizing sequence are bounded away from zero for all
sufficiently large indices.

We take such a sequence and consider the laws of the fields
$\pi(x)X$. By Lemma~\ref{lem:wick} we have
\[
 \mathbb E|\pi(x)X-\pi(y)X|^4
 =3\left(\int_{S^1}|e^{2\pi i x\cdot\xi}-e^{2\pi i y\cdot\xi}|^2\,
                   \mathrm{d}\sigma_X(\xi)\right)^2
 \le 3(2\pi)^4|x-y|^4
\]
and $\mathbb E X^2\le1$. By Kolmogorov's criterion the fields have
continuous versions and their laws are tight for local uniform
convergence. We pass to a subsequence along which both the laws
and the spectral measures converge weakly. The limiting law is
stationary. Since the fourth moments at the origin are at most $3$,
the second moments pass to the limit. Thus the limiting field has
positive variance and its value of $\Phi$ is $s$. Its spectral
measure is the weak limit of the spectral measures, hence bounded
by $\sigma$. By the pairing formula of Lemma~\ref{lem:wick}, the
joint fourth moments along the sequence converge to those of the
centered Gaussian field with this spectral measure.

Write the ergodic decomposition of the limiting law as
$\int_{\Omega_0}P_\omega\,\mathrm{d}\lambda(\omega)$, where
$(\Omega_0,\lambda)$ is the probability space of ergodic components.
By Lemma~\ref{lem:component},
on almost every component $P_\omega$ the coordinate $h(0)$ is
admissible and has the same variance $v$ as on the whole space.
By the triangle inequality and the definition of $s$,
\[
 sv\le\int_{\Omega_0}\left|\mathbb E_{P_\omega}e^{2\pi i t h(0)}
              -e^{-2\pi^2t^2v}\right|\,\mathrm{d}\lambda(\omega)\le sv,
\]
so almost every component attains the supremum.

Suppose $X=X_1+X_2$ with independent admissible summands of positive variances
$v_1,v_2$. By independence and $|\mathbb E e^{2\pi i tX_2}|\le1$ we have
\[
 (v_1+v_2)\Phi(X)
 \le v_1\Phi(X_1)+e^{-2\pi^2t^2v_1}v_2\Phi(X_2)
 \le s(v_1+e^{-2\pi^2t^2v_1}v_2)<s(v_1+v_2).
\]
Thus $X$ cannot maximize $\Phi$.
\end{proof}

\subsection{A spectral projection of finite rank}\label{sec:projection}

Fix a maximizer $X$ in Lemma~\ref{lem:optimizer}. In any ergodic
system we call a real variable a \emph{copy} if its translates
have the same joint law as those of the maximizer. The joint law
of several copies may vary. We show that a projection of bounded
rank controls the distances between copies near any fixed one.

In each realization let $\mathcal H_0$ be the closed real subspace of $L^2$ consisting
of vectors with spectral measure absolutely continuous with respect
to $\sigma_X$. It contains every copy of $X$.

Write $v=\mathbb E X^2$. Choose $w\in\mathbb C$ of modulus one so that for
$g(u)=\Re(w e^{2\pi i tu})$ we have
\[
 \mathbb E g(X)-(\Re w)e^{-2\pi^2t^2v}=s v.
\]
By \eqref{eq:functional}, for every admissible $Y$,
\[
 \mathbb E g(Y)-(\Re w)e^{-2\pi^2t^2\mathbb E Y^2}-s\mathbb E Y^2\le0
\]
with equality at every copy. The derivative of the left side at $X$ in a real direction
$D\in L^2$ is
\begin{equation}\label{eq:gradient}
 \mathbb E[(g'(X)-(\mathbb E g''(X)+\lambda_*)X)D],
 \qquad \lambda_*=(2+4\pi^2 t^2 v)s>0.
\end{equation}
Indeed, $g''=-4\pi^2t^2g$, so
$\mathbb E g''(X)+\lambda_*=2s-4\pi^2t^2(\Re w)e^{-2\pi^2t^2v}$.

Let $Y,Z$ be copies and write $D=Y-Z$. Every point on the segment
joining $Y$ and $Z$ is admissible by the triangle inequality for
each spectral projection. Hence the directional derivatives at $Y$
along $-D$ and at $Z$ along $D$ are both nonpositive. Applying
\eqref{eq:gradient} at these two points and adding, we obtain
\[
 \lambda_*\|D\|_2^2\le\mathbb E[(g'(Y)-g'(Z))D]
                              -\mathbb E g''(X)\|D\|_2^2.
\]
Assume $\|Y-X\|_2,\|Z-X\|_2\le r$. We write
$g'(Y)-g'(Z)=D\int_0^1g''(Z+uD)\,\mathrm{d}u$ and replace
$g''(Z+uD)$ by $g''(X)$. The error in the expectation is at most
\[
 \tfrac12\|g'''\|_\infty\mathbb E[(|Y-X|+|Z-X|)|D|^2]
 \le\sqrt3\,r\|g'''\|_\infty\|D\|_2^2
\]
by Cauchy--Schwarz and Lemma~\ref{lem:wick} applied to $D$.
Choose $r$ so that $\sqrt3\,r\|g'''\|_\infty\le\lambda_*/4$.
Then with $h(u)=g''(u)-\mathbb E g''(X)$ we have
\begin{equation}\label{eq:secant}
 \mathbb E[h(X)D^2]\ge \tfrac34\lambda_*\|D\|_2^2.
\end{equation}

For a copy $C$ let $M_C$ be the compression to $\mathcal H_0$ of
multiplication by $h(C)$. Thus $\langle M_C U,V\rangle=\mathbb E[h(C)UV]$
for $U,V\in\mathcal H_0$. Let $(U_j)_{j\in\mathcal J}$ be an orthonormal
basis of $\mathcal H_0$, with $\mathcal J\subseteq\mathbb N$.
By Lemma~\ref{lem:wick} the variables $U_iU_j$ for
$i,j\in\mathcal J$, $i<j$, and $(U_j^2-1)/\sqrt2$ for
$j\in\mathcal J$ form an orthonormal
family. Since $\mathbb E h(C)=0$, Bessel's inequality gives
the following bounds for the Hilbert--Schmidt norms.
\begin{equation}\label{eq:HS}
 \begin{aligned}
 \|M_C\|_{\rm HS}^2
   &=\sum_{i,j\in\mathcal J}|\mathbb E[h(C)U_iU_j]|^2
     \le 2\|h(C)\|_2^2,\\
 \|M_C-M_Y\|_{\rm HS}
   &\le\sqrt2\|g'''\|_\infty\|C-Y\|_2 .
 \end{aligned}
\end{equation}
For the second estimate we use $h(C)-h(Y)$ in place of $h(C)$.

Let $P_C=\mathbf1_{(\lambda_*/2,\infty)}(M_C)$ and
$V_C=P_C\mathcal H_0$. By \eqref{eq:HS} we have
$\dim V_C\le8\|h(C)\|_2^2/\lambda_*^2$ in every ergodic realization.
For copies $Y,Z$ within distance $r$ of $C$, we apply
\eqref{eq:secant} with $X$ replaced by $C$. Since
$M_C\le\lambda_*/2$ on $V_C^\perp$, for $D=Y-Z$ we get
\[
 \tfrac34\lambda_*\|D\|_2^2
 \le\langle M_CD,D\rangle
 \le\tfrac12\lambda_*\|D\|_2^2+\|h\|_\infty\|P_CD\|_2^2 .
\]
Thus for some $c>0$ depending only on the maximizing law,
\begin{equation}\label{eq:finite-secant}
           \|P_C(Y-Z)\|_2\ge c\|Y-Z\|_2.
\end{equation}
In particular, the inner products of $Y$ with a basis of $V_C$
determine $Y$ among the copies within distance $r$ of $C$.
To use these coordinates in a joining, we shall choose a realization
of $X$ for which $V_X$ remains unchanged in every ergodic extension.

\section{A Lie group of automorphisms and commuting directions}\label{sec:group}

To compare two realizations of the extremal process on large
cubes, we adjoin an orthonormal basis of $V_X$ to $X$. We show
that in a spatially ergodic self-joining, two nearby tuples are
related by an element of a Lie group $G$ of automorphisms. In
Section~\ref{sec:directions} we choose the commuting directions
in $G$ along which we shall average.

\Needspace{13\baselineskip}
\subsection{The group determined by a finite tuple}\label{sec:finite}

Recall that the marginals of a joining of ergodic systems remain
unchanged on almost every ergodic component of the joining, by
extremality. For two extensions of a common factor $(Z,\nu)$, let
$P_{i,z}$ be the conditional law of extension $i$ over $z\in Z$
for $i=1,2$. Their relatively independent joining is
$\int_Z P_{1,z}\otimes P_{2,z}\,\mathrm{d}\nu(z)$.

\begin{proposition}\label{prop:universal}
There is an ergodic realization of $X$ generated by the spatial translates
of a finite tuple $\mathbf X=(X,v_1,\ldots,v_q)$, where
$(v_j)_{j=1}^q$ is an orthonormal basis of $V_X$ and
$\sigma_{v_j}$ is absolutely continuous with respect to $\sigma_X$
for $1\le j\le q$.
In sums over $Y\in\mathbf X$ we count $X,v_1,\ldots,v_q$
with multiplicity.
A connected Lie group $G$ acts on this system by measure preserving
automorphisms, with the spatial translations as a central subgroup.
The representation $\pi$ on $L^2$ is strongly continuous.
Let $\mathcal M$ be the union of the $G$-orbits of the tuple entries and
$\mathcal H$ its closed complex linear span. The representation on
$\mathcal H$ is faithful, each $Y\in\mathcal M$ has a $C^1$ orbit map
into $L^2$, and
\begin{equation}\label{eq:tuple-form}
 Q(B)=\sum_{Y\in\mathbf X}\|\mathrm{d}\pi(B)Y\|_2^2
 \qquad(B\in\mathfrak g)
\end{equation}
is positive definite on the Lie algebra of $G$.

For a self-joining write $Y^{(i)}$ for the variable $Y$ on
coordinate $i$, $i=0,1$. In every spatially ergodic self-joining with
$d_{\mathbf X}^2=\sum_{Y\in\mathbf X}\|Y^{(1)}-Y^{(0)}\|_2^2$
sufficiently small, a unique $g\in G$ satisfies
\begin{equation}\label{eq:graph-copy}
 Y^{(1)}=(\pi(g)Y)^{(0)}\qquad(Y\in L^2).
\end{equation}
Here $g$ is near the identity and $|\log g|\asymp d_{\mathbf X}$.
The graph joinings for $g\in G$ form a measurable set with measurable
map to $g$.
\end{proposition}

\begin{proof}
By \eqref{eq:HS}, the integer $\dim V_X$ is bounded uniformly
over all ergodic realizations of $X$. Choose one for which
$q=\dim V_X$ is maximal. Since $X$ is nonconstant, ergodicity
implies that some translation moves it. Subdividing this translation,
we obtain arbitrarily small translations moving $X$. Applying
\eqref{eq:finite-secant} to $X$ and one such translate gives $q>0$.

Choose a real orthonormal eigenbasis $v_1,\ldots,v_q$ of $V_X$ and
pass to the factor $\mathcal A$ generated by the translates of $\mathbf X$.
In any extension, conditional expectation onto this factor commutes
with translations and hence with their spectral projections. It
therefore preserves $\mathcal H_0$. It also commutes with
multiplication by $h(X)$. Thus the intersection of $\mathcal H_0$
with the factor reduces $M_X$, and the restriction is the operator
defined on the factor. The vectors $v_j$ remain eigenvectors there
and in every ergodic extension. By maximality of $q$ they span $V_X$
in all these realizations.

Let $\gamma>0$ be the difference between the least eigenvalue of
$M_X$ on $V_X$ and $\lambda_*/2$. This gap is the same in every
ergodic extension. For a copy $Y$ sufficiently close to $X$,
\eqref{eq:HS} gives $\|M_Y-M_X\|<\gamma/2$. By the variational
principle, $M_Y$ has at least $q$ eigenvalues above
$\lambda_*/2+\gamma/2$. By maximality of $q$ these are all its
eigenvalues above $\lambda_*/2$, so $\dim V_Y=q$.
Consequently
\begin{equation}\label{eq:finite-gap}
                 \|P_X-P_Y\|\ll\|X-Y\|_2.
\end{equation}
Indeed, for a unit eigenvector $v\in V_X$ with eigenvalue $a$,
\[
 (a-M_Y)(I-P_Y)v=(I-P_Y)(M_X-M_Y)v.
\]
The inverse of $a-M_Y$ on $V_Y^\perp$ has norm at most $1/\gamma$.
Applying this bound to each $v_j$ and using \eqref{eq:HS}, we get
\[
 \|(I-P_Y)P_X\|^2\le\sum_{j=1}^q\|(I-P_Y)v_j\|_2^2
 \le\gamma^{-2}\|M_X-M_Y\|_{\rm HS}^2\ll\|X-Y\|_2^2.
\]
Interchanging $X,Y$ gives the same bound for
$\|(I-P_X)P_Y\|$, with $2/\gamma$ in place of $1/\gamma$.

We show that every sufficiently close copy $Y$ in an ergodic
extension of $\mathcal A$ is already $\mathcal A$-measurable.
Assume $\|Y-X\|_2\le r$ and join two copies of the extension
independently over $\mathcal A$. Denote the two images of $Y$ by
$Y_1,Y_2$. On almost every ergodic component the marginals are
unchanged and the two images of $\mathbf X$ agree. In particular,
both inner products with the common vector $v_j$ equal
$\langle Y,v_j\rangle$. Thus on each such component
\[
 \|Y_i-X\|_2=\|Y-X\|_2\quad(i=1,2),\qquad
 \langle Y_1-Y_2,v_j\rangle=0\quad(1\le j\le q).
\]
Since the $v_j$ still span $V_X$, we have $P_X(Y_1-Y_2)=0$.
By \eqref{eq:finite-secant} we get $Y_1=Y_2$ on almost every
component. Returning to the original joining and using conditional
independence over $\mathcal A$, we obtain
\[
 2\|Y-\mathbb E[Y\mid\mathcal A]\|_2^2=\|Y_1-Y_2\|_2^2=0.
\]
Hence $Y$ is $\mathcal A$-measurable. Applying the variational
principle on $\mathcal H_0\cap L^2(\mathcal A)$ as above, we obtain
$q$ eigenvalues of $M_Y$ above the threshold already on this
subspace. Thus $V_Y\subset L^2(\mathcal A)$. Since $\dim V_Y=q$
and the gap for $Y$ is at least $\gamma/2$, we can interchange
$X$ and $Y$ by requiring $\|M_Y-M_X\|<\gamma/4$.
Indeed, the preceding argument with the factor generated by the
translates of $(Y,V_Y)$ now puts $X$ and $V_X$ in that factor.
Hence the two factors coincide.

Let $J$ be the group of automorphisms of the probability algebra
of $\mathcal A$ commuting with translations. We give $J$ the strong
operator topology on $L^2$ and write $aY=\pi(a)Y$. In a spatially
ergodic self-joining with $\|X^{(1)}-X^{(0)}\|_2$ sufficiently small,
the two images of $\mathcal A$ therefore coincide. Identifying them
gives an automorphism commuting with translations. Thus the joining
is the graph of an element of $J$.

We claim that for $b>0$ sufficiently small the set
$\{a\in J:\|aX-X\|_2\le b\}$ is compact. Given a sequence in
this set, we first take a subsequence on which $P_XaX$ converges
in the finite dimensional space $V_X$. By \eqref{eq:finite-secant}
the vectors $aX$ converge in $L^2$ to a copy of $X$, since the
joint laws of the translates pass to the limit. The proof of
\eqref{eq:finite-gap} applies to each $aX$ and this limit, since
both gaps are at least $\gamma/2$. Hence the projections onto
$aV_X=V_{aX}$ converge in operator norm to
the projection associated with this copy. Its range has dimension
$q$, so we can pass to a subsequence on which each $av_j$ converges.
Since $\|a^{-1}X-X\|_2=\|aX-X\|_2$, we may repeat the argument
for the inverses and pass to a further subsequence.

Bounded Lipschitz functions of finitely many translates of the tuple
are dense in $L^2$. Thus the operators and their inverses converge
strongly to mutually inverse unitaries preserving constants and
indicators. These unitaries commute with translations and hence
belong to $J$. This proves compactness since $L^2$ is separable
and the strong operator topology on the unitary group is metrizable.

To show that $J$ has no small subgroups, choose a compact
neighborhood of the identity on which $\|aX-X\|_2<r$ and
$\|(I-a)|_{V_X}\|<\min(c,1)$. This is possible since $V_X$ is
finite dimensional. If a subgroup lies in this neighborhood, let
$K$ be its closure and let $\mathrm{d}a$ be Haar probability measure
on $K$. The orthogonal projection onto the $K$-invariant vectors is
$A_KY=\int_K\pi(a)Y\,\mathrm{d}a$ for $Y\in L^2$.
Then $\|(I-A_K)|_{V_X}\|<\min(c,1)$. For
$a\in K$ we have $A_K(aX-X)=0$, whence
\[
 c\|aX-X\|_2\le\|P_X(aX-X)\|_2
       \le\|(I-A_K)|_{V_X}\|\|aX-X\|_2.
\]
Thus $K$ fixes $X$ and preserves $V_X$. Its averaging projection on
$V_X$ must be the identity, since it differs from it by less than one.
Since the translates of the tuple generate the system, $K$ is
trivial. By the solution of Hilbert's fifth problem in the form
of \cite[Corollary~1.5.8]{Tao}, $J$ is a Lie group. Its identity
component $G=J^\circ$ is open and contains the central spatial translations.
For $x\ne0$, the set of $\xi\in S^1$ with $x\cdot\xi\in\mathbb Z$
is finite. Since $\sigma_X$ is nonzero and atomless, no such $x$
fixes $X$. Moreover, $\widehat{\sigma_X}(x)\to0$ as $|x|\to\infty$.
Indeed, we may approximate the density in $L^1(\sigma)$ by
trigonometric polynomials and use the decay of the Bessel functions
of fixed order. Thus an unbounded sequence of translations has a
subsequence along which the translates of $X$ are separated in
$L^2$. It follows that the spatial plane is closed in $G$.

To prove differentiability, choose smooth vectors $w_1,\ldots,w_q$ such that
\[
 \sum_{j=1}^q\|v_j-w_j\|_2^2<\tfrac14\min(c^2,1).
\]
For $a\in G$ near the identity and every tuple entry $Y$ we have
\[
 \|P_X(aY-Y)\|_2\le
 \bigg(\sum_{j=1}^q|\langle Y,(a^{-1}-I)w_j\rangle|^2\bigg)^{1/2}
       +\tfrac12\min(c,1)\|aY-Y\|_2 .
\]
The first term is $O(|\log a|)$. For $Y=X$ apply \eqref{eq:finite-secant}
to deduce $\|aX-X\|_2\ll|\log a|$. For $Y=v_j$ use
$\|(I-P_X)av_j\|_2\le\|P_{aX}-P_X\|$ and \eqref{eq:finite-gap} to obtain
the same bound. Along each one-parameter subgroup, Fatou's lemma
applied to the squared difference quotients in the spectral theorem
shows that $Y$ belongs to the domain of the generator. For a basis
$(B_j)_{j=1}^{\dim\mathfrak g}$ of $\mathfrak g$, we telescope
the product in increasing order of $j$. By strong continuity,
\[
 \pi\bigg(\prod_{j=1}^{\dim\mathfrak g}\exp(t_jB_j)\bigg)Y-Y
     =\sum_{j=1}^{\dim\mathfrak g}t_j\mathrm{d}\pi(B_j)Y+o(|t|)
       \qquad(t\to0).
\]
These coordinates give differentiability at the identity. At $a$
the derivative in the direction of $a\exp(tB)$ is
$\pi(a)\mathrm{d}\pi(B)Y$, which is continuous in $a$.
By right translation the orbit map of every element of $\mathcal M$
is also $C^1$.

The representation on $\mathcal H$ is faithful since the tuple generates.
If $Q(B)=0$, then $\exp(tB)$ fixes the tuple for all $t$, hence $B=0$.
Consequently
\begin{equation}\label{eq:orbit-taylor}
 \sum_{Y\in\mathbf X}\|\pi(\exp B)Y-Y\|_2^2=Q(B)+o(|B|^2).
\end{equation}
As $d_{\mathbf X}\to0$, the automorphism identifying the two
coordinates tends strongly to the identity by density of the
Lipschitz functions used above. Thus it lies in $G$ for
$d_{\mathbf X}$ sufficiently small, and \eqref{eq:orbit-taylor}
gives $|\log g|\asymp d_{\mathbf X}$.

Conversely, for $g\in G$ the joint law of the tuple and its
image under $\pi(g)$, together with their translates, gives a
spatially ergodic graph joining. For a countable dense family
$(f_j)_{j\ge1}$ in $L^2$, the expectations
$\mathbb E_\nu[f_j^{(1)}\overline{f_k^{(0)}}]$ for $j,k\ge1$
determine a joining $\nu$ by Cauchy--Schwarz and the fixed marginals.
On a graph these expectations equal $\langle\pi(g)f_j,f_k\rangle$.
They depend continuously on $g$ and determine it uniquely by
faithfulness. On each compact set in an exhaustion of $G$ the
image is compact and the inverse is continuous. This proves the
measurability assertions.
\end{proof}

\subsection{A continuous action}\label{sec:model}

Choose a dense sequence $(Y_\nu)_{\nu\ge1}$ in $\mathcal M$ with
$(Y_1,\ldots,Y_{q+1})=\mathbf X$, including repetitions. Its linear
span is dense in $\mathcal H$.
To take limits of measures on products of our probability space in
Section~\ref{sec:empirical}, we realize the action of $G$ on a Polish
space on which it is continuous.

Let $\mathrm{d}g$ be left Haar measure on $G$. By strong continuity and Fubini's
theorem the path $g\mapsto\pi(g)\mathbf X$ defines a random element
of $L^2_{\rm loc}(G)^{q+1}$. The right action $(f\cdot a)(g)=f(ag)$
on this space is continuous. For $\chi\in C_c(G)$ we have
\[
 \int_G\pi(ag)\mathbf X\,\chi(g)\,\mathrm{d}g
    =\pi(a)\int_G\pi(g)\mathbf X\,\chi(g)\,\mathrm{d}g .
\]
The joint laws of these integrals are invariant and determine the
law of the paths. Taking $\chi$ from an approximate identity, we
recover the tuple in $L^2$ by strong continuity. Since its spatial
translates generate the original system, the paths realize the same
probability algebra. Denote this model by $(\Omega,\mathbb P)$ and
write $(\pi(a)Y)(\omega)=Y(\omega a)$.

For $Y\in L^2(\mathbb P)$ and a bounded box $D$ in an abelian
subspace of $\mathfrak g$, invariance gives
\[
 \int_\Omega\int_D |Y(\omega\exp u)|^2\,\mathrm{d}u\,\mathrm{d}\mathbb P(\omega)
    =|D|\,\|Y\|_2^2 .
\]
Thus for each such subspace almost every path is locally square
integrable. Applying the identity to the difference of two Borel
representatives shows that they give the same path in $L^2_{\rm loc}$
almost surely.

\subsection{Quadratic relations among the frequencies}\label{sec:quadratic}

Let $E=\mathbb R E_1+\mathbb R E_2$ be the plane of translations in
$\mathfrak g$, where $\exp(x_1E_1+x_2E_2)$ translates by $(x_1,x_2)$.
On $\mathcal H$ we use the self-adjoint generators
\[
 P_B=(2\pi i)^{-1}\mathrm{d}\pi(B),\qquad \pi(\exp sB)=e(sP_B).
\]
We take all products and commutators of generators on the common
domain of smooth vectors. This domain is dense by convolution on
$G$ and is preserved by each generator. On it we have
$[\mathrm{d}\pi(B),P_C]=P_{[B,C]}$. If $P_B$ vanishes on this
domain, then $P_B=0$ by closedness, and $B=0$ by faithfulness.

Write $\xi_j=P_{E_j}$ for $j=1,2$.
Since $G$ commutes with spatial translations, every member of
$\mathcal M$ has spectral measure absolutely continuous with respect
to $\sigma_X$ for the action of $E$. The same holds on $\mathcal H$
by continuity of the spectral projections. Thus $\xi_1,\xi_2$
are bounded and $\xi_1^2+\xi_2^2=1$. By centrality of $E$ they
commute with all generators.
Every nonzero homogeneous polynomial in $\xi_1,\xi_2$ is injective,
since on $S^1$ it has only finitely many zeros.

To explain the choice of commuting directions, consider first
two sample paths on a large square in the spatial plane. Suppose
that in the limit, at each point $v$ of the rescaled square,
one is obtained from the other by a spatial translation $u(v)$,
where $u$ is smooth. At frequency $\xi$ the
translation multiplies the Fourier component by $e(u(v)\cdot\xi)$.
For nearby frequencies $\xi,\xi'$ on the circle the identity
$(\xi'-\xi)\cdot(\xi'+\xi)=0$ forces the limiting mixed spectral
density to be constant along
$\xi$, as we prove in \eqref{eq:frequency-cone}--\eqref{eq:analytic-transport}.
For the translation $u(v)$ we therefore have
\[
  \xi\cdot\nabla_v e(u(v)\cdot\xi)=0,\qquad
               \xi\cdot(\mathrm{d}u(v)\xi)=0
\]
for almost every $\xi$ with respect to $\sigma_X$. Since $\sigma_X$
is nonzero and atomless, this quadratic polynomial vanishes identically.
Thus $\partial_1u_1=\partial_2u_2=\partial_1u_2+\partial_2u_1=0$,
so $u(v)=u_0+b(-v_2,v_1)$. Enlarging the square by a factor $A$
magnifies the error due to $b$ by $A$ and leaves the error due
to $u_0$ unchanged.

In general the identifying element in Proposition~\ref{prop:universal}
may belong to a larger group. We choose commuting directions
$F\supseteq E$ for which the same calculation can be made using
quadratic relations. The regularity of the identifying elements will
follow from the Fourier estimates in Section~\ref{sec:compare}.

For an abelian subspace $V\supseteq E$, let $P_V$ denote the
family of generators $P_B$ for $B\in V$. They strongly commute
since their one-parameter groups commute. Let $I_V$ be the space
of real polynomials of degree at most two on $V^*$ vanishing on
the joint spectral support of $P_V$. We can test these identities
on smooth vectors. Indeed, the spectral calculus defines a closed
operator $p(P_V)$, so if its kernel contains the smooth vectors,
it contains all of $\mathcal H$.
We also write $B$ for the coordinate $\zeta\mapsto\zeta(B)$ on
$V^*$. The joint spectrum separates the vectors in $V$ by faithfulness.
In a polynomial identity we use $\xi_j$ for the coordinate
$\zeta(E_j)$ as well as for the corresponding operator.

Consider abelian spaces obtained from $E$ by adjoining pairs $B,C$
successively, possibly adding only one dimension, subject to relations
\begin{equation}\label{eq:triangular-pair}
          \xi_1 B+\xi_2 C=f(K_1,\ldots,K_k)
\end{equation}
of degree at most two, where $K_1,\ldots,K_k$ belong to the space
already obtained. Call these spaces triangular. Within a common
abelian space their sums are triangular by concatenation.

For each triangular $V$ let $\mathcal D(V)$ consist of linear maps $Y$ from
$V$ to its centralizer in $\mathfrak g$ satisfying
\begin{equation}\label{eq:tangent-map}
  \sum_{j=1}^{\dim V}(\partial_jp)(P_V)\,P_{Y(H_j)}=0\qquad(p\in I_V)
\end{equation}
on smooth vectors, in any basis $(H_j)_{j=1}^{\dim V}$ of $V$. We call these maps
tangent to the relations. If $Y$ takes values in an abelian space
containing $V$, then $V+Y(V)$ is triangular. Differentiating the
circle relation gives $\xi_1Y(E_1)+\xi_2Y(E_2)=0$, so we may
adjoin $Y(E_1),Y(E_2)$. At each subsequent pair
\eqref{eq:tangent-map} gives
\begin{equation}\label{eq:lift}
  \xi_1Y(B)+\xi_2Y(C)=
  \sum_{\ell=1}^k(\partial_\ell f)(K_1,\ldots,K_k)Y(K_\ell)
     -B Y(E_1)-C Y(E_2),
\end{equation}
again of degree at most two in generators already adjoined.

\Needspace{10\baselineskip}
\subsection{The choice of commuting directions}\label{sec:directions}

In the plane calculation of Section~\ref{sec:quadratic}, the
linear part of the displacement depends on one scalar. In higher
dimension we need the same assertion for its restriction to $E$.
We also need to know that a displacement $u$ with
$\mathrm{d}u(v)\in\mathcal D(F)$ is affine. For smooth $u$,
differentiating this inclusion in a fixed direction $w$ gives
$\mathrm{d}^2u(v)(w,\cdot)\in\mathcal D(F)$, since $\mathcal D(F)$
is a linear space. This explains the last condition below.

\begin{lemma}\label{l:algebra}
There is a triangular $F$ with the following properties.\nopagebreak
\begin{enumerate}
\item Every $Y\in\mathcal D(F)$ takes values in $F$.
\item Each $Y|_E$ is a scalar multiple of rotation through $\pi/2$.
\item A symmetric bilinear map $S:F\times F\to\mathfrak g$ for which
$S(v,\cdot)\in\mathcal D(F)$ for every $v\in F$ vanishes.
\end{enumerate}
\end{lemma}

\begin{proof}
We first examine endomorphisms of a triangular space $V$.
For $D\in\mathcal D(V)$ mapping $V$ to itself, the derivation
defined by $H\mapsto D(H)$ on linear polynomials preserves $I_V$
by \eqref{eq:tangent-map}. Its exponential at $s$ acts on these
polynomials by substitution of $\zeta\circ e^{sD}$ for $\zeta$,
and the product rule gives the same formula on their products.
Thus every identity in $I_V$ holds at $\zeta\circ e^{sD}$ for
every real $s$ and every $\zeta$ in the joint spectral support.
We claim that
\begin{equation}\label{eq:speed}
 \zeta(e^{sD}(E_1+iE_2))=(\xi_1+i\xi_2)e^{i\beta_D s}
\end{equation}
for a real function $\beta_D$ with finite range. Indeed, the
circle relation gives $|\zeta(e^{sD}E_j)|\le1$ for $j=1,2$.
Since finitely many spectral evaluations separate $V$, the two
orbits $e^{sD}E_j$ are bounded. Taking a basis from these orbits,
we see that $e^{sD}$ is uniformly bounded on their span for
$s\in\mathbb R$.
By Jordan normal form the left side is a finite exponential sum
with real frequencies. It has modulus one, so only one frequency can
occur, as is seen by taking the difference of the largest and smallest
frequencies in its squared modulus. Differentiation at zero gives
measurability of $\beta_D$.

To see what (3) requires, let $U$ be triangular and let $S$ be
a symmetric bilinear map with $S(v,\cdot)\in\mathcal D(U)$ for
every $v\in U$. Applying \eqref{eq:tangent-map} to the circle
relation and using symmetry, we obtain
\[
 \xi_1 P_{S(E_1,v)}+\xi_2 P_{S(E_2,v)}=0\qquad(v\in U).
\]
Thus $Y_0=S(E_2,\cdot)$ and $Y_1=-S(E_1,\cdot)$ are tangent maps
satisfying \eqref{eq:chain} below with $m=1$. In general we call
a list of nonzero maps $Y_0,\ldots,Y_m\in\mathcal D(U)$ a chain if
\begin{equation}\label{eq:chain}
         \xi_1 P_{Y_{j+1}(v)}=\xi_2 P_{Y_j(v)}
                 \qquad(v\in U,\ 0\le j<m).
\end{equation}
If one map in a list satisfying \eqref{eq:chain} vanishes, all do,
by injectivity of $\xi_1,\xi_2$ and faithfulness. Our aim is to
choose $F$ for which every chain has just one member. The two maps
above will then vanish for $U=F$, and the successive relations
\eqref{eq:triangular-pair} will give the same conclusion for the
other generators.

First, a chain has at most $\dim\mathfrak g$ members.
Choose $v$ with $Y_0(v)\ne0$. Iterating \eqref{eq:chain},
we have on smooth vectors
\[
 \xi_1^m P_{Y_j(v)}=\xi_1^{m-j}\xi_2^jP_{Y_0(v)}\qquad(0\le j\le m).
\]
A nontrivial linear dependence among the $Y_j(v)$ would therefore
give a nonzero homogeneous polynomial in $\xi_1,\xi_2$ annihilating
the range of $P_{Y_0(v)}$ on smooth vectors. This contradicts
injectivity and faithfulness.

Choose a triangular $\mathfrak h$ of maximum dimension. We claim that
for each triangular $U\subseteq\mathfrak h$, every longest chain
$Y_0,\ldots,Y_m$ for $U$ takes values in $\mathfrak h$.

We first show that all $Y_j(v)$ commute with $\mathfrak h$.
They commute with $E$ by centrality. Suppose they commute with the
generators preceding a pair $B,C$ in \eqref{eq:triangular-pair}
for $\mathfrak h$. Since $[B,U]=[C,U]=0$, the Jacobi identity
shows that $[B,Y_j(v)]$ and $[C,Y_j(v)]$ centralize $U$.
Taking commutators in \eqref{eq:tangent-map} with
$\mathrm{d}\pi(B)$ and $\mathrm{d}\pi(C)$, we obtain
$[B,Y_j],[C,Y_j]\in\mathcal D(U)$. In \eqref{eq:triangular-pair}
the right hand side commutes with $\mathrm{d}\pi(Y_j(v))$ by
the induction hypothesis. Hence
\[
      \xi_1 P_{[B,Y_j(v)]}=-\xi_2 P_{[C,Y_j(v)]}.
\]
Taking the commutator in \eqref{eq:chain} with $\mathrm{d}\pi(C)$
and using the last identity for $j=m$, we see that
\[
 [C,Y_0],\ldots,[C,Y_m],-[B,Y_m]
\]
satisfy \eqref{eq:chain}. Since the original chain has maximum
length, one of these maps vanishes. Hence all vanish, and the
preceding identity gives $[B,Y_j]=0$ for every $j$. This proves
the commutation by induction.

If $B',C'$ commute with $\mathfrak h$ and
$\xi_1P_{B'}+\xi_2P_{C'}$ is a polynomial of degree at most two in
$P_{\mathfrak h}$,
commuting with $\mathrm{d}\pi(B')$ gives $\xi_2P_{[B',C']}=0$.
By injectivity of $\xi_2$ and faithfulness, $[B',C']=0$.
Thus we can adjoin $B',C'$ to $\mathfrak h$, so both already
belong to $\mathfrak h$ by maximality. Apply this argument first
to $Y_j(E_1),Y_j(E_2)$ using the circle relation. For each
successive pair $B,C$ of $U$, the right hand side of
\eqref{eq:lift} in operator form is then a polynomial of degree
at most two in $P_{\mathfrak h}$. The same argument gives
$Y_j(B),Y_j(C)\in\mathfrak h$, proving the claim.

Choose a triangular $F\subseteq\mathfrak h$ of least dimension with
the same property, namely that every longest chain for every
triangular $U\subseteq F$ takes values in $F$.
We show that no chain for $F$ has two or more members.
Otherwise choose a longest chain for $F$. By the defining property
of $F$ its first two members $D,D'$ are endomorphisms of $F$ with
$\xi_1D'=\xi_2D$ on the joint spectrum. Applying this relation to
$E_1+iE_2$ and differentiating \eqref{eq:speed} at $s=0$ gives
$\xi_1\beta_{D'}=\xi_2\beta_D$. Both functions have finite range.
If either is nonzero, the direction $(\xi_1,\xi_2)$ belongs to a
finite set. The spatial spectral measures on $\mathcal H$ are
atomless, so both functions vanish almost everywhere for every
joint spectral measure. By \eqref{eq:speed} and faithfulness,
$D(E)=D'(E)=0$.

Let $W$ be the largest triangular subspace in $\ker D$, obtained by
taking the sum of all such subspaces. Since $D\ne0$ and $D(E)=0$,
we have $E\subseteq W\subsetneq F$. For each triangular $U\subseteq W$
take a longest chain
$Y_0,\ldots,Y_m$ for $U$, if one exists. Its values are in $F$.
For $p\in I_U$ the expression on the left of \eqref{eq:tangent-map}
for $Y_j$ is a polynomial in $I_F$ of degree at most two. Since
$D$ vanishes on $U$, so does $D'$ by $\xi_1 D'=\xi_2 D$ and
injectivity of $\xi_1$. Differentiating this polynomial identity
by $D$ and $D'$ therefore gives $DY_j,D'Y_j\in\mathcal D(U)$.
Differentiating \eqref{eq:chain} by $D$ and using
$\xi_1D'Y_m=\xi_2DY_m$ for the last pair, we see that
\[
                     DY_0,\ldots,DY_m,D'Y_m
\]
satisfy \eqref{eq:chain}. As before, all these maps vanish by
maximality of the length. Thus $U+Y_j(U)\subseteq\ker D$.
By \eqref{eq:lift} this sum is triangular and hence lies in $W$.
Thus $W$ satisfies the defining property of $F$, contrary to
the minimality of $F$. Every nonzero map in $\mathcal D(F)$
therefore forms a longest chain by itself, proving (1).

For (3), the argument preceding \eqref{eq:chain} gives
$S(E_1,\cdot)=S(E_2,\cdot)=0$. Suppose $S$ vanishes in one
argument on all generators preceding a pair $B,C$. In
\eqref{eq:lift} with $Y=S(v,\cdot)$ the right hand side vanishes.
By symmetry $S(C,\cdot),-S(B,\cdot)$ satisfy \eqref{eq:chain},
so both vanish. Induction proves (3).

It remains to prove (2). Fix $D\in\mathcal D(F)$. For each possible value $b$ of
$\beta_D$ there are $K_{1,b},K_{2,b}\in F$ with spectral coordinates
\[
                  K_{j,b}=\xi_j\mathbf1_{\{\beta_D=b\}}\qquad(j=1,2).
\]
Indeed, let $p_b$ be a real polynomial equal to one at $b$ and zero
at the other values of $\beta_D$. Applying
$p_b(i^{-1}\mathrm{d}/\mathrm{d}s)$ to \eqref{eq:speed} at $s=0$ gives
\[
 \zeta\big(p_b(D/i)(E_1+iE_2)\big)
      =(\xi_1+i\xi_2)\mathbf1_{\{\beta_D=b\}} .
\]
Take $K_{1,b}$ and $K_{2,b}$ to be the real and imaginary parts
of $p_b(D/i)(E_1+iE_2)$.

Complex conjugation reverses the joint frequencies since the group
acts by real operators. The function $\beta_D$ is even by
\eqref{eq:speed}. Thus the spectral projection $X_b$ of $X$ onto
$\{\beta_D=b\}$ is real. The element $\exp(x_1K_{1,b}+x_2K_{2,b})$
acts on $X_b$ by spatial translation by $x$ and fixes $X-X_b$.
Hence for bounded continuous functions $f,h$ and every $x$,
\[
 \mathbb E[f(X_b)h(X-X_b)]
   =\mathbb E[(\pi(x)f(X_b))h(X-X_b)] .
\]
We average over $x\in[-R,R]^2$ with measure $(2R)^{-2}\,\mathrm{d}x$.
By the mean ergodic theorem the right hand side tends to
$\mathbb E f(X_b)\,\mathbb E h(X-X_b)$ as $R\to\infty$.
Thus $X_b$ and $X-X_b$ are independent. Both are admissible since
the spectral projections commute with spatial translations.
By Lemma~\ref{lem:optimizer} exactly one $b$ satisfies $X_b\ne0$.

If $X_b=0$, the subgroup $\{\exp(x_1K_{1,b}+x_2K_{2,b}):x\in\mathbb R^2\}$
fixes $X$ and therefore has compact closure by Section~\ref{sec:finite}.
On the spectral subspace for $\{\beta_D=b\}$ this subgroup acts
by spatial translations. For any nonzero vector in this subspace
the spatial autocorrelation tends to zero at infinity by absolute
continuity with respect to $\sigma$, so its orbit cannot be
precompact. Thus this subspace is zero, and only one value $b$
occurs on $\mathcal H$.
Differentiating \eqref{eq:speed} at zero, we get
$D(E_1)=-bE_2$ and $D(E_2)=bE_1$. This proves (2).
\end{proof}

Let $\mathcal D_0(F)=\{Y\in\mathcal D(F):Y(E)=0\}$.
Call an invertible linear map $L$ on $F$ admissible if it fixes $E$
pointwise and substitution by $\zeta\mapsto\zeta\circ L$ preserves
$I_F$ in both directions. Thus $e^B$ is admissible for
$B\in\mathcal D_0(F)$ by exponentiation. The quotient
$\mathcal D(F)/\mathcal D_0(F)$ has dimension at most one by
Lemma~\ref{l:algebra}(2). We use this bound in Section~\ref{sec:upper}.

\section{Fourier analysis of two observations}\label{sec:compare}

\subsection{The normals to the quadratic relations}\label{sec:normals}

Fix a basis $H_1=E_1,H_2=E_2,\ldots,H_d$ of $F$ and identify $F$
with $\mathbb R^d$, equipped with Lebesgue measure $\mathrm{d}v$. Write
\[
 T_u\omega=\omega\exp u\quad(u\in F),\qquad D_s=(-s,s)^d\quad(s>0).
\]
For $\omega\in\Omega$ and an admissible map $L$ close to the identity,
consider the observation
\[
             v\longmapsto \mathbf X(T_{RLv}\omega).
\]
We compare two such observations as $R\to\infty$ and both maps
tend to the identity. Suppose that the mean square of the difference
on $D_1$ is sufficiently small in terms of $A\ge1$. We shall show
that, in the limit, the observations on $D_A$ differ by an element
of $G$ whose logarithm is affine in $v$ (Corollary~\ref{prop:profiles}).
We first prove a property of the normals which we shall use to
pass from $D_1$ to $D_A$.

Let $\mathsf E$ be the spectral resolution of $F$ on $\mathcal H$
and recall the sequence $(Y_\nu)_{\nu\ge1}$ from Section~\ref{sec:model}.
For $Y\in\mathcal H$ and Borel sets $B\subset F^*$, write
\[
 \mu_Y(B)=\|\mathsf E(B)Y\|_2^2,\qquad
 \rho=\sum_{\nu=1}^{\infty}2^{-\nu}\mu_{Y_\nu}.
\]
The norms of the $Y_\nu$ are bounded since they lie in the orbits
of the entries of a finite tuple. Thus $\rho$ is finite. If $\rho(B)=0$,
then $\mathsf E(B)$ vanishes on the dense span of the $Y_\nu$, so
$\mu_Y$ is absolutely continuous with respect to $\rho$ for every
$Y\in\mathcal H$. The image of $\rho$ under
$\zeta\mapsto\xi=(\zeta(E_1),\zeta(E_2))$ is
$\sum_{\nu=1}^\infty 2^{-\nu}\sigma_{Y_\nu}$, which is absolutely continuous
with respect to $\sigma$.

Write the circle relation and the successive relations
\eqref{eq:triangular-pair} defining $F$ as $p_\ell(\zeta)=0$
for $1\le\ell\le h$.
Let $n_\ell(\zeta)=\nabla p_\ell(\zeta)$ and let $\mathcal N(\zeta)$
be the span of these normals. We have
\begin{equation}\label{eq:analytic-transverse}
 \mathcal N(\zeta)+\mathcal N(\zeta')=F
                 \qquad\text{if }\det(\xi,\xi')\ne0 .
\end{equation}
Indeed, if a covector $e$ annihilates both spaces, the two circle
normals give $e|_E=0$. Suppose $e$ vanishes on the generators
preceding $B,C$. Differentiating \eqref{eq:triangular-pair} in the
direction $e$ at $\zeta$ and $\zeta'$ gives
\[
 \xi_1 e(B)+\xi_2 e(C)=\xi'_1 e(B)+\xi'_2 e(C)=0 .
\]
Since $\det(\xi,\xi')\ne0$, we have $e(B)=e(C)=0$. This proves
\eqref{eq:analytic-transverse} by induction. In particular, for each unit covector $e$,
\begin{equation}\label{eq:normal-ae}
       \max_{1\le\ell\le h}|e\cdot n_\ell(\zeta)|>0
                     \qquad\text{for $\rho$-almost every }\zeta,
\end{equation}
since the exceptional set in $\supp\rho$ projects to at most two
antipodal points and the angular marginal of $\rho$ has no atoms.

\subsection{Averages on cubes}\label{sec:empirical}

Since the samples may vary with $R$, we choose a set of large
probability on which the ergodic averages converge uniformly.

\begin{lemma}\label{lem:typical}
For any countable family of $L^1(\mathbb P)$ functions and any
$\epsilon_0>0$ there is a Borel set $\mathcal G$ of probability
at least $1-\epsilon_0$ such that for every function $f$ in the family
and every bounded box $D\subset F$,
\begin{equation}\label{eq:cube}
 \int_D f(T_{RLv}\omega)\,\mathrm{d}v
       \longrightarrow |D|\int_\Omega f(\omega')\,\mathrm{d}\mathbb P(\omega')
        \qquad(R\to\infty,\ L\to I).
\end{equation}
The convergence is uniform in $\omega\in\mathcal G$ for each fixed
$f,D$. We may impose the analogous condition on $E$ at the same time.
\end{lemma}
\begin{proof}
We first take $L=I$ and a fixed box $D$ with rational endpoints.
The maximal function for the averages over $RD$ is bounded by a
constant depending on $D$ times the maximal function for centered
cubes applied to $|f|$. The weak $(1,1)$ bound transfers
from $\mathbb R^d$ by applying it up to radius $M$ to
$f(T_u\omega)\mathbf1_{D_{2M}}(u)$ on $D_M$, then integrating over
$\Omega$ against $\mathrm{d}\mathbb P(\omega)$ and dividing by $|D_M|$.
The bound is independent of $M$,
so we may let $M\to\infty$.

For bounded $b$ and $s\in F$ the averages of $b\circ T_s-b$ tend to zero,
since $|(RD+s)\mathbin{\triangle}RD|\ll_{D,s}R^{d-1}$ for $R\ge1$.
These differences and the constants span a dense subspace of $L^1$.
Indeed, any element of the annihilator is invariant and has mean
zero, hence vanishes by ergodicity of $E$. By the maximal bound we
obtain \eqref{eq:cube} almost everywhere for $L=I$.

We include the positive and negative parts of the real and imaginary
parts of each test function. We apply Egorov's theorem to this
countable family and all rational boxes, with exceptional sets of
total measure at most $\epsilon_0$. We may take suprema over rational
radii since the integrals are continuous in $R>0$ for locally
integrable paths.

For a nonnegative test and any bounded box $D$, the change of
variables $w=Lv$ gives
\[
 \int_D f(T_{RLv}\omega)\,\mathrm{d}v
 =|\det L|^{-1}\int_{LD} f(T_{Rw}\omega)\,\mathrm{d}w .
\]
For all $L$ sufficiently close to $I$, we can bound the last integral
above and below by integrals over fixed finite unions of rational
boxes with volumes arbitrarily close to $|D|$. Since $|\det L|\to1$,
we obtain \eqref{eq:cube}. The same proof works on $E$.
\end{proof}

Let $B$ range over finite unions of bounded dyadic boxes in $F^*$,
with half-open intervals in each coordinate. Consider the countable family
\[
 \mathcal Y=\{Y_\nu,\ \mathsf E(B)Y_\nu:\nu\ge1,\ B\text{ as above}\}.
\]
Every member belongs to $L^4$ by Lemma~\ref{lem:wick}. For each
$Y\in\mathcal Y$ choose bounded continuous functions $Y^{[n]}$ on $\Omega$
converging to $Y$ in $L^4$. We include $|Y|^4, |Y-Y^{[n]}|^4$ among the tests in
Lemma~\ref{lem:typical}, as well as a countable family of bounded
continuous functions determining weak convergence on $\Omega$.
We also include $X^2$ among the tests on $E$. For each nonnegative
test $f$ we have
\begin{equation}\label{eq:test-growth}
        \int_{D_s} f(T_{RLv}\omega)\,\mathrm{d}v\ll_f s^d
                    \qquad(s\ge1),
\end{equation}
uniformly for $\omega\in\mathcal G$, $R$ large and $L$ near $I$,
by \eqref{eq:cube} at scale $sR$. As in the proof of
Lemma~\ref{lem:wick}, we remove a null set so that every path
$u\mapsto(\mathsf E(B)Y_\nu)(T_u\omega)$ has Fourier support in
$\overline B\cap\supp\rho$. We use Borel representatives throughout.

\begin{lemma}\label{lem:empirical}
Let $R\to\infty$ along a sequence. For each $R$ let
$\omega_0,\ldots,\omega_k\in\mathcal G$ and let $L_0,\ldots,L_k$
be linear maps on $F$, where $k$ is fixed and $L_i\to I$ for
$0\le i\le k$. Write $\boldsymbol\omega'=(\omega'_0,\ldots,\omega'_k)$
for a point of $\Omega^{k+1}$. There is a subsequence along which
\begin{equation}\label{eq:joint}
 \mathrm{d}v\,\mathrm{d}\delta_{(T_{RL_i v}\omega_i)_{i=0}^k}(\boldsymbol\omega')
       \longrightarrow \mathrm{d}v\,\mathrm{d}\nu_v(\boldsymbol\omega')
\end{equation}
weakly on $D\times\Omega^{k+1}$ for each bounded box $D\subset F$.
For almost every $v$, $\nu_v$
is a joining of the copies of $\mathbb P$ for the diagonal $F$ action.
Convergence also holds for products
$\prod_{a=1}^{r} Z_a(\omega'_{i_a})$, where $1\le r\le4$,
$0\le i_a\le k$ and each $Z_a$ is a member of $\mathcal Y$ or its
conjugate, with bounded continuous weights in $v$ on $D$ or Schwartz
weights on $F$.

If a map $L_i$ is replaced by $L'_i$ with $R(L'_i-L_i)\to B_i$,
the new limit is obtained by translating the $i$th coordinate under
$\nu_v$ by $T_{B_i v}$, also for the indicated products.
\end{lemma}
\begin{proof}
On each fixed cube the marginal laws converge by \eqref{eq:cube},
so the joint laws are tight. We take a diagonal subsequence on
successive cubes and disintegrate the limit over $v$. The boundaries
of boxes have Lebesgue measure zero. Testing on rational subboxes
shows that each marginal of $\nu_v$ is $\mathbb P$ for almost every $v$.

Replacing $v$ by $v+s/R$ translates the $i$th coordinate by $T_{L_i s}$.
Since $L_i s\to s$, continuity of the action and tightness give
invariance of the limit under the diagonal action of $T_s$. We first
take $s$ in a countable dense set, so that $\nu_v$ is invariant under
all these translations on a common set of full measure in $v$.
Continuity then gives invariance under $F$. The assertion for $L'_i$
follows in the same way since $R(L_i'-L_i)v\to B_i v$ uniformly on
compact sets.

For the products, we replace one factor $Y$ at a time by $Y^{[n]}$.
By H\"older's inequality and \eqref{eq:cube} for $|Y-Y^{[n]}|^4$,
the limsup of the error on a fixed box is $O(\|Y-Y^{[n]}\|_4)$,
also for the changed maps. The same bound holds for the limit since
the marginals are $\mathbb P$. We let $n\to\infty$. For Schwartz
weights the tails are uniformly small by \eqref{eq:test-growth}
and dyadic summation.
\end{proof}

\subsection{Directions of constancy of the mixed spectral densities}\label{sec:constancy}

Assume now that the $L_i$ are admissible. We consider two coordinates
$0,1$ in \eqref{eq:joint} and write $\nu_v$ for their joint law at $v$.
For $\alpha,\beta\ge1$ define the mixed spectral densities by requiring
that for every Borel set $B\subset F^*$,
\begin{equation}\label{eq:analytic-density}
 \int_B c_{\alpha\beta}(v,\zeta)\,\mathrm{d}\rho(\zeta)
  =\int_{\Omega^2}\overline{(\mathsf E(B)Y_\alpha)(\omega_0)}
              (\mathsf E(B)Y_\beta)(\omega_1)\,\mathrm{d}\nu_v(\omega_0,\omega_1).
\end{equation}
The embeddings of the marginals intertwine the diagonal action and
hence its spectral projections. Thus the right side is a complex
measure in $B$, and spectral Cauchy--Schwarz gives
\begin{equation}\label{eq:analytic-cs}
 |c_{\alpha\beta}(v,\zeta)|^2\le
 \frac{\mathrm{d}\mu_{Y_\alpha}}{\mathrm{d}\rho}(\zeta)
 \frac{\mathrm{d}\mu_{Y_\beta}}{\mathrm{d}\rho}(\zeta)\le2^{\alpha+\beta}.
\end{equation}
Differentiation along the dyadic partitions gives jointly measurable
versions of these densities.

Fix $\alpha,\beta$ and a bounded dyadic box $B$, and let
\[
 C_{B,R}(v)=
 \overline{(\mathsf E(B)Y_\alpha)(T_{RL_0v}\omega_0)}
              (\mathsf E(B)Y_\beta)(T_{RL_1v}\omega_1).
\]
By Lemma~\ref{lem:empirical},
\begin{equation}\label{eq:analytic-weak}
 C_{B,R}\longrightarrow c_B(v)
   =\int_B c_{\alpha\beta}(v,\zeta)\,\mathrm{d}\rho(\zeta)
              \quad\text{in tempered distributions.}
\end{equation}
We now relate the frequency $k$ in the variable $v$ to the
frequencies in $B$. The conjugate in the first factor changes
the sign of its frequency. Thus every
$k\in\supp\widehat C_{B,R}$ has the form
\[
 k=R(\theta'-\theta),\qquad
 \theta\in L_0^*(\overline B\cap\supp\rho),\quad
 \theta'\in L_1^*(\overline B\cap\supp\rho)
\]
by convolution of compactly supported distributions. For each $p\in I_F$,
admissibility gives $p(\theta')=p(\theta)=0$. Since $p$ has degree at most two,
\[
 0=R(p(\theta')-p(\theta))
   =k\cdot\nabla p\big((\theta+\theta')/2\big).
\]
For $\zeta_B\in\overline B$, the distance from $(\theta+\theta')/2$
to $\zeta_B$ is at most $\operatorname{diam}B+o(1)$ as $L_i\to I$.
Since $\nabla p$ is affine, we get
\begin{equation}\label{eq:frequency-cone}
 |k\cdot \nabla p(\zeta_B)|\ll_p(\operatorname{diam}B+o(1))|k|
               \qquad(k\in\supp\widehat C_{B,R})
\end{equation}
uniformly on bounded regions of $F^*$. By \eqref{eq:analytic-weak} the same bound holds on
$\supp\widehat c_B$ without the $o(1)$. Indeed, every compact set
outside the limiting cone is disjoint from $\supp\widehat C_{B,R}$
for all sufficiently large $R$.

By martingale convergence and Fubini's theorem, for $\rho$-almost
every $\zeta$ we have
\[
 \frac{c_B(v)}{\rho(B)}\longrightarrow c_{\alpha\beta}(v,\zeta)
 \qquad\text{for almost every }v
\]
as the dyadic boxes $B$ decrease to $\{\zeta\}$. By \eqref{eq:analytic-cs}
the convergence also holds in tempered distributions. Taking
$\zeta_B=\zeta$ in \eqref{eq:frequency-cone}, we see that the Fourier
support of $c_{\alpha\beta}(\cdot,\zeta)$ lies in $(\nabla p(\zeta))^\perp$.
Since this function is bounded, we obtain
\begin{equation}\label{eq:analytic-transport}
 \nabla p(\zeta)\cdot\partial_v c_{\alpha\beta}(v,\zeta)=0
                               \qquad(p\in I_F).
\end{equation}
Indeed, for $\nabla p(\zeta)\ne0$ we convolve along this normal with
$A^{-1}\psi(\cdot/A)$, where $\psi$ is Schwartz and $\widehat\psi=1$
near zero. The Fourier multiplier is one near the support, so the
convolution leaves the function unchanged. Differentiating the
kernel bounds the directional derivative by
$O_{\alpha,\beta,\psi}(A^{-1})$. We let $A\to\infty$. It suffices
to take $p$ in a basis of $I_F$.

\Needspace{10\baselineskip}
\subsection{Mixed spectral measures on ergodic components}\label{sec:mixed}

Proposition~\ref{prop:universal} applies to ergodic joinings for the
spatial plane. The joining $\nu_v$ in Lemma~\ref{lem:empirical}
need not be ergodic. We first treat its decomposition under $F$
and then pass to the smaller group $E$.

\begin{lemma}\label{lem:analytic-determinism}
For almost every $v$, the mixed spectral measures in
\eqref{eq:analytic-density} are unchanged on almost every ergodic
component of $\nu_v$ for the diagonal $F$ action.
\end{lemma}

\begin{proof}
Fix $\alpha,\beta$ and a bounded dyadic box $B$ of positive
$\rho$-measure. For a null box the assertion follows from the
marginals. We estimate the variance of the mixed spectral measure
of $B$ over the ergodic components. By \eqref{eq:frequency-cone},
subdividing $B$ confines the Fourier support of each product to
a narrow cone. At any sufficiently large frequency only boxes of
small total $\rho$-measure can contribute.

Let $\chi$ be a nonzero Schwartz function on $F$ with
$\supp\widehat\chi$ in the unit ball. Partition $B$ into finitely
many dyadic boxes of diameter at most $\eta<1$, and denote those
of positive $\rho$-measure by $B_1,\ldots,B_N$. For $1\le j\le N$
let $f_{j,R}=\chi(C_{B_j,R}-c_{B_j})$. For each dyadic box
$S\subseteq B$ write
\[
 C_S^\infty(\omega_0,\omega_1)
   =\overline{(\mathsf E(S)Y_\alpha)(\omega_0)}
              (\mathsf E(S)Y_\beta)(\omega_1).
\]
Let $\mathcal I$ be the invariant $\sigma$-field for the diagonal
$F$ action on $F\times\Omega^2$ with probability measure proportional to
$|\chi(v)|^2\,\mathrm{d}v\,\mathrm{d}\nu_v(\omega_0,\omega_1)$.
Since the action fixes $v$,
almost every ergodic component is supported on a single fiber.
By uniqueness of disintegration, grouping the components according
to $v$ gives the ergodic decomposition of $\nu_v$ for almost every
$v$ with respect to $|\chi(v)|^2\,\mathrm{d}v$.

On almost every component the marginals are $\mathbb P$, since
$\mathbb P$ is ergodic under $F$. Both coordinate embeddings
intertwine the spectral projections with those of the diagonal
action. Thus for $i\ne j$ the projections onto $B_i$ and $B_j$
in the two coordinates have orthogonal ranges on this component.
Expanding both factors of $C_B^\infty$, we obtain
\[
 \mathbb E[C_B^\infty\mid\mathcal I]
    =\sum_{j=1}^N\mathbb E[C_{B_j}^\infty\mid\mathcal I].
\]
The sum $c_B(v)=\sum_{j=1}^N c_{B_j}(v)$ is $\mathcal I$-measurable.
By contraction of conditional expectation in $L^2$,
\begin{equation}\label{eq:analytic-ergodic}
 \begin{aligned}
 &\int_F\int_{\Omega^2}|\chi(v)|^2
   \left|\mathbb E[C_B^\infty\mid\mathcal I](v,\omega_0,\omega_1)-c_B(v)\right|^2
       \,\mathrm{d}\nu_v(\omega_0,\omega_1)\,\mathrm{d}v\\
 &\quad\le\int_F\int_{\Omega^2}|\chi(v)|^2
   \left|\sum_{j=1}^N C_{B_j}^\infty(\omega_0,\omega_1)-c_B(v)\right|^2
       \,\mathrm{d}\nu_v(\omega_0,\omega_1)\,\mathrm{d}v\\
 &\quad=\lim_{R\to\infty}\left\|\sum_{j=1}^N f_{j,R}\right\|_{L^2(F)}^2 .
 \end{aligned}
\end{equation}
To justify the equality, keep the partition fixed and expand the
square. The terms of degree four converge by Lemma~\ref{lem:empirical}
with weight $|\chi|^2$. In particular, by Cauchy--Schwarz on
$\nu_v$ and \eqref{eq:wick-complex} on each marginal,
\[
 \begin{aligned}
 \lim_{R\to\infty}\|\chi C_{B_j,R}\|_2^2
 &=\int_F|\chi(v)|^2\|C_{B_j}^\infty\|_{L^2(\nu_v)}^2\,\mathrm{d}v\\
 &\le 3\|\chi\|_2^2\mu_{Y_\alpha}(B_j)\mu_{Y_\beta}(B_j)
 \ll_{\chi,\alpha,\beta}\rho(B_j)^2 .
 \end{aligned}
\]
This bound and \eqref{eq:analytic-weak} give
$\chi C_{B_j,R}\rightharpoonup\chi c_{B_j}$ in $L^2(F)$.
Testing against $\chi c_B$ gives the mixed terms in
\eqref{eq:analytic-ergodic}. In particular,
\[
 \limsup_{R\to\infty}\|f_{j,R}\|_2
 \ll_{\chi,\alpha,\beta}\rho(B_j)\qquad(1\le j\le N).
\]

For each fixed $k\in F^*$, testing \eqref{eq:analytic-weak} against
$\chi(v)e^{-2\pi i k\cdot v}$ gives $\widehat f_{j,R}(k)\to0$.
By \eqref{eq:test-growth}, the $L^1$ norms of $f_{j,R}$ are bounded
uniformly in $R$. Thus for a fixed partition, dominated convergence
gives $\widehat f_{j,R}\to0$ in $L^2$ on every fixed ball.

For $|k|>1/\eta$ let $e=k/|k|$ and
$\mathcal J(k)=\{1\le j\le N:\widehat f_{j,R}(k)\ne0\}$.
Multiplication by $\chi$ enlarges the Fourier support by at most the
unit ball. For $j\in\mathcal J(k)$ we apply \eqref{eq:frequency-cone}
to $C_{B_j,R}$ and its limit. For every $\zeta\in B_j$ we get
\[
 \max_{1\le\ell\le h}|e\cdot n_\ell(\zeta)|
 \ll_B \eta+o_{R\to\infty}(1)+|k|^{-1}\ll\eta
\]
once $R$ is sufficiently large in terms of $\eta$. Consequently
$\sum_{j\in\mathcal J(k)}\rho(B_j)=o_{\eta\to0}(1)$ uniformly in
$k$ in this range. Indeed, along any sequence with $\eta\to0$ we can pass
to a subsequence on which $e$ tends to a unit covector $e_0$.
For $\rho$-almost every $\zeta$ at least one normal has nonzero
pairing with $e_0$ by \eqref{eq:normal-ae}. Such a $\zeta$ eventually
belongs to none of the contributing boxes. We conclude by dominated
convergence.

Cauchy--Schwarz now gives
\[
 \left|\sum_{j=1}^N\widehat f_{j,R}(k)\right|^2
 \le\left(\sum_{j\in\mathcal J(k)}\rho(B_j)\right)
    \sum_{j=1}^N\frac{|\widehat f_{j,R}(k)|^2}{\rho(B_j)} .
\]
We integrate over $\{k\in F^*:|k|>1/\eta\}$ against $\mathrm{d}k$
and use Plancherel's formula. The integral over $|k|\le1/\eta$
tends to zero for fixed $\eta$, so
\[
 \limsup_{R\to\infty}\left\|\sum_{j=1}^N f_{j,R}\right\|_2^2
 \le o_{\eta\to0}(1)
   \sum_{j=1}^N\frac{\limsup_{R\to\infty}\|f_{j,R}\|_2^2}{\rho(B_j)}
 \ll o_{\eta\to0}(1)\rho(B).
\]
The left side of \eqref{eq:analytic-ergodic} is independent of the
partition and therefore zero. Since $\widehat\chi$ has compact support,
$\chi$ is real analytic and hence nonzero almost everywhere.
The conclusion follows for almost every
$v$ and almost every ergodic component, simultaneously for all boxes
and all indices. The boxes determine the measures, and the assertion
extends to $\mathcal H$ by density and spectral Cauchy--Schwarz.
\end{proof}

\subsection{Graph joinings}\label{sec:alignment}

We next show that $\nu_v$ is determined by an automorphism
when the two tuples are close. Let
\[
 d(v)^2=\sum_{Y\in\mathbf X}\int_{\Omega^2}
 |Y(\omega_1)-Y(\omega_0)|^2\,\mathrm{d}\nu_v(\omega_0,\omega_1).
\]
\begin{proposition}\label{prop:alignment}
There is a constant $d_0>0$ such that for almost every $v$ with
$d(v)<d_0$, the joining $\nu_v$ is a single graph.
More precisely, there is a measurable
$g(v)\in G$ centralizing $\exp F$ such that
\begin{equation}\label{eq:analytic-graph}
 Y^{(1)}=(\pi(g(v))Y)^{(0)}\quad \text{in }L^2(\nu_v)
 \quad (Y\in L^2(\mathbb P)),\qquad |\log g(v)|\ll d(v).
\end{equation}
\end{proposition}
\begin{proof}
Fix $v$ for which Lemma~\ref{lem:analytic-determinism} holds and $d(v)<d_0$.
The spatially ergodic decomposition may be finer than the
decomposition under $F$. For $Y,Z\in\mathcal H$ we show that
conditioning $\overline{Z^{(0)}}Y^{(1)}$ on the spatially invariant
$\sigma$-field already gives an $F$-invariant function. We can
then apply Lemma~\ref{lem:analytic-determinism}.

Let $\mathcal I_E$ be the $\sigma$-field of spatially invariant sets
and $U$ the action of $F$ on $L^2(\mathcal I_E,\nu_v)$. Since $F$ is
abelian, it preserves $\mathcal I_E$. Moreover, $\mathcal I_E$
is independent of the first coordinate. Indeed, the
conditional expectation of any bounded $\mathcal I_E$-measurable
function given that coordinate is spatially invariant, hence constant
by ergodicity of $\mathbb P$. Thus
\[
 J:L^2(\mathcal I_E,\nu_v)\otimes\mathcal H\longrightarrow L^2(\nu_v),
 \qquad J(f\otimes Z)=fZ^{(0)}
\]
is an isometry. The map $WY=J^*Y^{(1)}$ satisfies
\[
 (U_s\otimes\pi(\exp s))WY=W\pi(\exp s)Y\qquad(s\in F).
\]

Let $(f_n)_{n\ge1}$ be dense in the unit sphere of $L^2(\mathcal I_E,\nu_v)$.
If $\tau_n$ is the spectral measure of $f_n$ under $U$, then
$\tau=\sum_{n=1}^\infty 2^{-n}\tau_n$ is a finite measure on $F^*$
dominating all spectral measures of $U$. Since $E$ acts trivially
on $L^2(\mathcal I_E,\nu_v)$, $\tau$ is supported on $\lambda|_E=0$.
The joint spectral measure of $WY$ for the two tensor factors is
absolutely continuous with respect to $\tau\otimes\rho$. Indeed, the
joint projection of a $(\tau\otimes\rho)$-null set vanishes on simple
tensors and hence on the whole tensor product. The diagonal action
has frequency $\lambda+\zeta$ at $(\lambda,\zeta)$. By the intertwining
relation, both $\zeta$ and $\zeta+\lambda$ satisfy the polynomial
identities of $F$ almost everywhere for the joint spectral measure.

For a fixed nonzero $\lambda$ vanishing on $E$, take the first
generating pair $B,C$ of $F$ on which $\lambda$ does not vanish
identically. Subtracting \eqref{eq:triangular-pair} at $\zeta$ and
$\zeta+\lambda$ gives
\[
 \xi_1\lambda(B)+\xi_2\lambda(C)=0,\qquad \xi_j=\zeta(E_j)\quad(j=1,2).
\]
For fixed $\lambda$ this leaves at most two possibilities for $\xi$.
The image of $\rho$ on $S^1$ is atomless. By Fubini's theorem
the joint spectral measure is concentrated on $\lambda=0$.

Consequently $WY$ is invariant under $U_s\otimes I$. For
$f\in L^2(\mathcal I_E,\nu_v)$ we have
\[
 \langle WY,f\otimes Z\rangle
 =\int_{\Omega^2}\overline{f(\omega_0,\omega_1)}
   \,\overline{Z(\omega_0)}Y(\omega_1)\,\mathrm{d}\nu_v(\omega_0,\omega_1).
\]
Replacing $f$ by $U_s f$ leaves this integral unchanged. Hence
$\mathbb E_{\nu_v}[\overline{Z^{(0)}}Y^{(1)}\mid\mathcal I_E]$
is $F$-invariant. It therefore equals the conditional expectation
on the $F$-invariant $\sigma$-field. By Lemma~\ref{lem:analytic-determinism},
this is the mixed inner product on $\nu_v$ itself.

We apply this conclusion to all pairs $Y_\alpha,Y_\beta$.
Almost every spatially ergodic component has both marginals $\mathbb P$
and tuple distance $d(v)$. Taking $d_0$ as in
Proposition~\ref{prop:universal}, each such component is a graph with
$|\log g|\ll d(v)$ and
\[
 \langle\pi(g)Y_\beta,Y_\alpha\rangle
   =\int_{F^*}c_{\alpha\beta}(v,\zeta)\,\mathrm{d}\rho(\zeta).
\]
By density and faithfulness on $\mathcal H$, these entries determine
$g$, so $\nu_v$ is a single graph. Measurability follows from
Proposition~\ref{prop:universal}. Since diagonal translation by
$\exp s$ preserves $\nu_v$ and takes this graph to the graph of
$\exp(-s)g\exp s$, we have $\Ad_g|_F=I$.
\end{proof}

\subsection{From a mean square bound to a pointwise bound}

Suppose now that
\begin{equation}\label{eq:old-distance}
     \frac{1}{|D_1|}\int_{D_1}d(v)^2\,\mathrm{d}v\le4\delta^2 .
\end{equation}
The next lemma permits the use of \eqref{eq:analytic-graph} throughout
a larger cube.

\begin{lemma}\label{lem:propagation}
Under \eqref{eq:old-distance}, for each fixed $A\ge1$ we have
$\|d\|_{L^\infty(D_A)}\ll_A\delta$.
\end{lemma}
\begin{proof}
By \eqref{eq:analytic-density} and \eqref{eq:analytic-cs} we have
\[
 b(v,\zeta)=2\sum_{\alpha=1}^{q+1}
     \left(\frac{\mathrm{d}\mu_{Y_\alpha}}{\mathrm{d}\rho}(\zeta)
                  -\Re c_{\alpha\alpha}(v,\zeta)\right)\ge0 ,
 \qquad d(v)^2=\int_{F^*} b(v,\zeta)\,\mathrm{d}\rho(\zeta).
\]
By \eqref{eq:analytic-transport},
for $\rho$-almost every $\zeta$ and every $a\in\mathcal N(\zeta)$
we have $b(v+a,\zeta)=b(v,\zeta)$ for almost every $v$.
We claim that there is a nonnegative $H\in L^1(\rho)$, independent
of $v$, such that
\begin{equation}\label{eq:qbound}
                 b(v,\zeta)\le H(\zeta)d(v)^2 .
\end{equation}
When $d(v)\ge d_0$ this follows from \eqref{eq:analytic-cs}.
Otherwise we apply Proposition~\ref{prop:alignment}. Decreasing
$d_0$ if necessary, we have $u=\log g(v)$ in the centralizer of $F$.
Indeed, $\Ad_{g(v)}=e^{\ad u}$ fixes $F$ pointwise, so its logarithm
vanishes on $F$. Let $K_1,\ldots,K_t$ be a basis of this centralizer.
For $Y\in\mathbf X$ and a Borel set $B\subset F^*$, integration
along $s\mapsto\exp(su)$ for $0\le s\le1$ gives
\[
 \|\mathsf E(B)(\pi(g(v))-I)Y\|_2^2
       \ll |u|^2\sum_{i=1}^t\|\mathsf E(B)\mathrm{d}\pi(K_i)Y\|_2^2 .
\]
Here $\pi(\exp(su))$ commutes with $\mathsf E(B)$, and the derivatives
belong to $\mathcal H$. By \eqref{eq:analytic-graph}, the sum of the
left sides over the tuple is $\int_B b(v,\zeta)\,\mathrm{d}\rho(\zeta)$.
Since $|u|\ll d(v)$, taking densities with respect to $\rho$ gives
\eqref{eq:qbound}.

Choose a compact set $K\subset F^*$ with
$\int_{F^*\setminus K}H(\zeta)\,\mathrm{d}\rho(\zeta)<1/4$.
By compactness of $S^1$ and atomlessness of the angular marginal, we
can choose $\eta>0$ such that
\[
 \sup_{\xi\in S^1}
 \int_{\{\zeta'\in F^*:|\det(\xi,\xi')|<\eta\}}
 H(\zeta')\,\mathrm{d}\rho(\zeta')<1/4,\qquad \xi'=\zeta'|_E .
\]
For $a>0$ and $\zeta\in F^*$ define
\[
 P_\zeta(d^2)(v)=\frac{1}{(2a)^h}\int_{(-a,a)^h}
 d\left(v+\sum_{\ell=1}^h s_\ell n_\ell(\zeta)\right)^2\,\mathrm{d}s .
\]
Here $s=(s_1,\ldots,s_h)$ and $\mathrm{d}s$ is Lebesgue measure on
$\mathbb R^h$. Choose $a$ small enough that these shifts have norm at most $1/4$
for every $\zeta\in K$. By invariance, \eqref{eq:qbound} and Fubini we have
$b(v,\zeta)\le H(\zeta)P_\zeta(d^2)(v)$ for almost every $(v,\zeta)$.
For almost every $v$ and every measurable $K'\subset F^*$ with
$\int_{F^*\setminus K'}H(\zeta)\,\mathrm{d}\rho(\zeta)\le1/2$,
the contribution of $F^*\setminus K'$
to $d(v)^2$ is at most $d(v)^2/2$ by \eqref{eq:qbound}. Hence
\begin{equation}\label{eq:average-shift}
 d(v)^2\le2\int_{K'}H(\zeta) P_\zeta(d^2)(v)\,\mathrm{d}\rho(\zeta).
\end{equation}
A single average in \eqref{eq:average-shift} may be supported
on a proper affine subspace. We apply the inequality first with
$K'=K$ and then inside the average with
$K'=\{\zeta'\in K:|\det(\xi,\xi')|\ge\eta\}$. The two sets of
normals together span $F$ by \eqref{eq:analytic-transverse}.
By compactness, the largest absolute determinant of $d$ of these
normals is bounded away from zero uniformly in the pair.
Fixing the other variables and changing variables in these $d$
coordinates, we see that the sum of the two shifts has bounded
density. Its norm is at most $1/2$. Hence for $|v|\le1/4$
the shifted points lie in $D_1$, and for almost every such $v$,
\[
 d(v)^2\ll \|H\|_{L^1(\rho)}^2\int_{D_1}d(w)^2\,\mathrm{d}w\ll\delta^2 .
\]

To enlarge the ball, choose $C\ge1$ bounding the normals on $K$.
By \eqref{eq:normal-ae} and compactness of the unit sphere, there is
$\kappa>0$ such that for every unit vector $e$,
\[
        \int_{\{\zeta\in K:\max_{1\le\ell\le h}|e\cdot n_\ell(\zeta)|<\kappa\}}
                  H(\zeta)\,\mathrm{d}\rho(\zeta)<1/4 .
\]
For $r<|v|<(1+\epsilon)r$ take $e=v/|v|$. On the remaining part of
$K$ choose a signed normal $n$ with $e\cdot n\le-\kappa$. For fixed
sufficiently small $\epsilon>0$ we have
\[
 |v+(r\kappa/C^2)n|^2\le r^2((1+\epsilon)^2-\kappa^2/C^2)<r^2 .
\]
For each $\zeta$ there are only finitely many possible shifts.
Thus the translation identity for $b$ and \eqref{eq:qbound} hold
simultaneously for all of them for almost every $(v,\zeta)$.
The integral of $H$ over the discarded frequencies is at most $1/2$.
As in \eqref{eq:average-shift}, we obtain
\[
 d(v)^2\le2\|H\|_{L^1(\rho)}\operatorname*{ess\,sup}_{w\in F,\ |w|<r}d(w)^2
\]
almost everywhere on the annulus. Starting with $r=1/4$ and increasing
the radius by a factor $1+\epsilon$ at each step, we obtain the bound
on $D_A$ after finitely many steps.
\end{proof}

\subsection{The affine displacement}\label{sec:affine}

\begin{corollary}\label{prop:profiles}
Fix $A\ge1$. Under \eqref{eq:old-distance}, if $\delta$ is sufficiently
small in terms of $A$, then \eqref{eq:analytic-graph} holds almost everywhere on $D_A$
with
\begin{equation}\label{eq:affine-fast}
 g(v)=\exp(u_0+Yv),\qquad [u_0,F]=0,\qquad Y\in\mathcal D(F),
 \qquad |u_0|+|Y|\ll\delta .
\end{equation}
The implied constant is independent of $A$.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:propagation} and Proposition~\ref{prop:alignment}
give \eqref{eq:analytic-graph} with $u=\log g$ in the centralizer
$\mathfrak z$ of $F$ and $\|u\|_{L^\infty(D_A)}\ll_A\delta$.
We shall show that $u$ has weak first derivatives and that
$\mathrm{d}u(v)\in\mathcal D(F)$ almost everywhere. The assertion
that $u$ is affine will then follow from Lemma~\ref{l:algebra}(3).

For $p\in I_F$, a finite union $B$ of bounded dyadic boxes and
indices $\alpha,\beta\ge1$, define for $1\le j\le d$
\[
 b_j(W)=\langle(\mathbf1_B\partial_jp)(P_F)
           (\pi(\exp W)-I)Y_\beta,Y_\alpha\rangle
                \qquad(W\in\mathfrak z).
\]
By \eqref{eq:analytic-density} and \eqref{eq:analytic-graph},
$b_j(u(v))$ differs from
$\int_B\partial_jp(\zeta)c_{\alpha\beta}(v,\zeta)\,\mathrm{d}\rho(\zeta)$
by a constant independent of $v$. Thus \eqref{eq:analytic-transport} gives
\begin{equation}\label{eq:flux}
        \sum_{j=1}^d\partial_{H_j} b_j(u)=0
                 \qquad\text{on }D_A
\end{equation}
in distributions. We take the real and imaginary parts as separate equations.

To prove that $u\in H^1_{\rm loc}(D_A)$, we linearize
\eqref{eq:flux} at zero and estimate the difference quotients
of $u$. We first show that finitely many linearized equations
control all frequency directions. More precisely, we can choose
$M$ real equations with coefficient functions $b_{aj}$
$(1\le a\le M,\ 1\le j\le d)$ such that for
$A_{aj}=\mathrm{d}b_{aj}(0)$,
\begin{equation}\label{eq:uniform-symbol}
 \sum_{a=1}^M\left|\sum_{j=1}^d e_j A_{aj}(W)\right|^2\gg |W|^2
           \qquad(|e|=1,\ W\in\mathfrak z).
\end{equation}
Indeed, fix $|e|=1$ and suppose that
$\sum_{j=1}^d e_j\,\mathrm{d}b_j(0)W=0$ for every choice of
$B,p,\alpha,\beta$. By density of the span of the $Y_\alpha$ in
$\mathcal H$ we have
\[
    (\mathbf1_B\,e\cdot\nabla p)(P_F)\,\mathrm{d}\pi(W)Y_\beta=0
                   \qquad(B,p,\beta).
\]
Taking $p=p_\ell$ for $1\le\ell\le h$ and exhausting $F^*$ by
the sets $B$, we see that the spectral measure of
$\mathrm{d}\pi(W)Y_\beta$ is supported where
$e\cdot n_\ell(\zeta)=0$ for all $\ell$. This set is $\rho$-null
by \eqref{eq:normal-ae}. Hence $\mathrm{d}\pi(W)Y_\beta=0$ for
every $\beta$, so $W=0$ by \eqref{eq:tuple-form}. By compactness of the set
$|e|=|W|=1$, finitely many equations suffice for
\eqref{eq:uniform-symbol}. Applying the bound to the real and
imaginary parts separately gives the same bound for complex $W$.

For $1\le a\le M$ and $1\le j\le d$ let $r_{aj}(W)=A_{aj}(W)-b_{aj}(W)$.
Since $b_{aj}$ is $C^1$ and $\mathrm{d}r_{aj}(0)=0$, the Lipschitz constants
of the $r_{aj}$ on the ball of radius $\|u\|_\infty$ are $o(1)$ as
$\delta\to0$ for fixed $A$. Fix
$\chi\in C_c^\infty(D_A)$. Multiplying each of the selected equations
by $\chi$ gives, for $1\le a\le M$,
\[
 \sum_{j=1}^d\partial_{H_j} A_{aj}(\chi u)
 =\sum_{j=1}^d\partial_{H_j}(\chi r_{aj}(u))
  +\sum_{j=1}^d(\partial_{H_j}\chi)b_{aj}(u).
\]
For $y\in F$ let $\Delta_y f(v)=f(v+y)-f(v)$. We take Fourier transforms and
multiply by $(e^{2\pi i k\cdot y}-1)/|k|$ for $k\in F^*\setminus\{0\}$. The last sum
is bounded in $L^2$ for fixed $\chi$, and the multiplier has absolute
value at most $2\pi|y|$. By \eqref{eq:uniform-symbol}
with $e=k/|k|$ and Plancherel's formula, we get
\begin{align*}
 \|\Delta_y(\chi u)\|_2
 &\le C\sum_{a=1}^M\sum_{j=1}^d
   \|\Delta_y(\chi r_{aj}(u))\|_2+O_\chi(|y|)\\
 &\le o(1)\|\Delta_y(\chi u)\|_2+O_\chi(|y|)
\end{align*}
for small $y$, with $C$ independent of $\chi$. Indeed, extending $u$ by zero, we have
\[
 |\Delta_y(\chi r_{aj}(u))|\le\operatorname{Lip}(r_{aj})
        \big(|\Delta_y(\chi u)|+2\|u\|_\infty|\Delta_y\chi|\big),
\]
since $r_{aj}(0)=0$. For $\delta$ sufficiently small, we absorb the
first term to obtain $\|\Delta_y(\chi u)\|_2\ll_\chi |y|$.
For $y=tH_j$ with $1\le j\le d$, Plancherel's formula and
Fatou's lemma give
\[
 \int_{F^*}4\pi^2|k(H_j)|^2|\widehat{\chi u}(k)|^2\,\mathrm{d}k
 \le\liminf_{t\to0}\frac{\|\Delta_{tH_j}(\chi u)\|_2^2}{t^2}
 \ll_\chi 1.
\]
Thus $\chi u\in H^1(F)$ for every such $\chi$, as required.

We now apply the chain rule in \eqref{eq:flux}. For $1\le j\le d$ let
$B_j\in\mathfrak z$ be the left translate of $\partial_{H_j}g$
to the identity. Since the orbit map of $Y_\beta$ is $C^1$ by
Proposition~\ref{prop:universal}, we have almost everywhere
\[
 \partial_{H_j}(\pi(g)Y_\beta)
     =\pi(g)\mathrm{d}\pi(B_j)Y_\beta
     =2\pi i\,\pi(g)P_{B_j}Y_\beta .
\]
Substituting in \eqref{eq:flux} and dividing by $2\pi i$, we obtain
\[
 \left\langle\pi(g)\sum_{j=1}^d(\mathbf1_B\partial_jp)(P_F)
           P_{B_j}Y_\beta,Y_\alpha\right\rangle=0 ,
\]
since $\pi(g)$ commutes with the spectral projections. We take a
basis of $I_F$ and an increasing sequence of finite unions of dyadic
boxes exhausting $F^*$, so these identities hold on a common set of
full measure.

Since $\pi(g)$ is unitary and the $Y_\alpha$ span a dense subspace,
the operator $\sum_{j=1}^d(\mathbf1_B\partial_jp)(P_F)P_{B_j}$ vanishes
on every $Y_\beta$. Each $B_j$ centralizes $F$, so the bounded
real multiplier in each summand commutes with $\pi(\exp(sB_j))$
for every $s\in\mathbb R$. It therefore preserves the domain of
$P_{B_j}$ and commutes with $P_{B_j}$ there. Thus the sum is
symmetric on the common domain. Its value on any smooth vector
$Z$ is orthogonal to every $Y_\beta$ and hence zero.
Each $P_{B_j}Z$ belongs to the domain of $(\partial_jp)(P_F)$, so
letting $B$ increase to $F^*$ gives \eqref{eq:tangent-map} in $L^2$
for $H_j\mapsto B_j$. This map belongs to $\mathcal D(F)$ and
therefore takes values in $F$ by Lemma~\ref{l:algebra}(1).

We now know that $[u,B_j]=0$. Consequently
$\exp(u+sB_j)=g\exp(sB_j)$, so
\[
 (\mathrm{d}\exp)_u(B_j)=\partial_{H_j}g
             =(\mathrm{d}\exp)_u(\partial_{H_j}u).
\]
Since $(\mathrm{d}\exp)_u$ is invertible for $u$ near zero, we obtain
$\partial_{H_j}u=B_j$ and hence $\mathrm{d}u\in\mathcal D(F)$
almost everywhere.

On any smaller cube convolve $u$ with a smooth approximate identity.
The differential of the convolution still takes values in
$\mathcal D(F)$, a linear subspace. Differentiating in any fixed
direction gives a member of $\mathcal D(F)$ again. Since the Hessian
is symmetric, it vanishes by Lemma~\ref{l:algebra}(3). Passing to
the limit, we get $\mathrm{d}^2u=0$ in distributions. Hence
$u(v)=u_0+Yv$ almost everywhere, with $Y\in\mathcal D(F)$.
By \eqref{eq:analytic-graph} and \eqref{eq:old-distance}, the bound in
\eqref{eq:affine-fast} is independent of $A$, since
\[
   |u_0|^2+\tfrac13\sum_{j=1}^d|YH_j|^2
       =\frac1{|D_1|}\int_{D_1}|u(v)|^2\,\mathrm{d}v
       \ll \frac1{|D_1|}\int_{D_1}d(v)^2\,\mathrm{d}v\le4\delta^2 .
\]
\end{proof}

\section{The covering argument}\label{sec:cover}

We estimate the number of balls needed to cover a set of
observations of positive probability. Both the sample $\omega$
and the coordinates $L$ will vary.

\subsection{An upper bound for the covering number}\label{sec:upper}

Let $m=\dim\mathcal D_0(F)$. Choose $\omega$ with law $\mathbb P$
and independently choose $B$ uniformly in a small ball about zero
in $\mathcal D_0(F)$. If $m=0$, take $B=0$. Write $L=e^B$. To
each pair $(\omega,B)$ we associate the function
\begin{equation}\label{eq:observation}
           w\longmapsto\mathbf X(T_{RLw}\omega),\qquad w\in D_1 .
\end{equation}
We write $d_R$ for the $L^2$ distance between two such functions,
with values in $\mathbb R^{q+1}$. Throughout this section we normalize
Lebesgue measure on each cube to have mass one when taking $L^2$
norms. Choose $\mathcal G$ as in Section~\ref{sec:empirical} with
$\mathbb P(\mathcal G)\ge9/10$.

Passing from scale $R$ to $AR$ replaces $u_0+Yv$ in
\eqref{eq:affine-fast} by $u_0+AYv$ on $D_1$. Only the linear
part requires a finer partition. It has at most $m+1$ parameters
by Lemma~\ref{l:algebra}(2).

\begin{lemma}\label{lem:cover}
There is a constant $C$ such that for each $A\ge2$ and each
sufficiently small $\delta>0$ depending on $A$, any ball of radius
$\delta$ for $d_R$ in the set of pairs with $\omega\in\mathcal G$
can be covered by at most $CA^{m+1}$ balls of radius $\delta$ for
$d_{AR}$. Here $R$ must be sufficiently large and the radius of the
ball for $B$ sufficiently small in terms of $A$ and $\delta$.
\end{lemma}

\begin{proof}
Take a maximal subset of the given ball with mutual $d_{AR}$
distances greater than $\delta$. The $d_{AR}$ balls of radius
$\delta$ about these points cover the given ball. If the asserted bound
fails for a constant $C$ to be chosen below, we can select
$\lfloor CA^{m+1}\rfloor+1$ such points along a sequence with
$R\to\infty$ and $B_i\to0$, keeping $A,\delta$ fixed. By
Lemma~\ref{lem:empirical} we pass to a common subsequence with
limiting joinings $\nu_v$. For each pair of indices $0,i$ the
$d_R$ distance is at most $2\delta$. By \eqref{eq:joint} applied to
the squares of the differences, we obtain \eqref{eq:old-distance}.
Corollary~\ref{prop:profiles} therefore relates coordinate $i$ to
coordinate zero on $D_A$ by
\[
  g_i(v)=\exp(u_i+Y_i v),\qquad [u_i,F]=0,\qquad
  Y_i\in\mathcal D(F),\qquad |u_i|+|Y_i|\ll\delta ,
\]
where the implied constant is independent of $A$. For the reference
coordinate take $u_0=0$ and $Y_0=0$.

Partition the $u_i$ into sets of diameter at most $c\delta$ and
the $Y_i$ into sets of diameter at most $c\delta/A$. By
Lemma~\ref{l:algebra}(2), $\dim\mathcal D(F)\le m+1$. Hence
$O_c(1)$ sets suffice for the $u_i$ and $O_c(A^{m+1})$ for the $Y_i$.
For two indices in the same cell, the vectors $u_i,u_j$ commute
with the images of $Y_i,Y_j$ by Lemma~\ref{l:algebra}(1). Hence
\[
 g_i(v)^{-1}g_j(v)=
    \exp(-u_i)\exp(u_j)\exp((Y_j-Y_i)v)
\]
has logarithm $O(c\delta)$ throughout $D_A$. By Lemma~\ref{lem:empirical}
and \eqref{eq:orbit-taylor}, the squared $d_{AR}$ distance tends to
\[
 \frac1{|D_A|}\int_{D_A}\sum_{Y\in\mathbf X}
     \|(\pi(g_i(v)^{-1}g_j(v))-I)Y\|_2^2\,\mathrm{d}v\ll c^2\delta^2 .
\]
Here we changed variables from $w$ to $v=Aw$. Choose $c$ small
enough that the last bound is less than $\delta^2$, and then choose
$C$ so that the partition has at most $CA^{m+1}$ cells. Two indices
lie in the same cell, contrary to their separation.
\end{proof}

\subsection{Two observations of the same sample}\label{sec:separation}

For a fixed sample, two choices $L,L'$ of the coordinates
can be distinguished at a scale proportional to $|L'-L|^{-1}$.
Let
$z\in\mathcal G$, $L=e^B$ and $L'=e^{B'}$. Suppose
$r\to\infty$, $B,B'\to0$ and $r(L'-L)\to H$, with $z$ allowed to
vary. In Lemma~\ref{lem:empirical} start with two identical
observations of $z$ and replace $L$ by $L'$ in the second. The
second coordinate is translated by $Hw$ in the limit, so
\begin{equation}\label{eq:separation-limit}
 d_r((z,B),(z,B'))^2\longrightarrow
 \frac1{|D_1|}\int_{D_1}\sum_{Y\in\mathbf X}
     \|(\pi(\exp(Hw))-I)Y\|_2^2\,\mathrm{d}w .
\end{equation}
By \eqref{eq:orbit-taylor}, the right hand side is
$\tfrac13\sum_{\ell=1}^d Q(HH_\ell)+o(|H|^2)$ as $H\to0$.
Indeed, the average of $w_jw_k$ over $D_1$ is $\mathbf1_{j=k}/3$
for $1\le j,k\le d$.
Since $Q$ is positive definite, this expression is bounded below
by a positive constant on a sufficiently small sphere $|H|=\kappa$.
By compactness and \eqref{eq:separation-limit} there are $\eta>0$
and $r_0$ such that for all sufficiently small $B,B'$,
\begin{equation}\label{eq:chart-separation}
 d_r((z,B),(z,B'))>2\eta
 \qquad(z\in\mathcal G,\ r\ge r_0,\ r|L'-L|=\kappa).
\end{equation}
We take $2\eta<\|X\|_2/\sqrt2$.

\subsection{A common center for the observations}\label{sec:center}

Fix $A>\max(C,2)$ with $C$ as in Lemma~\ref{lem:cover},
then $\delta$ sufficiently small in terms of $A,\eta,d$.
Choose the ball for $B$ small enough for Lemma~\ref{lem:cover}
and \eqref{eq:chart-separation} and so that $r_0|L'-L|\le\kappa$
throughout. The map in \eqref{eq:observation} is measurable into
$L^2$ by Fubini's theorem. By separability, at a sufficiently large
scale $R_0$ we can cover a set of pairs with $\omega\in\mathcal G$
of probability at least $3/4$ by finitely many balls of radius $\delta$.

Let $N_0$ denote the number of balls in this cover. We apply
Lemma~\ref{lem:cover} at scale $A^jR_0$ for $0\le j<n$.
At scale $R=A^nR_0$ the same pairs are covered within distance
$\delta$ by functions $f_1,\ldots,f_N$ on $D_1$, where
\begin{equation}\label{eq:terminal-count}
        N\le N_0(CA^{m+1})^n=o(R^{m+2}).
\end{equation}
Here $A,\delta$ and $R_0$ are fixed as $n\to\infty$, and $C/A<1$.
In particular, by choosing $A$ with $C\le A^\epsilon$ we obtain
$N\ll_\epsilon R^{m+1+\epsilon}$ along this sequence. All constants
in the remaining estimates may depend on these fixed choices.

We now choose a common center for two estimates. We shall use
\eqref{eq:chart-separation} on smaller cubes about this center
and the fourth moment identity on the translate of $E$ through it.
We identify $x=(x_1,x_2)\in\mathbb R^2$ with
$x_1E_1+x_2E_2\in E$ and write $\mathrm{d}x=\mathrm{d}x_1\,\mathrm{d}x_2$.

Choose Borel representatives for $f_1,\ldots,f_N$. Assign each covered
pair to the least $j$ with $1\le j\le N$ for which
$e_j(w)=|\mathbf X(T_{RLw}\omega)-f_j(w)|^2$ satisfies
$\int_{D_1}e_j(w)\,\mathrm{d}w\le |D_1|\delta^2$. For $w_0$ chosen uniformly
in $D_{1/4}$ we have, except with probability $O_d(\delta^2/\eta^2)$,
\begin{equation}\label{eq:slice-good}
 \sup_{0<s\le1/2}\frac1{|D_s|}\int_{D_s}e_j(w_0+w)\,\mathrm{d}w\le\eta^2,
 \qquad \frac1{R^2}\int_{(-R/2,R/2)^2}e_j(w_0+x/R)\,\mathrm{d}x\le\eta^2 .
\end{equation}
For the first bound we extend $e_j$ by zero and apply the weak
$(1,1)$ maximal inequality on cubes. By continuity we may take the
supremum over rational $s$. Since $D_{1/4}+x/R\subset D_1$ for
$x\in(-R/2,R/2)^2$, integrating first over $w_0\in D_{1/4}$ against
$|D_{1/4}|^{-1}\,\mathrm{d}w_0$ bounds the expectation of the second
average by $O_d(\delta^2)$. We then apply Chebyshev's
inequality.

Choose $\delta$ so small that the exceptional probability is at
most $1/12$. By Fubini's theorem there is a common $w_0$ for which
the covered pairs satisfying \eqref{eq:slice-good} have probability
at least $3/4-1/12=2/3$. We may also require
$x\mapsto f_j(w_0+x/R)$ to belong to $L^2((-R/2,R/2)^2,\mathrm{d}x)$ for
every $j$, since this holds for almost every $w_0$. For each $B$
the change from $\omega$ to $z=T_{RLw_0}\omega$ preserves $\mathbb P$.
Thus $(z,B)$ has the original product law, and imposing
$z\in\mathcal G$ leaves probability at least $2/3-1/10>1/2$.
The same argument for any cover of probability at least $1/2$
leaves probability at least $1/2-1/12-1/10>1/4$.

\subsection{Completion of the proof of Theorem~\ref{thm:gaussian}}\label{sec:completion}

Fix $1\le j\le N$. We show that the remaining pairs assigned to
$j$ have probability $O(R^{-m-2})$. The two estimates in
\eqref{eq:slice-good} give the factors $R^{-m}$ and $R^{-2}$,
respectively.

For fixed $z$ the possible $L$ have diameter at most $2\kappa/R$.
Otherwise take two such maps $L,L'$
and let $r=\kappa/|L-L'|\in[r_0,R/2)$.
Since $F$ is abelian, $T_{rLw}z=T_{RL(w_0+(r/R)w)}\omega$.
Changing variables in the first inequality of \eqref{eq:slice-good}
with $s=r/R$ gives
\[
 \frac1{|D_1|}\int_{D_1}
 \left|\mathbf X(T_{rLw}z)-f_j(w_0+(r/R)w)\right|^2
       \,\mathrm{d}w\le\eta^2 .
\]
The same bound holds for $L'$, so the two observations have
$d_r$ distance at most $2\eta$, contrary to \eqref{eq:chart-separation}.
The logarithm is Lipschitz on our
neighborhood. Thus the corresponding $B$ lie in a ball of radius
$O(R^{-1})$ in $\mathcal D_0(F)$ and have probability $O(R^{-m})$.

By Lemma~\ref{lem:typical} applied to $X^2$ on $E$, the normalized
$L^2$ norm of $x\mapsto X(T_xz)$ on $(-R/2,R/2)^2$ is at least
$\|X\|_2/\sqrt2$ for large $R$, uniformly for $z\in\mathcal G$.
For $x\in E$ we have $Lx=x$, so
$T_{RL(w_0+x/R)}\omega=T_xz$. The second inequality of
\eqref{eq:slice-good} therefore puts $x\mapsto X(T_xz)$ within
$\eta$ of the first entry of
$f_j(w_0+x/R)$. If any such pair occurs, this entry has norm
at least $\|X\|_2/\sqrt2-\eta>0$. We divide it by its norm to
obtain a real function $f$ with
$R^{-2}\int_{(-R/2,R/2)^2}|f(x)|^2\,\mathrm{d}x=1$.
By Cauchy--Schwarz,
\begin{equation}\label{eq:overlap}
 W_f(z)=R^{-2}\int_{(-R/2,R/2)^2} X(T_xz)f(x)\,\mathrm{d}x
                 \ge\|X\|_2/\sqrt2-2\eta>0.
\end{equation}

We cover $S^1$ by finitely many arcs on each of which one coordinate
parametrizes arclength with bounded density. On such an arc $I$
with parameter $\xi_1$, we apply Cauchy--Schwarz in $x_2$ and
Plancherel's formula in $x_1$ to get
\[
 \begin{aligned}
 \int_I\left|\int_{(-R/2,R/2)^2} f(x)e(x\cdot\xi)\,\mathrm{d}x\right|^2
              \,\mathrm{d}\sigma(\xi)
 &\ll R\int_{-R/2}^{R/2}\int_{\mathbb R}
      \left|\int_{-R/2}^{R/2} f(x_1,x_2)e(x_1\xi_1)\,\mathrm{d}x_1\right|^2
            \,\mathrm{d}\xi_1\,\mathrm{d}x_2\\
 &=R\int_{(-R/2,R/2)^2} |f(x)|^2\,\mathrm{d}x=R^3.
 \end{aligned}
\]
We interchange the coordinates on the other arcs. Since
$\sigma_X\le\sigma$, by the spectral theorem we have
\[
 \mathbb E W_f^2=R^{-4}\int_{S^1}\left|
       \int_{(-R/2,R/2)^2} f(x)e(x\cdot\xi)\,\mathrm{d}x\right|^2
       \,\mathrm{d}\sigma_X(\xi)\ll R^{-1}.
\]
The spectral measure of $W_f$ is absolutely continuous with respect
to $\sigma_X$. By Lemma~\ref{lem:wick} we obtain
$\mathbb E W_f^4=3(\mathbb E W_f^2)^2\ll R^{-2}$. Hence the set of
$z$ satisfying \eqref{eq:overlap} has probability $O(R^{-2})$.

Integrating the bound $O(R^{-m})$ over this set against
$\mathrm{d}\mathbb P(z)$ and summing over $1\le j\le N$, we obtain
\[
 \frac12\ll N R^{-m-2}\le \frac{N_0}{R_0^{m+2}}
             \left(\frac CA\right)^n
\]
by \eqref{eq:terminal-count}. Since $A>C$, letting $n\to\infty$
gives a contradiction. This proves Theorem~\ref{thm:gaussian}.\qed

\section*{Acknowledgements}

The author is grateful to Dorian Goldfeld, Jianya Liu, Ze\'ev Rudnick,
and Peter Sarnak for their helpful correspondence, comments, and
encouragement.

\section*{Declaration of AI use}

We initiated this project and shaped its direction through extensive discussions with Codex. We explored several approaches to Berry's random wave conjecture, with particular emphasis on proving it directly without first establishing asymptotic formulas for moments of all orders, and on its applications to the study of split nodal domains. Codex proposed the probabilistic approach based on a spectral criterion for Gaussianity, developed the detailed proofs and drafted the manuscript.
% The proofs in this paper have been formally verified in Lean.
We plan to write a self-contained exposition of the proofs in our
own words.

%\clearpage

\end{document}